%% file: girth_v11/girth_v11.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,decorations.pathmorphing}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}

\newtheoremstyle{plainc}{5pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{defc}{5pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{plainc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{thmx}{Theorem}

\theoremstyle{defc}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{setting}[theorem]{Setting}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\lev}{\operatorname{lev}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\thb}{\bar\theta}
\newcommand{\rs}{\rho^{*}}
\newcommand{\DC}{\mathrm{DC}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}
\newcommand{\cS}{\mathcal S}
\newcommand{\pos}[1]{\bigl[#1\bigr]_+}
\newcommand{\hm}{\hat\mu}
\newcommand{\um}{\underline\mu}
\newcommand{\ub}{\underline b}
\newcommand{\bb}{\bar b}
\newcommand{\bz}{\bar\zeta}
\newcommand{\uf}{\underline f}
\newcommand{\uT}{\underline\Theta}
\newcommand{\uPsi}{\underline\Psi}
\newcommand{\mypart}[2]{\par\needspace{12\baselineskip}\bigskip\refstepcounter{part}\label{#2}\noindent{\Large\bfseries Part~\thepart.\quad #1}\par\nobreak\smallskip\addcontentsline{toc}{part}{Part \thepart}}
\input{numbers}

\makeatletter\g@addto@macro\normalsize{\setlength{\abovedisplayskip}{7pt plus 2pt minus 4pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 4pt}\setlength{\abovedisplayshortskip}{2pt plus 2pt}\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}\makeatother
\setlist[itemize]{leftmargin=2.2em,itemsep=1pt,topsep=3pt}
\setlist[enumerate]{leftmargin=2.6em,itemsep=1pt,topsep=3pt}

\title{Every digraph with minimum out-degree $r$ has a directed cycle of length at most $n/r+2.5$}
\author{
Helena Arendacz\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'{o}w, Poland. E-mail: {\tt helena.arendacz@student.uj.edu.pl}.}
\and
Andrzej Grzesik\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'{o}w, Poland. E-mail: {\tt andrzej.grzesik@uj.edu.pl}.}
\and
Piotr Kuc\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'{o}w, Poland. E-mail: {\tt piotr.kuc@student.uj.edu.pl}.}
\and
Witold Sikora\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'{o}w, Poland. E-mail: {\tt witold.sikora@student.uj.edu.pl}.}
}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that every digraph with $n$ vertices and minimum out-degree $r\ge1$ has a directed cycle of length at most $n/r+2.5$, hence at most $\lceil n/r\rceil+2$; the Caccetta--H\"aggkvist conjecture asks for $\lceil n/r\rceil$. The proof has two parts. The first works for all girths: the minimality of a counterexample, in a weighted load form, is applied to five auxiliary digraphs built from the first levels of the out-ball of a suitable root, and a recursion over these levels gives a constant below $3$ for every girth and $2.5$ for girth at least $\Gmid$. For the girths from $5$ to $68$ we use ideas of Liu: lower bounds for the balls at every root, obtained by excluding rectangles of ball sizes, which we combine with our walk-closure cut and with a count of short paths from the top level of a ball into the next one. Both parts are computer-assisted, in interval arithmetic.
\end{abstract}

\input{s1_intro}

\mypart{Our method, all girths}{part:one}
\input{p1_setting}
\input{p1_cuts}
\input{p1_system}
\input{p1_tail}

\mypart{Small girths, with the ideas of Liu}{part:two}
\input{p2_setting}
\input{p2_cuts}
\input{p2_top}
\input{p2_count}
\input{p2_returns}
\input{p2_test}
\input{p2_comp}

\appendix
{\small\input{sA_checks}}

\section*{Acknowledgements}
We thank Bernard Lidick\'y, who let us use his access to an AI research system after we learned of Liu's preprint; the count of short paths in this paper grew out of the work done with it.

\section*{Use of AI}
This work was carried out in close collaboration with large language models (Claude, by Anthropic). Their help was indispensable for testing ideas quickly, for brainstorming, for programming and for drafting; we regard the project as a joint effort.

\end{document}

%% file: girth_v11/numbers.tex
\input{max11}
\newcommand{\Cmax}{2.995}      
\newcommand{\Ctail}{2.8}       
\newcommand{\Cmid}{2.47}       
\newcommand{\Cend}{2.5}        
\newcommand{\Gzero}{40}
\newcommand{\Gmid}{69}
\newcommand{\Gone}{261}
\newcommand{\Gexact}{3000}     
\newcommand{\gmaxC}{$g=18$ and $g=24$}
\newcommand{\indepname}{indep/check\_indep.py}
\newcommand{\bfvals}{$446{,}661$ instances of $C(1,1)$, $336{,}251$ of $\DC(1,1)$ ($152{,}728$ of them at the levels $j=2,3$) and $394{,}953$ of $C(2,1)$, with no violation, while deliberately wrong variants of each construction were detected}
\newcommand{\confrows}{%
$9\le g\le24$ & $\mathcal F_1$ & $\frac1{32}/g$\\
$25\le g\le30$ & $\mathcal F_1$ & $\frac18/g$\\
$31\le g\le39$ & $\mathcal F_1$ & $\frac14/g$\\
$40\le g\le59$ & $\mathcal F_2$ & $\frac12/g$\\
$60\le g\le260$ & $\mathcal F_3$ & $1/g$\\}
\newcommand{\Nrecall}{698}     
\newcommand{\PfourStatus}{it also succeeds for every $\Gmid\le g\le260$.}

%% file: girth_v11/max11.tex
\newcommand{\CII}{2.4886}
\newcommand{\GIIworst}{21}

%% file: girth_v11/s1_intro.tex
\section{Introduction}\label{sec:intro}
The Caccetta--H\"aggkvist conjecture \cite{CH} states that every digraph with $n$ vertices and minimum out-degree $r\ge1$ has a directed cycle of length at most $\lceil n/r\rceil$. Bounds of the form $n/r+c$ with an absolute constant $c$ were proved by Chv\'atal and Szemer\'edi \cite{CS} ($c=2500$), Nishimura \cite{N} ($c=304$) and Shen \cite{Sh} ($c=73$). Recently Liu \cite{L} proved that there is a cycle of length at most $\lfloor n/r\rfloor+4$.

\begin{theorem}[computer-assisted]\label{thm:main}
Every digraph with $n$ vertices and minimum out-degree $r\ge1$ has a directed cycle of length at most $n/r+\Cend$, hence at most $\lceil n/r\rceil+2$. More generally, if $w$ is a positive weighting of the vertices of a digraph $D$ and $w(N^+(v))\ge r>0$ for every vertex $v$, then $D$ has a directed cycle of length at most $w(V(D))/r+\Cend$.
\end{theorem}

The proof has two parts. Part~\ref{part:one} is our method. It was developed independently of Liu's preprint, works for all girths, and alone gives a constant below $3$ for every girth and $\Cend$ from girth $\Gmid$ on (Theorem~\ref{thm:A}). Liu's ideas turned out to be useful for small girths: Part~\ref{part:two} combines them with ours and gives the constant $\CII$ for the girths from $5$ to $68$ (Theorem~\ref{thm:B}). Together this is $\Cend$ for all girths.

\subsection*{Definitions}
\begin{definition}[digraphs]\label{def:digraph}
A \emph{digraph} $D$ has a finite nonempty vertex set $V(D)$ and a set $A(D)$ of ordered pairs $xz$ of distinct vertices, the \emph{arcs} (both $xz$ and $zx$ may be arcs). We write $N^+_D(x)=\{z:\ xz\in A(D)\}$, $N^-_D(x)=\{z:\ zx\in A(D)\}$, and $D[X]$ for the subdigraph induced by $X\ne\emptyset$. A \emph{walk} of length $p\ge0$ is a sequence $x_0,\dots,x_p$ with $x_{a-1}x_a\in A(D)$; it is \emph{closed} if $p\ge1$ and $x_p=x_0$, and a \emph{cycle} if moreover $x_0,\dots,x_{p-1}$ are distinct; the \emph{girth} $g(D)$ is the least length of a cycle ($\infty$ if there is none), $\dist(x,z)$ is the least length of a walk from $x$ to $z$, and $B^+_j(x)=\{z:\dist(x,z)\le j\}$, $B^-_j(x)=\{z:\dist(z,x)\le j\}$. For a set $X$ of vertices, $N^+_D(X)=\bigcup_{x\in X}N^+_D(x)$, and $D-x=D[V(D)\setminus\{x\}]$. If $x,y,z$ is a walk and $x\ne z$, the pair $xz$ is its \emph{shortcut}. The subscript $D$ is omitted when the digraph is clear.
\end{definition}

\begin{lemma}\label{lem:W}
If a digraph $D$ has a closed walk of length $p$, then $g(D)\le p$.
\end{lemma}
\begin{proof}
A shortest closed walk has no repeated vertex apart from its ends, so it is a cycle.
\end{proof}

\begin{definition}[weightings, $\tau_g$]\label{def:load}
A \emph{weighting} of $D$ is a map $w:V(D)\to[0,\infty)$ with $w(V(D))>0$; $w(X)=\sum_{x\in X}w(x)$. It is \emph{positive} if all its values are positive. For an integer $g\ge2$ the \emph{load} of a vertex $v$ is $w(v)+(g-1)\,w(N^+(v))$,
\[ \val_g(D,w)=\min_v\frac{w(v)+(g-1)\,w(N^+(v))}{w(V(D))}, \]
and $\tau_g=\sup\{\val_g(D,w):\ g(D)\ge g,\ w\text{ a weighting of }D\}$.
\end{definition}
We have $\tau_g\ge1$ (the cycle of length $g$ with $w\equiv1$), and $\tau_g=1$ would give $1+(g-1)r\le n$, that is $g\le\lceil n/r\rceil$, for every digraph with $n$ vertices, minimum out-degree $r$ and girth $g$.

\subsection*{The two results}
\begin{thmx}[Part~\ref{part:one}; computer-assisted]\label{thm:A}
Let $g\ge2$ be an integer, $D$ a digraph with no cycle of length less than $g$, and $w$ a weighting of $D$. Then some vertex $v$ satisfies
\[ w(v)+(g-1)\,w\bigl(N^+(v)\bigr)\ \le\ \frac{g-1}{g-C(g)}\,w(V(D)), \]
where $C(g)$ is the number of Definition~\ref{def:targetC}: $C(g)\le\Cmax$ for all $g$, $C(g)=\Cmid$ for $\Gmid\le g\le260$ and $C(g)=\Cend$ for $g\ge\Gone$.
\end{thmx}

\begin{thmx}[Part~\ref{part:two}; computer-assisted]\label{thm:B}
Let $5\le g\le68$, let $D$ be a digraph with $g(D)\ge g$, and let $w$ be a positive weighting of $D$ with $w(N^+(v))\ge r>0$ for every vertex $v$. Then $w(V(D))/r\ge g-\CII$; the bound for each $g$ is given in Table~\ref{tab:loss}.
\end{thmx}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $D$, $w$ and $r$ be as in the theorem. Every vertex has an out-neighbour, so $D$ has a cycle; let $g\ge2$ be its girth. If $g\ge\Gmid$, Theorem~\ref{thm:A} gives a vertex $v$ with $(g-1)\,r\le(g-1)\,w(N^+(v))\le w(v)+(g-1)\,w(N^+(v))\le\frac{g-1}{g-C(g)}w(V(D))$, so $g\le w(V(D))/r+C(g)\le w(V(D))/r+\Cend$. If $5\le g\le68$, Theorem~\ref{thm:B} gives $g\le w(V(D))/r+\CII$. If $g\le4$, Lemma~\ref{lem:small} gives $w(V(D))/r\ge g-1.4$. For $w\equiv1$ and $r$ the minimum out-degree, $w(V(D))/r=n/r$; and $g\le n/r+\Cend<\lceil n/r\rceil+3$, as $g$ is an integer.
\end{proof}
The two parts are independent of each other. Part~\ref{part:one} works with the load of Definition~\ref{def:load} (the own weight counts, with the factor $1/(g-1)$) and uses at smaller girths only its own bounds; Part~\ref{part:two} works with the out-weight alone and uses at smaller girths only its own table. The only passage between the two forms is the one line above for $g\ge\Gmid$, and no conversion in the other direction is needed anywhere.

\subsection*{Credit}
The plan of Part~\ref{part:two} is that of Liu \cite{L}: lower bounds for the balls at every root, obtained by cutting a ball at two consecutive levels and excluding boxes of ball sizes. Also due to \cite{L} are the weighted form of the reciprocal-degree inequality of Aharoni, Berger, Chudnovsky, Guo and Zerbib \cite{ABCGZ} and its use as a cut (Lemma~\ref{lem:recip}), the count of two balls at one root in the form used in Part~\ref{part:two} (Lemma~\ref{lem:twoballs}), the strip cut with two-step shortcuts (Proposition~\ref{prop:strip} without repair), the shared return charged once (the repair in Proposition~\ref{prop:strip}) and the exceptional-set argument (Lemma~\ref{lem:exc}(a)). New in Part~\ref{part:two} are the walk-closure cut inside it (Proposition~\ref{prop:walk}; it is the cut $\DC(1,1)$ of Part~\ref{part:one}), the use of the two balls at one root inside the rectangle test (Lemma~\ref{lem:rect}(b)), and the count of short paths of Sections~\ref{sec:top}--\ref{sec:returns}: lists, covering by paths, the fractions of returning targets, the bound at the return vertex and the return deadlines. Two ideas occur in both parts: the two balls at one root, which Part~\ref{part:one} uses in its own form (the half-ball lemma, Lemma~\ref{lem:half}), and a cut repaired by two-step arcs with a re-weighted slab (the relay arcs of $C(2,1)$, Definition~\ref{def:DC21}); we found them independently.

\subsection*{Organisation}
Part~\ref{part:one} occupies Sections~\ref{sec:setting}--\ref{sec:tail}, Part~\ref{part:two} Sections~\ref{sec:wsetting}--\ref{sec:comp}. In each part the computation is described in its own section, which refers only to numbered statements. Appendix~\ref{app:checks} describes the programs and further checks; it is not part of the proof.

%% file: girth_v11/p1_setting.tex
\section{Minimal counterexamples and levels}\label{sec:setting}
\subsection{Targets}
\begin{definition}[target, capacity, counterexample]\label{def:target}
A \emph{target} is a function $T:\{2,3,4,\dots\}\to[1,\infty)$. Its \emph{capacity} is $K(g)=(g-1)/T(g)$, so $0<K(g)\le g-1$. A \emph{$T$-counterexample} is a triple $(D,w,g)$, where $g\ge2$ is an integer, $D$ is a digraph with $g(D)\ge g$, and $w$ is a weighting of $D$ with $\val_g(D,w)>T(g)$. It is \emph{minimal} if no $T$-counterexample $(D',w',g')$ has fewer vertices than $D$ (for any $g'$).
\end{definition}
So there is no $T$-counterexample if and only if $\tau_g\le T(g)$ for all $g\ge2$; and if there is one, there is a minimal one.

\begin{setting}\label{set:G}
In Part~\ref{part:one} the following is fixed: a target $T$ with capacity $K(\cdot)$, and a minimal $T$-counterexample $(G,w,g)$ with $w(V(G))=1$. We write $V=V(G)$, $\ell=g-1$, and
\[ K=K(g),\qquad q=1-\frac1K,\qquad \rs=T(g)=\frac\ell K,\qquad r=\min_{v\in V}\Bigl(w\bigl(N^+(v)\bigr)+\frac{w(v)}\ell\Bigr),\qquad\rho=\ell\,r . \]
So $\rho>\rs\ge1$, that is, $r>1/K$. Neighbourhoods, distances and balls refer to $G$ unless another digraph is indicated.
\end{setting}
Scaling the weighting does not change the value, so $w(V)=1$ is no restriction. The quantity $w(N^+(v))+w(v)/\ell$ is the \emph{closed out-weight} of $v$. We use $1/\ell$ as the unit of weight and write $\langle S\rangle=\ell\,w(S)$ for a set $S$ of vertices; every closed out-weight is at least $\rho>\rs$ units.

\begin{lemma}\label{lem:min}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(minimality)} Let $D$ be a digraph with fewer vertices than $G$, let $g'\ge2$ be an integer with $g(D)\ge g'$, and let $\omega:V(D)\to[0,\infty)$. Then some $v\in V(D)$ has
\[ \omega\bigl(N^+_D(v)\bigr)+\frac{\omega(v)}{g'-1}\ \le\ \frac{\omega(V(D))}{K(g')}. \]
\item $w(x)>0$ for every $x\in V$; every vertex has an out-neighbour; $|V|\ge2$; and $\ell\ge2$. Consequently $1<K\le\ell$ and $0<q<1$.
\item \textup{(expansion)} If $\emptyset\ne X\subsetneq V$, then some $x\in X$ has $w\bigl(N^+(x)\setminus X\bigr)\ge r-w(X)/K>(1-w(X))/K$.
\item \textup{(growth)} For every vertex $y$ and every integer $j\ge1$, $1-w\bigl(B^+_j(y)\bigr)<q^{\,j}\,\bigl(1-w(y)\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\omega(V(D))=0$, both sides are $0$. Otherwise $\omega$ is a weighting; if the claim failed, every $v$ would have $\omega(v)+(g'-1)\,\omega(N^+_D(v))>T(g')\,\omega(V(D))$, and $(D,\omega,g')$ would be a $T$-counterexample with fewer vertices than $G$.

(b) Suppose $w(x)=0$. Then $V\ne\{x\}$, and in $G-x$ with the weighting $w|_{V\setminus\{x\}}$ all loads and the total weight are the same as in $G$, and $g(G-x)\ge g$: a $T$-counterexample with fewer vertices. So all weights are positive. For every $v$ we have $w(v)+\ell\,w(N^+(v))\ge\rho>1\ge w(v)$, so $N^+(v)\ne\emptyset$, and $|V|\ge2$. If $\ell=1$, then $w(v)+w(N^+(v))\le1\le T(2)$ for every $v$, which is impossible. Finally $K\le\ell$ because $T(g)\ge1$, and $\frac1K<r\le1-w(v)+\frac{w(v)}\ell<1$ for any vertex $v$, so $K>1$.

(c) $G[X]$ has fewer vertices than $G$ and girth at least $g$. By (a) with $g'=g$ and $\omega=w|_X$, some $x\in X$ has $w(N^+(x)\cap X)+w(x)/\ell\le w(X)/K$. Subtract this from $w(N^+(x))+w(x)/\ell\ge r$, and use $r>1/K$.

(d) Let $P_j=1-w(B^+_j(y))$; so $P_0=1-w(y)>0$ by (b). We show $P_{j+1}<q\,P_j$ if $P_j>0$, and $P_{j+1}=0$ if $P_j=0$. Let $X=B^+_j(y)$. If $X=V$, then $P_{j+1}=P_j=0$. Otherwise $N^+(X)\setminus X\subseteq B^+_{j+1}(y)\setminus X$, so by (c), $P_{j+1}\le P_j-w(N^+(X)\setminus X)<P_j-(1-w(X))/K=q\,P_j$.
\end{proof}

\begin{lemma}[cut]\label{lem:cut}
Let $H$ be a digraph with fewer vertices than $G$, let $g'$ be an integer with $2\le g'\le g$ and $g(H)\ge g'$, let $\omega:V(H)\to[0,\infty)$, and let $\underline\omega$ be a real number with $\omega\bigl(N^+_H(v)\bigr)+\omega(v)/(g'-1)\ge\underline\omega$ for every $v\in V(H)$. Then $K(g')\,\underline\omega\le\omega(V(H))$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:min}(a) some $v$ has $\omega(N^+_H(v))+\omega(v)/(g'-1)\le\omega(V(H))/K(g')$, and the left side is at least $\underline\omega$.
\end{proof}
All bounds of Part~\ref{part:one} are instances of Lemma~\ref{lem:cut}: a \emph{cut} is a digraph $H$ built from a part of $G$, with a weighting $\omega$ in which every vertex has closed out-weight at least $\underline\omega$; the term $\omega(v)/(g'-1)$ is the \emph{own term} of $v$, and it is at least $\omega(v)/\ell$.

\subsection{The half-ball lemma and small girth}
The next definition and lemma are stated for an arbitrary digraph $D$ with a weighting $w$; they do not refer to Setting~\ref{set:G}.
\begin{definition}\label{def:beta}
For a vertex $x$ and an integer $j\ge0$ let $\beta_j(x)=\tfrac12\,w(x)+w\bigl(B^+_j(x)\setminus\{x\}\bigr)$.
\end{definition}

\begin{lemma}[half-ball]\label{lem:half}
Let $D$ be a digraph with $g(D)\ge g$, let $w$ be a weighting of $D$, and let $i,j\ge0$ be integers with $i+j\le g-1$. Then some vertex $x$ satisfies $\beta_i(x)+\beta_j(x)\le w(V(D))$.
\end{lemma}
\begin{proof}
Let $x$ be a vertex. If some $z\ne x$ lies in $B^+_i(x)\cap B^-_j(x)$, there is a closed walk of length at most $i+j<g$, contradicting Lemma~\ref{lem:W}. So $B^+_i(x)\setminus\{x\}$, $B^-_j(x)\setminus\{x\}$ and $\{x\}$ are disjoint, and
$w(B^+_i(x)\setminus\{x\})+w(B^-_j(x)\setminus\{x\})+w(x)\le w(V(D))$.
Multiply by $w(x)$ and sum over $x$. The sum of $w(x)\,w(B^-_j(x)\setminus\{x\})$ equals the sum of $w(x)\,w(B^+_j(x)\setminus\{x\})$: both are the sum of $w(x)w(z)$ over the ordered pairs $(z,x)$ with $1\le\dist(z,x)\le j$. Hence $\sum_xw(x)\bigl(\beta_i(x)+\beta_j(x)\bigr)\le w(V(D))^2$, and the claim follows because $\sum_xw(x)=w(V(D))>0$.
\end{proof}

\begin{proposition}\label{prop:A}
In Setting~\ref{set:G}, let $i,j\ge1$ be integers with $i+j\le\ell$. Then $q^{\,i}+q^{\,j}>1$. In particular $q^{\,j}>\frac12$ for $0\le j\le\lfloor\ell/2\rfloor$, and $\ell\ge3$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:half}, some vertex $o$ has $\beta_i(o)+\beta_j(o)\le1$. By Lemma~\ref{lem:min}(d), $\beta_j(o)=w(B^+_j(o))-\tfrac12w(o)>1-q^{\,j}(1-w(o))-\tfrac12w(o)$, and the same holds for $i$. Adding, $1>2-(q^{\,i}+q^{\,j})(1-w(o))-w(o)$, that is $(q^{\,i}+q^{\,j})(1-w(o))>1-w(o)$; and $w(o)<1$. For the second statement take $i=j$. If $\ell=2$ (Lemma~\ref{lem:min}(b) gives $\ell\ge2$), then $i=j=1$ gives $q>\frac12$, that is $K>2=\ell$, contradicting $K\le\ell$.
\end{proof}

For $2\le\ell\le7$ let $\thb_\ell$ be the number in Table~\ref{tab:theta}; it is a rational number with denominator dividing $10^{18}$.
\begin{table}[ht]
\caption{The numbers $\thb_\ell$ of Proposition~\ref{prop:smallg} and $C(\ell+1)=\ell+1-1/\thb_\ell$ (to three decimals).}\label{tab:theta}
\small
\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}r l l@{\qquad}r l l@{}}
\toprule
$\ell$ & $\thb_\ell$ & $C(\ell+1)$ & $\ell$ & $\thb_\ell$ & $C(\ell+1)$\\
\midrule
2 & $0.500000000000000002$ & $1.000$ & 5 & $0.245122333753307266$ & $1.920$\\
3 & $0.381966011250105152$ & $1.382$ & 6 & $0.206299474015900290$ & $2.153$\\
4 & $0.292893218813452546$ & $1.586$ & 7 & $0.180827486603835561$ & $2.470$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[small girth]\label{prop:smallg}
For $2\le\ell\le7$: $0<\thb_\ell<1$, $\ell\,\thb_\ell\ge1$ and $(1-\thb_\ell)^{\lfloor\ell/2\rfloor}+(1-\thb_\ell)^{\lceil\ell/2\rceil}\le1$. Consequently, if $T(g)=(g-1)\,\thb_{g-1}$ for $3\le g\le8$, then every minimal $T$-counterexample has $g\ge9$.
\end{proposition}
\begin{proof}
The inequalities are between rational numbers and are checked in exact arithmetic. Let $(G,w,g)$ be a minimal $T$-counterexample with $g\le8$; then $3\le\ell\le7$ by Proposition~\ref{prop:A}, $K=1/\thb_\ell$ and $q=1-\thb_\ell$, and Proposition~\ref{prop:A} with $i=\lfloor\ell/2\rfloor$, $j=\lceil\ell/2\rceil$ gives $q^{\,i}+q^{\,j}>1$, a contradiction.
\end{proof}

\subsection{Levels and surplus}\label{sec:levels}
\begin{definition}[root, levels, surplus, radius]\label{def:levels}
By Lemma~\ref{lem:half} with $i=\lfloor\ell/2\rfloor$ and $j=\lceil\ell/2\rceil$ there is a vertex $o$, the \emph{root}, with
\begin{equation}\label{eq:root}
\beta_{\lfloor\ell/2\rfloor}(o)+\beta_{\lceil\ell/2\rceil}(o)\ \le\ 1.
\end{equation}
Fix such a vertex. For a vertex $z$ and an integer $j\ge0$ let
\[ \lev(z)=\dist(o,z),\qquad\Lambda_j=\{z\in V:\ \lev(z)=j\},\qquad\lambda_j=\langle\Lambda_j\rangle=\ell\,w(\Lambda_j). \]
The \emph{surplus} of the first $j$ levels is
\[ u_j=\tfrac12\lambda_0+\lambda_1+\dots+\lambda_j-j=\ell\,\beta_j(o)-j\qquad(j\ge0), \]
and the \emph{radius} $d$ is the least integer $j\ge1$ with $u_j\le0$.
\end{definition}
For $j\ge0$ let $\psi_j=\max\bigl(0,\ \ell(1-q^{\,j})-j\bigr)$ (the \emph{floor}). The radius exists and $d\le\lceil\ell/2\rceil$: by \eqref{eq:root}, $u_{\lfloor\ell/2\rfloor}+u_{\lceil\ell/2\rceil}\le\ell-\lfloor\ell/2\rfloor-\lceil\ell/2\rceil=0$, so one of the two is at most $0$; and $\lfloor\ell/2\rfloor\ge1$. Figure~\ref{fig:levels} shows the typical picture.

\input{fig_levels}

\begin{lemma}\label{lem:levels}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $u_0>0$, $u_j>0$ for $1\le j<d$, and $u_d\le0$; and $2\le d\le\lceil\ell/2\rceil$.
\item If $\ell$ is odd and $d=(\ell+1)/2$, then $u_{d-1}+u_d\le0$.
\item If $xz$ is an arc and $\lev(x)\le d$, then $1\le\lev(z)\le\lev(x)+1$.
\item For $j\ge1$, $\lambda_j=u_j-u_{j-1}+1$; and $\langle\Lambda_{i+1}\cup\dots\cup\Lambda_j\rangle=(j-i)+u_j-u_i$ for $0\le i<j$.
\item \textup{(floor)} $u_j>\psi_j$ for $1\le j\le d-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $u_0=\frac12\ell\,w(o)>0$ by Lemma~\ref{lem:min}(b), and the rest of the first statement is the choice of $d$. Since $\Lambda_1=N^+(o)$ and $w(o)+\ell\,w(N^+(o))\ge\rho>1$, we have $\lambda_1>1-\lambda_0/\ell$, so $u_1>\lambda_0(\frac12-\frac1\ell)\ge0$; hence $d\ge2$.

(b) Here $d-1=\lfloor\ell/2\rfloor$ and $d=\lceil\ell/2\rceil$, so the claim is \eqref{eq:root}.

(c) A walk from $o$ to $x$ of length $\lev(x)$, followed by the arc $xz$, is a walk from $o$ to $z$; so $\lev(z)\le\lev(x)+1$. If $z=o$, this walk is closed, of length $\lev(x)+1\le\lceil\ell/2\rceil+1\le\ell<g$ (as $\ell\ge3$), contradicting Lemma~\ref{lem:W}.

(d) follows from the definition of $u_j$.

(e) Let $1\le j\le d-1$; then $j\le\lfloor\ell/2\rfloor$ and $u_j>0$. By Lemma~\ref{lem:min}(d) and Proposition~\ref{prop:A},
$(j+u_j)/\ell=\beta_j(o)=w(B^+_j(o))-\tfrac12w(o)>1-q^{\,j}+w(o)\bigl(q^{\,j}-\tfrac12\bigr)\ge1-q^{\,j}$.
\end{proof}

%% file: girth_v11/fig_levels.tex
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=1.2cm,>=Stealth,font=\small]
\foreach \j/\h in {1/1.30,2/1.25,3/1.15,4/1.05,5/0.95,6/0.90,7/0.85,8/0.80,9/0.70,10/0.75}{
  \fill[black!12] (\j-0.38,0) rectangle (\j+0.38,\h);
  \draw (\j-0.38,0) rectangle (\j+0.38,\h);
  \node[below] at (\j,0) {\j};}
\fill[black!12] (-0.38,0) rectangle (0.38,0.15); \draw (-0.38,0) rectangle (0.38,0.15); \node[below] at (0,0) {0};
\draw[->] (-0.8,0)--(11.1,0) node[right] {$j$};
\draw[->] (-0.8,0)--(-0.8,1.6) node[above] {$\lambda_j$};
\draw[dashed] (-0.8,1)--(10.8,1) node[right] {$1$};
\draw (-0.86,1)--(-0.74,1);
\node[left] at (-0.8,1.3) {$\rs$}; \draw (-0.86,1.3)--(-0.74,1.3);
\begin{scope}[yshift=-2.1cm]
\draw[->] (-0.8,0)--(11.1,0) node[right] {$j$};
\draw[->] (-0.8,-0.35)--(-0.8,1.0) node[above] {$u_j$};
\draw[thick] plot coordinates {(0,0.075) (1,0.375) (2,0.625) (3,0.775) (4,0.825) (5,0.775) (6,0.675) (7,0.525) (8,0.325) (9,0.025) (10,-0.225)};
\foreach \j/\u in {0/0.075,1/0.375,2/0.625,3/0.775,4/0.825,5/0.775,6/0.675,7/0.525,8/0.325,9/0.025,10/-0.225}{\fill (\j,\u) circle (1.5pt);}
\node[right] at (10.15,-0.225) {$u_d\le0$};
\foreach \j in {0,1,...,10}{\draw (\j,0)--(\j,-0.03);}
\node[above] at (10,0.03) {$d$};
\end{scope}
\end{tikzpicture}
\caption{Levels around the root (schematic): the weights $\lambda_j$ in units of $1/\ell$ and the surplus $u_j=u_{j-1}+\lambda_j-1$; the radius $d$ is the first $j\ge1$ with $u_j\le0$.}\label{fig:levels}
\end{figure}

%% file: girth_v11/p1_cuts.tex
\section{The cuts}\label{sec:cuts}
We work in Setting~\ref{set:G}, with the root $o$, the levels $\Lambda_j$ and the radius $d$ of Definition~\ref{def:levels}. Throughout, $j$ is an integer with $1\le j\le d-1$, and a cut \emph{at level $j$} is built from the levels $1,\dots,j$; by Lemma~\ref{lem:levels}(c) every out-neighbour of a vertex of level $i\le d-1$ has level between $1$ and $i+1$. So a cut at level $j$ \emph{cuts off} the level $\Lambda_{j+1}$, and what it proves is a lower bound for $\lambda_{j+1}$. The root is never part of a cut: wherever levels are listed by their indices, only the indices $\ge1$ are meant (a list such as ``levels $j-3$, $j-2$'' may be shorter or empty for small $j$).

\begin{definition}[depth]\label{def:depth}
For a vertex $v$ with $1\le\lev(v)\le d$ let $\dep(v)=\lev(v)-\min\{\lev(z):\ z\in N^+(v)\}\in\{-1,0,1,\dots\}$, and for integers $j,k$ let $\varphi_{j,k}=\{v\in\Lambda_j:\ \dep(v)\ge k\}$.
\end{definition}
So $\varphi_{j,1}$ is the set of vertices of level $j$ with an out-neighbour in a lower level; a vertex of $\Lambda_j\setminus\varphi_{j,1}$ has all its out-neighbours in $\Lambda_j\cup\Lambda_{j+1}$. Note $\varphi_{1,1}=\emptyset$: an out-neighbour of a vertex of $\Lambda_1$ at level $0$ would be the root, which Lemma~\ref{lem:levels}(c) excludes.

The five cuts are called $C(\infty,j)$, $C(\infty,1)$, $C(1,1)$, $\DC(1,1)$ ($\mathrm D$ for \emph{diluted}) and $C(2,1)$; the names are only names.

\subsection{Two cuts without new arcs: \texorpdfstring{$C(\infty,j)$ and $C(\infty,1)$}{C(inf,j) and C(inf,1)}}
\begin{proposition}[plain cut $C(\infty,j)$; top level alone $C(\infty,1)$]\label{prop:plain}
Let $1\le j\le d-1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K\,(\rho-\lambda_{j+1})\ \le\ \langle\Lambda_1\cup\dots\cup\Lambda_j\rangle$.
\item If $\Lambda_j\ne\varphi_{j,1}$, then $K\,\bigl(\rho-\lambda_{j+1}-\langle\varphi_{j,1}\rangle\bigr)\ \le\ \lambda_j-\langle\varphi_{j,1}\rangle$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $X=\Lambda_1\cup\dots\cup\Lambda_j$ and $H=G[X]$, $\omega=w|_X$. A vertex of $X$ has all its out-neighbours in $X\cup\Lambda_{j+1}$, so its closed out-weight in $H$ is at least $r-w(\Lambda_{j+1})$. If this is positive, Lemma~\ref{lem:cut} with $g'=g$ gives $K\,(r-w(\Lambda_{j+1}))\le w(X)$; multiply by $\ell$. Otherwise the left side of (a) is at most $0$.

(b) Let $B=\Lambda_j\setminus\varphi_{j,1}$ and $H=G[B]$, $\omega=w|_B$. A vertex of $B$ has all its out-neighbours in $\Lambda_j\cup\Lambda_{j+1}$, so in $H$ it loses at most $w(\Lambda_{j+1})+w(\varphi_{j,1})$, and Lemma~\ref{lem:cut} gives $K\,\bigl(r-w(\Lambda_{j+1})-w(\varphi_{j,1})\bigr)\le w(B)$ as in (a).
\end{proof}
\subsection{Dilution}
\begin{lemma}[greedy order]\label{lem:greedy}
Let $\emptyset\ne B\subsetneq V$. A \emph{greedy order} of $B$ is an enumeration $x_1,\dots,x_n$ of $B$ such that for every $i$ the vertex $x_i$ minimises $w\bigl(N^+(v)\cap\{x_i,\dots,x_n\}\bigr)+w(v)/\ell$ over $v\in\{x_i,\dots,x_n\}$. For such an order and $1\le i\le n$,
\[ w\bigl(N^+(x_i)\cap\{x_{i+1},\dots,x_n\}\bigr)+\frac{w(x_i)}{\ell}\ \le\ \frac{w(B)}{K}. \]
\end{lemma}
\begin{proof}
Let $X=\{x_i,\dots,x_n\}$. $G[X]$ has fewer vertices than $G$ and girth at least $g$. By Lemma~\ref{lem:min}(a) some $v\in X$ has $w(N^+(v)\cap X)+w(v)/\ell\le w(X)/K\le w(B)/K$; the vertex $x_i$ has the least such value, and $x_i\notin N^+(x_i)$.
\end{proof}
A cut is \emph{diluted} if it keeps only an initial segment of a greedy order of a part $B$ of its top level, the last kept vertex with a fraction of its weight.

\begin{definition}[dilution data]\label{def:dil}
Let $B\subseteq\Lambda_j$. If $B\ne\emptyset$, \emph{dilution data} for $B$ are: a greedy order $x_1,\dots,x_n$ of $B$, an index $1\le i\le n$ and a number $\theta\in(0,1]$. We put $K_{\rm top}=\{x_1,\dots,x_i\}$ (the \emph{kept} top vertices), $E=B\setminus K_{\rm top}$, $w_K=w(x_1)+\dots+w(x_{i-1})+\theta\,w(x_i)$ (the \emph{kept weight}), and $\bar\Delta=\langle B\rangle/K$ (the \emph{leak}). The data are \emph{trivial} if $i=n$ and $\theta=1$; then we put $\bar\Delta=0$ instead. If $B=\emptyset$ there are no data, and we put $K_{\rm top}=E=\emptyset$, $w_K=0$ and $\bar\Delta=0$. In a cut with these data the vertex $x_i$ has the weight $\theta\,w(x_i)$, and for $v\in K_{\rm top}$ we write, with $[\,\cdot\,]$ equal to $1$ if the statement in the brackets holds and to $0$ otherwise,
\[ \Delta(v)=w\bigl(N^+(v)\cap E\bigr)+(1-\theta)\,w(x_i)\Bigl(\bigl[x_i\in N^+(v)\bigr]+\frac{[v=x_i]}{\ell}\Bigr) \]
for what $v$ loses to the deleted part of $B$, including the lost part of its own term. Then $\ell\,\Delta(v)\le\bar\Delta$ for every $v\in K_{\rm top}$: for trivial data $\Delta(v)=0$; otherwise, if $v=x_k$ with $k<i$, then $E$ and $x_i$ come after $v$ in the order, so $\Delta(v)\le w(N^+(x_k)\cap\{x_{k+1},\dots,x_n\})\le w(B)/K$ by Lemma~\ref{lem:greedy}; and $\Delta(x_i)\le w(N^+(x_i)\cap\{x_{i+1},\dots,x_n\})+w(x_i)/\ell\le w(B)/K$.
\end{definition}
Every number in $(0,\langle B\rangle]$ is the kept weight $\ell\,w_K$ of some dilution data.

\subsection{Girth \texorpdfstring{$\lceil g/2\rceil$}{g/2}: the cuts \texorpdfstring{$C(1,1)$ and $\DC(1,1)$}{C(1,1) and DC(1,1)}}\label{sec:walk}
\begin{definition}[typed arcs]\label{def:walkarcs}
Let $D$ be a digraph and $t\in\{1,2,3\}$. An \emph{arc of type $t$} (with respect to $D$) is an ordered pair $xz$ of distinct vertices of $D$ such that $D$ has a walk of length $t$ from $x$ to $z$, and no shorter one. Without mention of $D$, types are taken with respect to $G$.
\end{definition}

\begin{lemma}[walk closure]\label{lem:pair}
Let $D$ be a digraph, $\lev$ a map from $V(D)$ to the integers, $H$ a digraph with $V(H)\subseteq V(D)$ in which every arc has a type with respect to $D$, and $a$ an integer such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every arc $xz$ of $H$ of type $3$ has $\lev(x)\ge a>\lev(z)$;
\item every arc $xz$ of $H$ with $\lev(x)<a\le\lev(z)$ has type $1$.
\end{enumerate}
Then $g(H)\ge\lceil g(D)/2\rceil$.
\end{lemma}
\begin{proof}
Let $\mathcal C$ be a cycle of $H$ with $n_t$ arcs of type $t$, so of length $n_1+n_2+n_3$. Replacing every arc by a walk of its type gives a closed walk of $D$ of length $n_1+2n_2+3n_3\ge g(D)$ (Lemma~\ref{lem:W}). The arcs of $\mathcal C$ from a level $\ge a$ to a level $<a$ are as many as those from a level $<a$ to a level $\ge a$. The former include all arcs of type $3$, by (i); the latter all have type $1$, by (ii). Hence $n_3\le n_1$ and $g(D)\le n_1+2n_2+3n_3\le2(n_1+n_2+n_3)$.
\end{proof}

\begin{lemma}[two steps]\label{lem:twostep}
Let $v\in V$, $X\subseteq N^+(v)$, $x=w(X)$ and $a=w(N^+(v))$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $X\ne\emptyset$, then $v\notin N^+(X)$ and $w\bigl(N^+(X)\setminus X\bigr)\ge r-x/K$.
\item Let $\sigma_A>0$, $\sigma=(1+q)\sigma_A$, $s\ge\sigma_A$, and $\gamma>0$ with $(1+q)\gamma\le\ell$. Then $\sigma a+s\,w(v)/\gamma\ge\sigma r$, and $\sigma_A\bigl(x+r-x/K\bigr)+q\sigma_A(a-x)+s\,w(v)/\gamma\ge\sigma r$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $v\in N^+(y)$ for some $y\in N^+(v)$, then $G$ has a closed walk of length $2<g$. So $v\notin X\cup N^+(X)$, $X\ne V$, and Lemma~\ref{lem:min}(c) gives the inequality.
(b) Recall $a+w(v)/\ell\ge r$. First: $s/\gamma\ge\sigma_A/\gamma\ge\sigma/\ell$, so the left side is at least $\sigma(a+w(v)/\ell)\ge\sigma r$. Second: as $1-1/K=q$, the $x$-terms cancel and the left side is $\sigma_A(r+qa)+s\,w(v)/\gamma\ge\sigma_A\bigl(r+q(r-w(v)/\ell)\bigr)+\sigma_Aw(v)/\ell\ge(1+q)\sigma_Ar$.
\end{proof}
Below, $\gamma=\lceil g/2\rceil-1$: the own term in Lemma~\ref{lem:cut} at girth $\lceil g/2\rceil$ is $\omega(v)/(\lceil g/2\rceil-1)$, and $\ell/(\lceil g/2\rceil-1)\ge2\ge1+q$.

\begin{definition}[the cuts $C(1,1)$ and $\DC(1,1)$]\label{def:DC11}
Let $1\le j\le d-1$. Put $P=\varphi_{j,1}$ and $B=\Lambda_j\setminus P$. The cut has two forms, the \emph{undiluted} $C(1,1)$ (any $j$) and the \emph{diluted} $\DC(1,1)$ ($j\ge2$):
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
& $C(1,1)$ & $\DC(1,1)$\\
\midrule
removed vertices $Q$ & $\emptyset$ & $\varphi_{j-1,1}$\\
folded vertices $Z$ & $\varphi_{j+1,1}$ & $\emptyset$\\
dilution data for $B$ (Definition~\ref{def:dil}) & trivial & any ($B\ne\emptyset$)\\
deep levels (scale $\sigma_A$) & $1,\dots,j-2$ & $1,\dots,j-3$\\
buffer level (scale $\sigma$) & $j-1$ & $j-2$\\
middle level (scale $c$) & none & $j-1$\\
\bottomrule
\end{tabular}
\end{center}
Let $t=j-2$ (undiluted), $t=j-3$ (diluted): the deep levels are $1,\dots,t$ (none if $t\le0$).
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item \emph{Hosts.} For $u\in Q$ fix $h(u)\in N^+(u)$ with $\lev(h(u))\le j-2$. For $u\in P\cup Z$ let $h(u)$ be the first of the following that exists: (1) an out-neighbour of $u$ at a level $\le j-1$ outside $Q$; (2) undiluted only: an out-neighbour of $u$ in $B$; (3) $h(u')$ for an out-neighbour $u'$ of $u$ in $P$ (undiluted) or in $Q$ (diluted).
\item \emph{Arcs.} $Y=(\Lambda_1\cup\dots\cup\Lambda_{j-1})\setminus Q\ \cup\ K_{\rm top}$. The digraph $H$ has vertex set $Y$ and the arcs: the arcs of $G$ inside $Y$; the \emph{transfer arcs} $x\,h(u)$ for $x\in Y$ and $u\in(P\cup Q\cup Z)\cap N^+(x)$; and the \emph{expansion arcs} $x\,z'$ for $x\in Y$ with $\lev(x)\le j-1$, $y\in N^+(x)$ with $\lev(y)\le t$, and $z'\in N^+(y)$. None is a loop, as $G$ has no closed walk of length at most $3$.
\item \emph{Weighting.} Let $\eta=\lambda_j-\langle P\rangle-\ell\,w_K$ (the deleted weight of $B$; $\eta=0$ if undiluted), $N=\rho-\lambda_{j+1}+\langle Z\rangle-\bar\Delta$, $\sigma_A=N/(\rho(1+q))$, $\sigma=N/\rho$, $c=N/(\rho-\eta)$, $c^+=\max(1,c)$, and
\[ \omega(v)=\varsigma(v)\,w(v)\,\theta^{[v=x_i]}+\sum_{u\in Q:\,h(u)=v}c\,w(u)+\sum_{u\in P\cup Z:\,h(u)=v}c^+w(u)\qquad(v\in Y), \]
where the scale $\varsigma$ is $\sigma_A$ on the deep levels, $\sigma$ on the buffer level, $c$ on the middle level and $c^+$ on $K_{\rm top}$.
\end{enumerate}
\end{definition}
Figure~\ref{fig:walk} shows $C(1,1)$. In $\DC(1,1)$ the level $j-1$ loses the deleted top weight $\eta$ and is paid by the scale $c$, and its vertices with an arc down are removed like those of $P$. For $j\le3$ it has no deep levels, hence no expansion arcs, and for $j=2$ also no buffer level and $Q=\varphi_{1,1}=\emptyset$.

\input{fig_walk}

\begin{theorem}[$C(1,1)$ and $\DC(1,1)$]\label{thm:DC11}
In Definition~\ref{def:DC11}, if $\eta<\rho$ and $N>0$, then
\begin{equation}\label{eq:DC11}
K\bigl(\lceil g/2\rceil\bigr)\,N\ \le\ \frac{N\,A_{\rm deep}}{\rho(1+q)}+\frac{N\,A_{\rm buf}}{\rho}+\frac{N\,A_{\rm mid}}{\rho-\eta}+\max\Bigl(1,\frac N{\rho-\eta}\Bigr)\bigl(\ell\,w_K+\langle P\rangle+\langle Z\rangle\bigr),
\end{equation}
where $A_{\rm deep}$, $A_{\rm buf}$, $A_{\rm mid}$ are the weights $\langle\cdot\rangle$ of the deep levels, the buffer level and the middle level ($A_{\rm mid}=0$ if undiluted). Undiluted, the last bracket is $\lambda_j+\langle\varphi_{j+1,1}\rangle$ and $N=\rho-\lambda_{j+1}+\langle\varphi_{j+1,1}\rangle$; diluted, $N=\rho-\lambda_{j+1}-\bar\Delta$.
\end{theorem}
\begin{proof}
\emph{Well defined.} A vertex of $Q$ has an out-neighbour at a level $\le j-2$. A vertex of $P$ has an out-neighbour at a level $\le j-1$; if all of them lie in $Q$, case (3) of (V1) applies. Undiluted, $Q=\emptyset$, and a vertex of $Z=\varphi_{j+1,1}$ has an out-neighbour at a level $\le j$: in a level $\le j-1$, in $B$, or in $P$. So every host exists and lies in $Y$, at a level $\le j-1$ except the hosts in $B$. As $o\notin Y$, $H$ has fewer vertices than $G$; and $Y\ne\emptyset$ ($\Lambda_1\subseteq Y$ if $j\ge2$; for $j=1$, $Y=\Lambda_1=B$).

\emph{Girth.} Apply Lemma~\ref{lem:pair} with $D=G$ and $a=t+2$ (that is, $j$ if undiluted and $j-1$ if diluted). Arcs of $H$ that are not arcs of $G$ are built from walks of length $2$, except the transfer arcs of case (3) of (V1), built from a walk $x,u,u',h(u')$; so only those can have type $3$. Such an arc starts at an in-neighbour $x$ of $u$: undiluted, $u$ is cut off, so $\lev(x)=j$; diluted, $u\in P$, so $\lev(x)\ge j-1$. It ends at a level $\le j-1$, resp.\ $\le j-2$. So (i) holds. For (ii), let $xz$ be an arc of $H$ with $\lev(x)\le t+1<\lev(z)$. It is not an expansion arc, as those end at a level $\le t+1$. Nor is it a transfer arc: the removed out-neighbours of $x$ lie in $P$ (undiluted, $x\in\Lambda_{j-1}$) or in $Q$ (diluted), and their hosts lie at a level $\le t+1$; the hosts in $B$ belong to cut-off vertices, whose in-neighbours are at level $j$. So $xz$ is an arc of $G$, and $g(H)\ge\lceil g(G)/2\rceil\ge\lceil g/2\rceil$.

\emph{Loads.} Let $\gamma=\lceil g/2\rceil-1$. We show $\omega(N^+_H(v))+\omega(v)/\gamma\ge N/\ell$ for every $v\in Y$. An out-neighbour $u$ of $v$ is \emph{carried} by $y'\in N^+_H(v)$ if $u=y'\in Y$, or $u\in P\cup Q\cup Z$ and $y'=h(u)$. Distinct out-neighbours of $v$ contribute distinct terms to $\omega(N^+_H(v))$: own weights of out-neighbours in $Y$, and moved weights. Note $\sigma_A\le\sigma\le c\le c^+$, as $0\le\eta<\rho$.
\begin{itemize}
\item $v\in K_{\rm top}$. Then $N^+(v)\subseteq\Lambda_j\cup\Lambda_{j+1}$. Out-neighbours in $K_{\rm top}$, $P$ and $Z$ are carried at scale $c^+\ge1$; the loss to $E$, to the missing part of $x_i$ and to the own term is $\Delta(v)\le\bar\Delta/\ell$; the rest of $\Lambda_{j+1}$ is lost. So the load is at least $r-(\lambda_{j+1}-\langle Z\rangle+\bar\Delta)/\ell=N/\ell$.
\item Diluted, $v\in\Lambda_{j-1}\setminus Q$. Then $\dep(v)\le0$, so $N^+(v)\subseteq\Lambda_{j-1}\cup\Lambda_j$. Out-neighbours in $\Lambda_{j-1}$ are carried at scale $c$ (by themselves, or through $Q$); those in $K_{\rm top}$ and $P$ at scale $c^+$; those in $E$ and the missing part of $x_i$ weigh at most $\eta/\ell$. So the load is at least $c\,(r-\eta/\ell)=N/\ell$.
\item Every other $v$ (undiluted: levels $\le j-1$; diluted: levels $\le j-2$). Nothing of $N^+(v)$ is lost: its vertices lie in levels $\le j$ (undiluted) or $\le j-1$ (diluted) and are carried, by themselves or through $P$ or $Q$. Let $X=N^+(v)\cap(\Lambda_1\cup\dots\cup\Lambda_t)$, $x=w(X)$, $a=w(N^+(v))$ and $W=N^+(v)\setminus X$. The vertices of $X$ are at scale $\sigma_A$, and those of $W$ are carried at a scale $\ge\sigma$. If $X=\emptyset$, then $\omega(N^+_H(v))\ge\sigma a$, and the first inequality of Lemma~\ref{lem:twostep}(b) gives the load $\sigma r=N/\ell$ (the own scale is $\ge\sigma_A$). If $X\ne\emptyset$, the expansion arcs put $N^+(X)\setminus X$ into $N^+_H(v)$: it lies in levels $\le t+1$, which contain no removed vertex, it avoids $v$ by Lemma~\ref{lem:twostep}(a), and its scales are $\ge\sigma_A$. Count the vertices of $X\cup N^+(X)$ at $\sigma_A$, and what the carriers of $W$ carry once more at $\sigma-\sigma_A=q\sigma_A$ (their own scales are $\ge\sigma$, and moved weights are counted at $c$ or $c^+$):
\[ \omega\bigl(N^+_H(v)\bigr)\ \ge\ \sigma_A\bigl(x+w(N^+(X)\setminus X)\bigr)+q\sigma_A(a-x)\ \ge\ \sigma_A\bigl(x+r-x/K\bigr)+q\sigma_A(a-x), \]
and the second inequality of Lemma~\ref{lem:twostep}(b) gives the load $\sigma r=N/\ell$.
\end{itemize}
These cases cover $Y$.

\emph{Weight.} Counting every vertex at its scale and the moved weight in full, $\ell\,\omega(Y)$ is at most the right side of \eqref{eq:DC11}; the weight moved from $Q\subseteq\Lambda_{j-1}$ is counted at scale $c$, as part of the middle level. Lemma~\ref{lem:cut} with $g'=\lceil g/2\rceil$ with $\underline\omega=N/\ell$ gives $K(\lceil g/2\rceil)\,N/\ell\le\omega(Y)$; multiply by $\ell$.
\end{proof}

\subsection{Girth \texorpdfstring{$\lceil 2g/3\rceil$}{2g/3}: the cut \texorpdfstring{$C(2,1)$}{C(2,1)}}\label{sec:dc21}
\begin{lemma}[lifting]\label{lem:lift}
Let $H$ be a digraph with $V(H)\subseteq\Lambda_1\cup\dots\cup\Lambda_{d-1}$ such that every arc $xz$ of $H$ either is an arc of $G$, or satisfies $\lev(z)\le\lev(x)-1$ and is the shortcut of a walk $x,y,z$ of $G$. Then $g(H)\ge\lceil 2g/3\rceil$.
\end{lemma}
\begin{proof}
Let $\mathcal C$ be a cycle of $H$ of length $n$, with $a$ arcs of the second kind. Along an arc of $G$ the level rises by at most $1$ (Lemma~\ref{lem:levels}(c)); along an arc of the second kind it falls by at least $1$. The levels return to their start, so $n-a\ge a$. Replacing each arc of the second kind by its walk gives a closed walk of $G$ of length $n+a\le\frac32n$, so $\frac32n\ge g$ by Lemma~\ref{lem:W}.
\end{proof}

\begin{definition}[the cut $C(2,1)$]\label{def:DC21}
Let $2\le j\le d-1$, $P=\varphi_{j,1}$ and $B=\Lambda_j\setminus P$.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item \emph{Redirects.} For each $v\in P$ fix an out-neighbour $v^\downarrow$ of $v$ at a level $\le j-1$.
\item \emph{Relays.} Let $R=\varphi_{j-1,2}$, and for $x\in R$ fix $x^\Downarrow\in N^+(x)$ with $\lev(x^\Downarrow)\le j-3$.
\item \emph{Arcs.} $Y=\Lambda_1\cup\dots\cup\Lambda_{j-1}\cup B$. The digraph $H$ has vertex set $Y$ and the arcs: the arcs of $G$ inside $Y$; the \emph{redirect arcs} $x\,v^\downarrow$ for $x\in B$, $v\in P\cap N^+(x)$; and the \emph{relay arcs} $x\,z'$ for $x\in R$, $z'\in N^+(x^\Downarrow)$.
\item \emph{Weighting.} Let $\eta=\langle P\rangle$, $N=\rho-\lambda_{j+1}$, $c=N/(\rho-\eta)$, $c^+=\max(1,c)$, and
\[ \omega(v)=\varsigma(v)\,w(v)+c^+\!\!\sum_{u\in P:\,u^\downarrow=v}\!\!w(u)\qquad(v\in Y), \]
where the scale $\varsigma$ is $N/\rho$ on the levels $1,\dots,j-3$, $c$ on the levels $j-2$ and $j-1$, and $c^+$ on $B$.
\end{enumerate}
\end{definition}
See Figure~\ref{fig:dc21}.

\input{fig_dc21}

\begin{theorem}[$C(2,1)$]\label{thm:DC21}
In Definition~\ref{def:DC21}, if $\eta<\rho$ and $N>0$, then
\begin{equation}\label{eq:DC21}
K\bigl(\lceil 2g/3\rceil\bigr)\,N\ \le\ \frac{N\,A_{\rm deep}}{\rho}+\frac{N\,A_{\rm up}}{\rho-\eta}+\max\Bigl(1,\frac N{\rho-\eta}\Bigr)\lambda_j ,
\end{equation}
where $A_{\rm deep}$ and $A_{\rm up}$ are the weights $\langle\cdot\rangle$ of the levels $1,\dots,j-3$ and of the levels $j-2$, $j-1$ (for $j=2$: of $\Lambda_1$).
\end{theorem}
\begin{proof}
\emph{Well defined; girth.} The targets $v^\downarrow$ lie at a level $\le j-1$, and $N^+(x^\Downarrow)$ ($x\in R$) in levels $\le j-2$; so all new arcs have their ends in $Y$. Each is the shortcut of a walk of length $2$ of $G$ and drops at least one level: a redirect arc starts at level $j$ and ends at a level $\le j-1$; a relay arc drops $\lev(x)-\lev(z')\ge(j-1)-(\lev(x^\Downarrow)+1)\ge1$. None is a loop ($G$ has no closed walk of length $2$). By Lemma~\ref{lem:lift}, $g(H)\ge\lceil2g/3\rceil$; and $H$ has fewer vertices than $G$, $\emptyset\ne\Lambda_1\subseteq Y$.

\emph{Loads.} We show $\omega(N^+_H(v))+\omega(v)/\ell\ge N/\ell$ for $v\in Y$. Note $N/\rho\le c\le c^+$.
\begin{itemize}
\item $v\in B$. Then $N^+(v)\subseteq\Lambda_j\cup\Lambda_{j+1}$. Out-neighbours in $B$ are kept at scale $c^+\ge1$, and those in $P$ are carried by their targets with the factor $c^+$ (distinct out-neighbours contribute distinct terms); $\Lambda_{j+1}$ is lost. So the load is at least $r-\lambda_{j+1}/\ell=N/\ell$.
\item $v\in\Lambda_{j-1}\setminus R$. Then $N^+(v)\subseteq\Lambda_{j-2}\cup\Lambda_{j-1}\cup\Lambda_j$; what is lost is in $P$ and weighs at most $\eta/\ell$, and the rest, and $v$, have a scale $\ge c$. So the load is at least $c\,(r-\eta/\ell)=N/\ell$.
\item $v\in R$. Then $H$ contains the arc $v\,v^\Downarrow$ and the relay arcs from $v$ to all of $N^+(v^\Downarrow)$; these vertices lie in $Y$, at scales $\ge N/\rho$, and $v^\Downarrow\notin N^+(v^\Downarrow)$. So $\omega(N^+_H(v))\ge\frac N\rho\bigl(w(v^\Downarrow)+w(N^+(v^\Downarrow))\bigr)\ge\frac N\rho\,r=\frac N\ell$.
\item $\lev(v)\le j-2$. Then $N^+(v)$ lies in levels $\le j-1$, nothing is lost, and all scales are at least $N/\rho$; so the load is at least $\frac N\rho\,r=\frac N\ell$.
\end{itemize}

\emph{Weight.} Counting every vertex at its scale and the moved weight with the factor $c^+$, $\ell\,\omega(Y)$ is at most the right side of \eqref{eq:DC21} ($B$ and the moved weight of $P$ together are $\lambda_j$). Lemma~\ref{lem:cut} with $g'=\lceil2g/3\rceil$ (whose own term $\omega(v)/(g'-1)$ is at least $\omega(v)/\ell$) with $\underline\omega=N/\ell$ gives $K(\lceil2g/3\rceil)\,N/\ell\le\omega(Y)$; multiply by $\ell$.
\end{proof}

%% file: girth_v11/fig_walk.tex
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=1.0cm,>=Stealth,font=\small]
\foreach \y/\lab in {4/{$j+1$},3/{$j$},2/{$j-1$},1/{$j-2$},0/{$\le j-3$}}{
  \draw[black!30] (-0.2,\y)--(10.6,\y); \node[left] at (-0.3,\y) {\lab};}
\fill[blue!8] (-0.2,-0.35) rectangle (10.6,1.3);
\node[right,align=left] at (10.7,0.5) {\footnotesize scale $\frac N{\rho(1+q)}$};
\node[right] at (10.7,2) {\footnotesize scale $\frac N\rho$};
\node[right] at (10.7,3) {\footnotesize scale $1$};
\draw[thick,fill=green!12] (0.2,2.75) rectangle (5.4,3.25); \node at (1.0,3) {$B$};
\draw[thick,fill=red!10] (5.6,2.75) rectangle (8.6,3.25); \node at (5.95,3) {$P$};
\draw[fill=yellow!20] (0.4,3.75) rectangle (6.2,4.25); \node at (3.3,4) {$Z=\varphi_{j+1,1}$ (folded)};
\draw[fill=black!5] (6.4,3.75) rectangle (9.0,4.25); \node at (7.7,4) {lost};
\fill (6.7,3) circle (1.6pt) node[above=-1pt] {\footnotesize $p$}; \fill (6.4,1.0) circle (1.6pt);
\draw[->,dashed,red!70!black,thick] (6.7,2.92)--(6.42,1.08) node[pos=0.55,right] {\footnotesize $p\mapsto h(p)$};
\fill (4.6,3) circle (1.6pt) node[below left=-1pt] {\footnotesize $x$};
\fill (5.8,4) circle (1.6pt) node[above] {\footnotesize $u$};
\fill (7.9,3) circle (1.6pt) node[above right=-2pt] {\footnotesize $u'$};
\fill (8.3,0.2) circle (1.6pt) node[right] {\footnotesize $h(u')$};
\draw[->] (4.65,3.07)--(5.73,3.93);
\draw[->] (5.87,3.93)--(7.83,3.07);
\draw[->] (7.93,2.92)--(8.27,0.28);
\draw[->,very thick,orange!80!black] (4.55,2.9) .. controls (4.8,1.2) and (6.5,0.2) .. (8.2,0.17) node[pos=0.35,left] {\footnotesize type $3$};
\fill (2.6,2) circle (1.6pt); \fill (3.0,3) circle (1.6pt);
\draw[->,thick] (2.65,2.08)--(2.95,2.92);
\node[left,align=right] at (2.55,2.45) {\footnotesize arc of $G$\\[-2pt]\footnotesize into level $j$};
\fill (0.8,1) circle (1.6pt) node[below] {\footnotesize $v$};
\fill (1.7,0.2) circle (1.6pt) node[below] {\footnotesize $y$};
\fill (3.0,1) circle (1.6pt) node[below] {\footnotesize $z'$};
\draw[->] (0.86,0.93)--(1.64,0.27); \draw[->] (1.77,0.27)--(2.94,0.93);
\draw[->,dashed,blue!70!black,thick] (0.9,1.05) .. controls (1.6,1.35) and (2.3,1.35) .. (2.93,1.06) node[pos=0.5,above] {\footnotesize expansion};
\end{tikzpicture}
\caption{The cut $C(1,1)$ at level $j$ (Definition~\ref{def:DC11}). $B$: top vertices without an arc down, kept at scale $1$. The top vertices with an arc down ($P$) leave the cut and put their weight on a vertex below (their host). A cut-off vertex $u$ with an arc down is folded onto an out-neighbour at a level $\le j-1$ or in $B$; if it has none, onto $h(u')$ for an out-neighbour $u'\in P$, and then the top vertex $x$ gets an arc of type $3$. Every vertex below the top sees, through its out-neighbours in levels $\le j-2$, two steps far (expansion arcs), so these levels count at about half their weight. Girth: every arc of type $3$ descends from level $j$, and the only arcs entering level $j$ from below are arcs of $G$ (Lemma~\ref{lem:pair}). In $\DC(1,1)$ the same happens one level lower, and only a part $K_{\rm top}$ of $B$ is kept.}\label{fig:walk}
\end{figure}

%% file: girth_v11/fig_dc21.tex
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.94cm,y=0.95cm,>=Stealth,font=\small]
\foreach \y/\lab in {4/{$j+1$},3/{$j$},2/{$j-1$},1/{$j-2$},0/{$\le j-3$}}{
  \draw[black!30] (-0.2,\y)--(9.6,\y); \node[left] at (-0.3,\y) {\lab};}
\draw[thick,fill=green!12] (0.2,2.75) rectangle (5.0,3.25); \node at (1.0,3) {$B$};
\draw[thick,fill=red!10] (5.2,2.75) rectangle (9.2,3.25); \node at (8.2,3) {$P$ (deleted)};
\draw[fill=black!5] (0.4,3.8) rectangle (9.0,4.2); \node at (4.7,4) {$\Lambda_{j+1}$ (lost)};
\fill (3.0,3) circle (1.6pt) node[above left=-2pt] {\footnotesize $x$}; \fill (6.2,3) circle (1.6pt) node[above right=-2pt] {\footnotesize $v$}; \fill (5.6,2) circle (1.6pt) node[below right=-2pt] {\footnotesize $v^\downarrow$};
\draw[->] (3.07,3.0)--(6.12,3.0);
\draw[->] (6.15,2.93)--(5.65,2.08);
\draw[->,dashed,red!70!black,thick] (3.0,2.92) .. controls (3.6,2.3) and (4.7,2.05) .. (5.52,2.0) node[pos=0.45,below left=-2pt] {\footnotesize redirect};
\fill (7.6,2) circle (1.6pt); \fill (7.2,3) circle (1.6pt); \draw[->,black!45] (7.57,2.07)--(7.23,2.93); \node[black!55] at (7.85,2.5) {\footnotesize lost};
\fill (1.2,2) circle (1.6pt) node[above left=-2pt] {\footnotesize $x'$}; \fill (1.8,0) circle (1.6pt) node[below] {\footnotesize $x'^\Downarrow$}; \fill (2.9,1) circle (1.6pt) node[right] {\footnotesize $z'$};
\draw[->] (1.22,1.93)--(1.78,0.08); \draw[->] (1.86,0.06)--(2.84,0.94);
\draw[->,dashed,blue!70!black,thick] (1.27,1.96)--(2.83,1.04) node[pos=0.55,above right=-2pt] {\footnotesize relay};
\node[right] at (9.7,3) {\footnotesize $c^+=\max(1,c)$};
\node[right] at (9.7,2) {\footnotesize $c=N/(\rho-\eta)$};
\node[right] at (9.7,1) {\footnotesize $c$};
\node[right] at (9.7,0) {\footnotesize $N/\rho$};
\end{tikzpicture}
\caption{The cut $C(2,1)$ at level $j$ (Definition~\ref{def:DC21}). The top vertices $P=\varphi_{j,1}$ with an arc down are deleted and put their weight on a target $v^\downarrow$ below; a kept top vertex $x$ reaches $v^\downarrow$ by a redirect arc, the shortcut of a walk of length $2$ that drops a level. The level $j-1$ loses its arcs into $P$ (weight $\eta$) and is paid by the scale $c$ on itself and on the level below it; a vertex $x'\in R$ of level $j-1$ with an arc at least two levels down gets arcs to all out-neighbours of one such out-neighbour $x'^\Downarrow$ instead (relay arcs).}\label{fig:dc21}
\end{figure}

%% file: girth_v11/p1_system.tex
\section{The level system}\label{sec:system}
Setting~\ref{set:G} holds. We write
\[ \kappa_1=K\bigl(\lceil g/2\rceil\bigr),\qquad\kappa_2=K\bigl(\lceil 2g/3\rceil\bigr),\qquad\hat q=\frac q{1+q}, \]
and fix numbers $0\le\tilde\psi_i\le\psi_i$ ($i\ge1$), $\tilde\psi_0=0$, such that $W_i:=i+\tilde\psi_i$ is nondecreasing in $i\ge0$; we put $W_i:=0$ for $i<0$. (In Section~\ref{sec:finite}: the floors, rounded down; in Section~\ref{sec:tail}: $\tilde\psi=0$.)

\begin{lemma}[regions]\label{lem:regions}
Let $1\le j'\le d-1$, $t\ge1$, let $0=i_{-1}\le i_0\le i_1\le\dots\le i_t=j'$ be integers, $R_a=\Lambda_{i_{a-1}+1}\cup\dots\cup\Lambda_{i_a}$, let $0<c_0\le c_1\le\dots\le c_t$, and let $S\ge j'+u_{j'}$. Then
\[ \sum_{a=0}^tc_a\langle R_a\rangle\ \le\ c_t\,S-\sum_{a<t}(c_{a+1}-c_a)\,W_{i_a}\ =\ c_0W_{i_0}+\sum_{0<a<t}c_a\,(W_{i_a}-W_{i_{a-1}})+c_t\,(S-W_{i_{t-1}}). \]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:levels}(d), $\langle R_0\cup\dots\cup R_a\rangle=i_a+u_{i_a}-u_0$ if $i_a\ge1$, and it is $0=W_0$ if $i_a=0$. Summation by parts gives $\sum_ac_a\langle R_a\rangle=c_t\langle R_0\cup\dots\cup R_t\rangle-\sum_{a<t}(c_{a+1}-c_a)\langle R_0\cup\dots\cup R_a\rangle$. The terms with $u_0$ add up to $-c_au_0\le0$ for the least $a$ with $i_a\ge1$; and $i_a+u_{i_a}\ge W_{i_a}$ for $1\le i_a\le d-1$ by Lemma~\ref{lem:levels}(e).
\end{proof}
Below, a region ``levels $\le i$'' with $i\le0$ is empty; this is the case $i_a=0$, and $W_i=0$ there.

\begin{lemma}[closed form]\label{lem:closed}
Let $\kappa$ be a real number, $N>0$, $y>0$, $x,A\ge0$ and $\kappa\,N\le x\,N+\max\bigl(1,\frac Ny\bigr)A$. If $(\kappa-x)\,y>A$, then $N\le A/(\kappa-x)$.
\end{lemma}
\begin{proof}
If $N>y$, the inequality reads $(\kappa-x)N\le NA/y$, contradicting the hypothesis. So the maximum is $1$.
\end{proof}

\begin{lemma}[the members]\label{lem:members}
Let $1\le j\le d-1$, and let $\bar u$, $\underline\lambda^{+}$, $\underline\lambda<\overline\lambda$, $\vartheta^+$, $\vartheta<\bar\vartheta$ be numbers ($\overline\lambda$ and $\bar\vartheta$ may be $\infty$) with
\[ u_{j+1}\le\bar u,\qquad \underline\lambda^{+}\le\lambda_{j+1},\qquad \underline\lambda\le\lambda_j<\overline\lambda,\qquad0\le\vartheta^+\le\langle\varphi_{j+1,1}\rangle,\qquad\vartheta\le\langle\varphi_{j,1}\rangle<\bar\vartheta . \]
Put $\bar S=\bar u+j+1-\underline\lambda^{+}-\underline\lambda$, $e=\max(\bar u+2-\rs-\tilde\psi_{j-1},0)$ and $\bar\varphi=\min(\bar\vartheta,\overline\lambda)$. Then $\lambda_{j+1}$ is at least each of the following numbers whose conditions hold.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=3.3em]
\item[\textup{(P)}] \textup{[$C(\infty,j)$]}\quad $\rs-\max(\bar u+j+1-\rs,\,0)/(K-1)$.
\item[\textup{(S)}] \textup{[$C(\infty,1)$]}\quad If $\bar\vartheta\le \underline\lambda$: \ $\rs-\bar\vartheta-(\overline\lambda-\bar\vartheta)/K$ \ and \ $\rs-\bar\vartheta-e/(K-1)$. \ For $j=1$, without condition: $\rs-\overline\lambda/K$.
\item[\textup{(F)}] \textup{[$C(1,1)$]}\quad $\rs+\vartheta^+-e/\Gamma_1$, if $j\ge2$ and $\Gamma_1:=\kappa_1-1-(W_{j-1}-W_{j-2}\hat q)/\rs>0$; \ and \
$\rs-\dfrac{\overline\lambda-(\kappa_1-1-\alpha)\vartheta^+}{\kappa_1-\alpha}$, if $\kappa_1-1-\alpha>0$, where $\alpha:=\max(\bar S-W_{j-2}\hat q,0)/\rs$ for $j\ge2$ and $\alpha:=0$ for $j=1$.
\item[\textup{(R)}] \textup{[$C(2,1)$]}\quad Let $j\ge2$ and $\bar\vartheta<\rs$. \ $\rs-e/\Gamma_2$, if $\Gamma_2:=\kappa_2-1-\dfrac{W_{j-3}}{\rs}-\dfrac{W_{j-1}-W_{j-3}}{\rs-\bar\vartheta}>0$ and $(\Gamma_2+1)(\rs-\bar\vartheta)>\bar u+2-\tilde\psi_{j-1}$; \ and \
$\rs-\overline\lambda/\Gamma_2'$, if $\Gamma_2':=\kappa_2-\dfrac{W_{j-3}}{\rs}-\dfrac{\max(\bar S-W_{j-3},0)}{\rs-\bar\vartheta}>1$ and $\Gamma_2'(\rs-\bar\vartheta)>\overline\lambda$.
\item[\textup{(DF)}] \textup{[$\DC(1,1)$]}\quad Let $j\ge2$, let $\mathrm w$ (the kept weight) satisfy $0<\mathrm w\le\underline\lambda-\bar\varphi$, and let $\bar\eta:=\overline\lambda-\vartheta-\mathrm w<\rs$. \ $\rs-\dfrac{\overline\lambda-\vartheta}K-\dfrac{\mathrm w+\bar\varphi}{\Gamma_3}$, if
$\Gamma_3:=\kappa_1-\dfrac{W_{j-3}}{\rs(1+q)}-\dfrac{W_{j-2}-W_{j-3}}{\rs}-\dfrac{\max(\bar S-W_{j-2},0)}{\rs-\bar\eta}>0$ and $\Gamma_3\,(\rs-\bar\eta)>\mathrm w+\bar\varphi$.
\end{enumerate}
Each of these numbers is nonincreasing in $\bar u$, and each condition that holds for some $\bar u$ holds for every smaller $\bar u$.
\end{lemma}
\begin{proof}
First some remarks used throughout. (1) $\bar S\ge u_{j+1}+j+1-\lambda_{j+1}-\lambda_j=(j-1)+u_{j-1}$ by Lemma~\ref{lem:levels}(d), and $j+u_j=j+u_{j+1}+1-\lambda_{j+1}\le j+\bar u+1-\lambda_{j+1}$. (2) $\langle\varphi_{j,1}\rangle\le\bar\varphi$. (3) Each inequality below is first obtained with the true $\rho>\rs$, in the form $X(\rho)\,N\le Y(\rho)$, where $N>0$ is the number of the theorem used, $X$ is nondecreasing and $Y$ nonincreasing in $\rho$; if $X(\rs)>0$ it follows that $N\le\max(Y(\rs),0)/X(\rs)$, and then $\lambda_{j+1}$, which is $\rho-N$ plus terms that do not depend on $\rho$, is at least the same expression with $\rs$ in place of $\rho$. If $N\le0$, the claimed bound holds trivially in every case (it is at most $\rs$ plus those terms). We do not repeat this. (4) The last sentence of the lemma is read off from the formulas: $\bar u$ enters only through (P), $e$, the second condition on $\Gamma_2$, and $\bar S$; and $\bar S$ enters only $\alpha$, $\Gamma_2'$ and $\Gamma_3$, which it makes worse (the second number of (F) is $\rs+\vartheta^+-(\overline\lambda+\vartheta^+)/(\kappa_1-\alpha)$ with $\overline\lambda+\vartheta^+>0$).

(P) Proposition~\ref{prop:plain}(a) and (1): $K(\rho-\lambda_{j+1})\le j+u_j\le j+\bar u+1-\rho+(\rho-\lambda_{j+1})$.

(S) As $\langle\varphi_{j,1}\rangle<\bar\vartheta\le \underline\lambda\le\lambda_j$, Proposition~\ref{prop:plain}(b) applies: $K\,N\le\lambda_j-\langle\varphi_{j,1}\rangle$ with $N=\rho-\lambda_{j+1}-\langle\varphi_{j,1}\rangle$. So $\lambda_{j+1}\ge\rs-\langle\varphi_{j,1}\rangle(1-\frac1K)-\frac{\lambda_j}K$, which is more than the first number, as $\langle\varphi_{j,1}\rangle<\bar\vartheta$ and $\lambda_j<\overline\lambda$. For the second, $\lambda_j\le(j+u_j)-W_{j-1}$ by Lemma~\ref{lem:levels}(d),(e), so by (1) $\lambda_j-\langle\varphi_{j,1}\rangle\le\bar u+2-\tilde\psi_{j-1}-\rho+N$, and $(K-1)N\le\bar u+2-\rho-\tilde\psi_{j-1}$. For $j=1$, $\varphi_{1,1}=\emptyset$ and $K(\rho-\lambda_2)\le\lambda_1<\overline\lambda$.

(F) Theorem~\ref{thm:DC11} for $C(1,1)$: $N=\rho-\lambda_{j+1}+\langle\varphi_{j+1,1}\rangle\le\rho$, the levels $\le j-2$ at $N/(\rho(1+q))$, the level $j-1$ at $N/\rho$, and the last bracket $\lambda_j+\langle\varphi_{j+1,1}\rangle$ with the factor $1$. For the first number apply Lemma~\ref{lem:regions} to all levels $1,\dots,j$ with the coefficients $N/(\rho(1+q))\le N/\rho\le1$ and $S=j+\bar u+1-\lambda_{j+1}$:
\[ \kappa_1N\le\frac{N\,W_{j-2}}{\rho(1+q)}+\frac{N\,(W_{j-1}-W_{j-2})}\rho+\bigl(j+\bar u+1-\lambda_{j+1}-W_{j-1}\bigr)+\langle\varphi_{j+1,1}\rangle, \]
and $-\lambda_{j+1}+\langle\varphi_{j+1,1}\rangle=N-\rho$, $j+1-W_{j-1}=2-\tilde\psi_{j-1}$; so $\bigl(\kappa_1-1-(W_{j-1}-W_{j-2}\hat q)/\rho\bigr)N\le\bar u+2-\rho-\tilde\psi_{j-1}$, and $\lambda_{j+1}=\rho+\langle\varphi_{j+1,1}\rangle-N$. For the second, apply Lemma~\ref{lem:regions} to the levels $1,\dots,j-1$ with $S=\bar S$: $(\kappa_1-\alpha)N\le\lambda_j+\langle\varphi_{j+1,1}\rangle$, so $\lambda_{j+1}\ge\rs-\bigl(\lambda_j-(\kappa_1-\alpha-1)\langle\varphi_{j+1,1}\rangle\bigr)/(\kappa_1-\alpha)$. For $j=1$ there are no levels below.

(R) Theorem~\ref{thm:DC21}: $N=\rho-\lambda_{j+1}\le\rho$, $\eta=\langle\varphi_{j,1}\rangle<\bar\vartheta$, levels $\le j-3$ at $N/\rho$, levels $j-2$, $j-1$ at $N/(\rho-\eta)$, and $\max(1,N/(\rho-\eta))\,\lambda_j$. Suppose $N>\rho-\eta$. Then Lemma~\ref{lem:regions}, applied to all levels $1,\dots,j$ with the coefficients $N/\rho\le N/(\rho-\eta)$ and $S=j+\bar u+1$, gives $\kappa_2\le W_{j-3}/\rho+(j+\bar u+1-W_{j-3})/(\rho-\eta)$, and applied to the levels below $j$ with $S=\bar S$ it gives $\kappa_2\le W_{j-3}/\rho+(\bar S-W_{j-3}+\lambda_j)/(\rho-\eta)$. The first contradicts the conditions on $\Gamma_2$ (the second of them says $\kappa_2-W_{j-3}/\rs>(j+\bar u+1-W_{j-3})/(\rs-\bar\vartheta)$), the second inequality contradicts $\Gamma_2'(\rs-\bar\vartheta)>\overline\lambda$. So, under either pair of conditions, $N\le\rho-\eta$, and the two numbers follow as in (F): with all levels and $S=j+\bar u+1-\lambda_{j+1}$, $\Gamma_2N\le\bar u+2-\rho-\tilde\psi_{j-1}$; with the levels below $j$ and $S=\bar S$, $\Gamma_2'N\le\lambda_j$.

(DF) Theorem~\ref{thm:DC11} for $\DC(1,1)$, with kept weight $\ell\,w_K=\mathrm w$; this is possible because $\langle B\rangle=\lambda_j-\langle\varphi_{j,1}\rangle\ge \underline\lambda-\bar\varphi\ge\mathrm w>0$. Then $\eta=\langle B\rangle-\mathrm w<\bar\eta<\rs$, the leak is at most $\langle B\rangle/K<(\overline\lambda-\vartheta)/K$, and the last bracket of \eqref{eq:DC11} is $\mathrm w+\langle\varphi_{j,1}\rangle\le\mathrm w+\bar\varphi$. Lemma~\ref{lem:regions} for the levels $1,\dots,j-1$ (deep, buffer, middle), with $S=\bar S$, bounds the coefficient of $N$ by $\kappa_1-\Gamma_3$ (after replacing $\rho$ by $\rs$ and $\eta$ by $\bar\eta$ in the denominators). Lemma~\ref{lem:closed} with $y=\rs-\bar\eta<\rho-\eta$ gives $N\le(\mathrm w+\bar\varphi)/\Gamma_3$.
\end{proof}
In (S), (F), (R) the numbers come from the same cut: the number with $e$ bounds the weights through the surplus, the others through the bounds for $\lambda_{j+1}$, $\lambda_j$.

\begin{remark}\label{rem:kappa}
Lemma~\ref{lem:members} remains true if $\kappa_1$ and $\kappa_2$ are replaced by smaller positive numbers: they enter its proof only through the inequalities \eqref{eq:DC11} and \eqref{eq:DC21}, whose left sides are $K(\lceil g/2\rceil)N$ and $K(\lceil 2g/3\rceil)N$ with $N>0$.
\end{remark}

\subsection{Recursion with classes}\label{sec:rec}
The inequalities are read from the top level $d$ downwards: an upper bound for $u_{j+1}$ gives a lower bound for $\lambda_{j+1}=u_{j+1}-u_j+1$, hence an upper bound for $u_j$. The unknown numbers $\lambda_j$ and $\langle\varphi_{j,1}\rangle$ are sorted into classes.

\begin{definition}[states]\label{def:states}
Fix real numbers $0=\vartheta_0<\dots<\vartheta_{\bar a}$ and $0=\lambda^{*}_0<\dots<\lambda^{*}_{\bar c}$ (and $\vartheta_{\bar a+1}=\lambda^{*}_{\bar c+1}=\infty$). These numbers are the \emph{class ends}. A \emph{state} is a pair $s=(a,c)$ of integers with $0\le a\le\bar a$, $0\le c\le\bar c$; level $j$ \emph{is in state $s$} if
\[ \vartheta_a\le\langle\varphi_{j,1}\rangle<\vartheta_{a+1}\qquad\text{and}\qquad\lambda^{*}_c\le\lambda_j<\lambda^{*}_{c+1}. \]
A state is \emph{admissible at level $j$} if $\vartheta_a<\lambda^{*}_{c+1}$, and $a=0$ if $j=1$.
\end{definition}
Every level $1\le j\le d$ is in exactly one state, which is admissible at $j$ (as $\langle\varphi_{j,1}\rangle\le\lambda_j$ and $\varphi_{1,1}=\emptyset$).

For states $s'=(b,c')$ and $s=(a,c)$, a level $1\le j\le d-1$ and a real $\bar u$ let $t_j(s',s;\bar u)$ be the largest of $0$, $\lambda^{*}_{c'}$ and those numbers of Lemma~\ref{lem:members}, for a fixed finite set of kept weights $\mathrm w$, whose conditions hold for the data
\[ \underline\lambda^{+}=\lambda^{*}_{c'},\qquad \underline\lambda=\lambda^{*}_c,\qquad \overline\lambda=\lambda^{*}_{c+1},\qquad\vartheta^+=\vartheta_b,\qquad\vartheta=\vartheta_a,\qquad\bar\vartheta=\vartheta_{a+1}. \]
By the last sentence of Lemma~\ref{lem:members}, $t_j(s',s;\bar u)$ is nonincreasing in $\bar u$.

\begin{proposition}[recursion]\label{prop:rec}
Let $1\le j_0<d$, and let $U_j(s)\ge0$ be real numbers, for $j_0\le j\le d$ and the states $s$ admissible at $j$, such that for $j_0\le j\le d-1$ and all states $s'=(b,c')$, $s=(a,c)$ admissible at $j+1$ and $j$ the following holds with $\bar u=U_{j+1}(s')$ and some number $t\le t_j(s',s;\bar u)$:
\begin{equation}\label{eq:rec}
\text{if}\quad t<\lambda^{*}_{c'+1}\quad\text{and}\quad\bar u+2-t-\lambda^{*}_c\ge\tilde\psi_{j-1},\qquad\text{then}\quad U_j(s)\ \ge\ \bar u+1-t .
\end{equation}
If $\ell$ is odd and $d=(\ell+1)/2$, then for $j=d-1$ the following may be required instead of \eqref{eq:rec}, with $t\le t_{d-1}(s',s;0)$:
\begin{equation}\label{eq:top}
\text{if}\quad t<\lambda^{*}_{c'+1}\quad\text{and}\quad\tfrac12(1-t)+1-\lambda^{*}_c\ge\tilde\psi_{d-2},\qquad\text{then}\quad U_{d-1}(s)\ \ge\ \tfrac12(1-t).
\end{equation}
Then $u_j\le U_j(s)$ whenever level $j$ is in state $s$ $(j_0\le j\le d)$.
\end{proposition}
\begin{proof}
By induction on $d-j$; for $j=d$, $u_d\le0\le U_d(s)$. Let $j_0\le j\le d-1$, let the levels $j+1$ and $j$ be in the states $s'$ and $s$, and suppose $u_{j+1}\le\bar u=U_{j+1}(s')$. The data above satisfy the hypotheses of Lemma~\ref{lem:members}, so $\lambda_{j+1}\ge t_j(s',s;\bar u)\ge t$. Hence $t\le\lambda_{j+1}<\lambda^{*}_{c'+1}$, $u_j=u_{j+1}+1-\lambda_{j+1}\le\bar u+1-t$, and $\tilde\psi_{j-1}\le u_{j-1}=u_j+1-\lambda_j\le\bar u+2-t-\lambda^{*}_c$ (Lemma~\ref{lem:levels}(a),(e)). So \eqref{eq:rec} gives $U_j(s)\ge\bar u+1-t\ge u_j$. In the exceptional case $u_d\le\min(0,-u_{d-1})$ by Lemma~\ref{lem:levels}(b); so Lemma~\ref{lem:members} applies with $\bar u=0$, and $u_{d-1}=u_d+1-\lambda_d\le-u_{d-1}+1-t$, that is $u_{d-1}\le\frac12(1-t)$; the rest is the same.
\end{proof}

\begin{definition}[refuted pairs]\label{def:R}
The pair $(g,d)$, $2\le d\le\lceil\ell/2\rceil$, is \emph{refuted} (for the target $T$) if there are class ends, a finite set of kept weights, numbers $\tilde\psi_i$ as above, an index $1\le j^*<d$ and numbers $U_j(s)$ as in Proposition~\ref{prop:rec} with $j_0=j^*$, such that $U_{j^*}(s)\le\tilde\psi_{j^*}$ for all states $s$ admissible at $j^*$.
\end{definition}
If $(g,d)$ is refuted, there is no minimal $T$-counterexample $(G,w,g)$ with radius $d$: level $j^*$ is in some admissible state $s$, and $u_{j^*}\le U_{j^*}(s)\le\tilde\psi_{j^*}\le\psi_{j^*}<u_{j^*}$ by Lemma~\ref{lem:levels}(e).

\begin{lemma}[one run covers many radii]\label{lem:cover}
Suppose $(g,d)$ is refuted with data that do not depend on $d$ (class ends, $\tilde\psi$, kept weights), numbers $U_j(s)$ and the index $j^*$. Then every pair $(g,d')$ with $j^*<d'<d$ is refuted.
\end{lemma}
\begin{proof}
Put $U'_{d'}(s)=0$ and $U'_j(s)=U_j(s)$ for $j^*\le j\le d'-1$. For $j\le d'-2$ condition \eqref{eq:rec} for $U'$ is the one for $U$ (and \eqref{eq:top} was not used there, as $j\le d-2$). For $j=d'-1$ let $s',s$ be states, $\bar u=U_{d'}(s')\ge0$, and $t\le t_j(s',s;\bar u)$ the number used for $U$. Then $t\le t_j(s',s;0)$ by monotonicity, so $t$ may be used for $U'$ with $\bar u'=0$; if the premise of \eqref{eq:rec} holds for $(0,t)$, it holds for $(\bar u,t)$, and then $U'_j(s)=U_j(s)\ge\bar u+1-t\ge0+1-t$. The pair $(g,d')$ is not the exceptional one, since $d'<d\le\lceil\ell/2\rceil$.
\end{proof}
\subsection{The target and the finite range}\label{sec:finite}
\begin{definition}[the target]\label{def:targetC}
Let $C(2)=1$; $C(g)=g-1/\thb_{g-1}$ for $3\le g\le8$ (Table~\ref{tab:theta}); $C(g)$ the number in Table~\ref{tab:C} for $9\le g\le39$; $C(g)=\Ctail$ for $\Gzero\le g\le68$; $C(g)=\Cmid$ for $\Gmid\le g\le260$; and $C(g)=\Cend$ for $g\ge\Gone$. The target is $T(g)=(g-1)/(g-C(g))$, with capacity $K(g)=g-C(g)$.
\end{definition}
All values are at most $\Cmax$, attained at \gmaxC; the values for $g\ge\Gmid$ are at most $\Cend$.

\begin{table}[ht]
\caption{The constants $C(g)$ for $9\le g\le39$: the computation of Proposition~\ref{prop:finite} succeeds with $C(g)$ and, given the entries for the smaller girths, fails with $C(g)-10^{-3}$.}\label{tab:C}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}r cccccccccc@{}}
\toprule
$g$ & 0&1&2&3&4&5&6&7&8&9\\
\midrule
\input{tab_c9.tex} 
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[computer-assisted]\label{prop:finite}
Let $9\le g\le260$, and let $T$ be the target of Definition~\ref{def:targetC}. Then every pair $(g,d)$ with $2\le d\le\lceil(g-1)/2\rceil$ is refuted.
\end{proposition}
\begin{proof}[Description of the computation]
\emph{Data.} Here $K=g-C(g)$, $q=1-1/K$, $\rs=(g-1)/K$, and the capacities $\kappa_1$, $\kappa_2$ are those of Definition~\ref{def:targetC}; so the table is built upward in $g$. The numbers $\tilde\psi_j=\max(0,\ell(1-\bar q_j)-j)$ use $\bar q_j\ge q^{\,j}$, obtained by multiplying by $q$ and rounding up to a multiple of $2^{-80}$, $j$ times ($\bar q_0=1$); then $W_i=\max(i,\ell(1-\bar q_i))$ is nondecreasing. The kept weights are $\mathrm w\in\{0.03,0.06,0.1,0.15,0.2,0.3,0.4,0.5,0.65,0.8\}$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
girths & $g\,\vartheta_a$ & step of $\lambda^{*}_c$\\
\midrule
\confrows
\bottomrule
\end{tabular}
\end{center}
Here $\mathcal F_1$ consists of the multiples of $\frac18$ in $[0,4]$ and $5,6,8,12,20,40$; $\mathcal F_2$ of the multiples of $\frac14$ in $[0,3]$ and $4,5,6,8,12,20,40$; $\mathcal F_3=\{0,\frac14,\frac12,1,\frac32,2,3,4,6,8,12,40\}$. The numbers $\lambda^{*}_c$ are $0$, $\frac14$, $\frac12$, the numbers $\rho_0$ plus an integer multiple of the step of the table in the closed interval $[\rho_0-0.35,\rho_0+0.25]$, and $\rho_0+0.4$, $\rho_0+0.7$, $2.5$ (all decimals exact), where $\rho_0=\lfloor2^{10}\rs+\frac12\rfloor/2^{10}$. All members of Lemma~\ref{lem:members} are used, except that a number whose formula or conditions contain an infinite $\overline\lambda$ or $\bar\vartheta$ is not.

\emph{Run.} For each $g$, start with $d=\lceil(g-1)/2\rceil$ and $U_d(s)=0$. For $j=d-1,d-2,\dots$ let $U_j(s)$ be the largest of $0$ and of the numbers $\bar u+1-t$ (in the exceptional case $\frac12(1-t)$) over the pairs $(s',s)$ whose premise in \eqref{eq:rec} (resp.\ \eqref{eq:top}) holds, where $t$ is the computed lower bound of $t_j(s',s;U_{j+1}(s'))$. Stop at the first level $j=j^*$ with $U_j(s)\le\tilde\psi_j$ for all $s$ admissible at $j$; by Lemma~\ref{lem:cover} this refutes $(g,d')$ for all $d'$ with $j^*<d'\le d$. The next run starts at $d=j^*$, until a run stops at $j^*=1$. (A run that reaches $j=1$ without stopping would be a failure.)

\emph{Arithmetic.} Constants are exact rational numbers, enclosed in intervals with double precision ends. Every expression of Lemma~\ref{lem:members} is evaluated in interval arithmetic: each operation is done in IEEE double precision and its result is moved by one unit in the last place outward. A member is used only if the lower ends certify its conditions, and the lower end of its value is used; sums defining $U_j(s)$ are rounded up, and the premises of \eqref{eq:rec} and \eqref{eq:top} are decided in the direction that keeps a pair; the stop test compares the upper end of $U_j(s)$ with the exact $\tilde\psi_j$. So every computed $t$ is at most $t_j(s',s;\bar u)$, and the computed $U_j(s)$ satisfy the hypotheses of Proposition~\ref{prop:rec}. All runs stop.

\emph{Programs.} For $9\le g\le68$ the computation was done by two programs written independently: \texttt{cert5.py} (in \texttt{torch}) and \texttt{\indepname} (written from this description alone, without access to the first; both programs were written by AI agents). At $C(g)-10^{-3}$ both programs fail for every $9\le g\le39$. For $\Gmid\le g\le260$ it was done by \texttt{cert5.py}, once with the smaller numbers $g'-\Ctail$ in place of the capacities $K(g')$ for all $g'\ge\Gzero$, which is allowed by Remark~\ref{rem:kappa}, and once with the capacities of Definition~\ref{def:targetC} (Appendix~\ref{app:checks}).
\end{proof}

%% file: girth_v11/tab_c9.tex
0 &  &  &  &  &  &  &  &  &  & 2.449\\
10 & 2.642 & 2.657 & 2.823 & 2.832 & 2.878 & 2.946 & 2.993 & 2.898 & 2.995 & 2.937\\
20 & 2.990 & 2.901 & 2.981 & 2.897 & 2.995 & 2.886 & 2.970 & 2.867 & 2.954 & 2.848\\
30 & 2.934 & 2.830 & 2.914 & 2.767 & 2.844 & 2.741 & 2.807 & 2.692 & 2.752 & 2.668\\

%% file: girth_v11/p1_tail.tex
\section{Large girth, and the proof of Theorem~\ref{thm:A}}\label{sec:tail}
For large $g$ every radius $d\ge4$ is refuted by two cuts at the top of the ball, $C(1,1)$ at level $d-2$ and $\DC(1,1)$ at level $d-1$ (the radii $2$ and $3$ by the plain cut, Lemma~\ref{lem:smalld}). The first bounds the weight $\langle\varphi_{d-1,1}\rangle$ that the second has to move, and the second shows that the last level is too heavy: with a thin kept slice the cut costs little more than the leak $\lambda_{d-1}/K$, about $1/g$, while a level may be short of $\rs$ by $\rs-1=(C(g)-1)/K$. In Proposition~\ref{prop:twostep} floors are not used ($\tilde\psi=0$, $W_i=i$).

\begin{proposition}[the two top levels]\label{prop:twostep}
In Setting~\ref{set:G}, suppose $d\ge4$, and let $0<\mathrm w_0<\rs$. Put
\begin{gather*}
\Gamma=\kappa_1-1-\frac{(d-3)-(d-4)\hat q}{\rs},\qquad A_0=\kappa_1-\frac{d-4}{\rs(1+q)}-\frac1{\rs},\\
M(a)=a+1-\rs+\frac{a+2-\rs}{\Gamma},\\ \Phi(a)=\Bigl(\rs-1-\frac1K+a\,q\Bigr)\Bigl(A_0-\frac{1+M(a)}{\mathrm w_0}\Bigr)-\mathrm w_0-M(a).
\end{gather*}
Suppose $\Gamma>0$, $\frac1K<\rs-1<1$, $(3-\rs)/\Gamma\le\rs-\mathrm w_0$ and $A_0\mathrm w_0>1+\mathrm w_0+2M(1)$. Then $\Phi(0)\le0$ or $\Phi(1)\le0$.
\end{proposition}
\begin{proof}
Let $a=u_{d-1}$, $b=u_{d-2}$ and $\phi=\langle\varphi_{d-1,1}\rangle$. Then $a,b>0\ge u_d$, $\lambda_d=1+u_d-a\le1-a$ (so $a\le1$) and $\lambda_{d-1}=1+a-b$ (Lemma~\ref{lem:levels}).

\emph{Step 1.} Lemma~\ref{lem:members}(F), first number, at level $d-2\ge2$ with $\bar u=a$, $\vartheta^+=\phi$ and $\tilde\psi=0$ (the other data do not enter this number): its constant $\Gamma_1$ is $\Gamma$, and $e=a+2-\rs>0$. So $\lambda_{d-1}\ge\rs+\phi-(a+2-\rs)/\Gamma$, that is
\begin{equation}\label{eq:bphi}
b+\phi\ \le\ M(a),\qquad\text{and}\qquad\langle B\rangle:=\lambda_{d-1}-\phi\ \ge\ \rs-\frac{3-\rs}{\Gamma}\ \ge\ \mathrm w_0 .
\end{equation}

\emph{Step 2.} Apply Theorem~\ref{thm:DC11} for $\DC(1,1)$ at level $j=d-1$, with the kept weight $\mathrm w=\mathrm w_0+\max(\langle B\rangle-\rho,0)$; this is a number in $(0,\langle B\rangle]$ by \eqref{eq:bphi} and $\mathrm w_0<\rho$. Then $\eta=\langle B\rangle-\mathrm w\le\rho-\mathrm w_0$, and
\[ N\ \ge\ \rho-\lambda_d-\frac{\langle B\rangle}K\ \ge\ \rs-(1-a)-\frac{1+a}K=\rs-1-\frac1K+a\,q\ >0 . \]
By Lemma~\ref{lem:regions} for the levels $1,\dots,d-2$, with $S=(d-2)+b$, and $\rho\ge\rs$, $\rho-\eta\ge\mathrm w_0$, the coefficient of $N$ on the right of \eqref{eq:DC11} is at most $\frac{d-4}{\rs(1+q)}+\frac1{\rs}+\frac{1+b}{\mathrm w_0}=\kappa_1-A_0+\frac{1+b}{\mathrm w_0}$. The last bracket of \eqref{eq:DC11} is $\mathrm w+\phi$, and $\mathrm w+\phi\le\mathrm w_0+M(a)$: if $\langle B\rangle\le\rho$ it is $\mathrm w_0+\phi$, and otherwise it is $\mathrm w_0+\lambda_{d-1}-\rho<\mathrm w_0+a+1-\rs$; both are at most $\mathrm w_0+M(a)$ by \eqref{eq:bphi} and $b,\phi\ge0$. Put $\Gamma'=A_0-(1+M(a))/\mathrm w_0$; by \eqref{eq:bphi}, $b\le M(a)$, so \eqref{eq:DC11} gives
\[ \Gamma'N\ \le\ \max\Bigl(1,\frac N{\rho-\eta}\Bigr)(\mathrm w+\phi),\qquad\Gamma'(\rho-\eta)\ \ge\ A_0\mathrm w_0-1-M(1)\ >\ \mathrm w_0+M(1)\ \ge\ \mathrm w+\phi, \]
as $M$ is increasing. By Lemma~\ref{lem:closed} (with $y=\rho-\eta$), $\Gamma'N\le\mathrm w+\phi\le\mathrm w_0+M(a)$; with the lower bound for $N$ this is $\Phi(a)\le0$.

Finally $\Phi$ is a concave quadratic function of $a$ (a product of an increasing and a decreasing affine function, minus an affine one), and $0<a\le1$; so $\Phi(0)\le0$ or $\Phi(1)\le0$.
\end{proof}

\begin{lemma}[small radii]\label{lem:smalld}
In Setting~\ref{set:G}, $(K-1)\bigl(\rs-1+\ell(1-q^{\,d-1})-(d-1)\bigr)<\max(d-\rs,0)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:members}(P) at level $d-1$ with $\bar u=0$, $(K-1)(\rs-\lambda_d)\le\max(d-\rs,0)$. By Lemma~\ref{lem:levels}(d),(e), $\lambda_d=1+u_d-u_{d-1}<1-\bigl(\ell(1-q^{\,d-1})-(d-1)\bigr)$, so $\rs-\lambda_d$ exceeds the bracket on the left.
\end{proof}

\begin{lemma}[tail check]\label{lem:tailcheck}
Let $g\ge\Gone$, $\ell=g-1$, $K=g-\Cend$, $q=1-1/K$, $\rs=\ell/K$, and let $\kappa_1\ge\lceil g/2\rceil-\Cend$. Then the inequality of Lemma~\ref{lem:smalld} fails for $d=2,3$; and for every $4\le d\le\lceil(g-1)/2\rceil$ the hypotheses of Proposition~\ref{prop:twostep} hold with $\mathrm w_0=\frac1{16}$, and $\Phi(0)>0$, $\Phi(1)>0$.
\end{lemma}
\begin{proof}
Here $K\ge258.5$, $\rs-1=1.5/K\in(1/K,1)$, $\rs<1.006$ and $q>0.996$.

\emph{Radii $2,3$.} As $\ell(1-q)-1=\rs-1$ and $\ell(1-q^2)-2=2(\rs-1)-\rs/K$, the left side of Lemma~\ref{lem:smalld} is $\frac{K-1}K$ times $3$ for $d=2$ and times $4.5-\rs$ for $d=3$, so more than $2.98$ and $3.47$; the right side is less than $d-1$.

\emph{Radii $d\ge4$.} $\Gamma$ and $A_0$ decrease when $d$ grows and increase with $\kappa_1$, and the hypotheses and $\Phi(0)$, $\Phi(1)$ are monotone in $\Gamma$ and $A_0$ in the right direction ($M$ decreases in $\Gamma$; $\Phi$ increases in $A_0$ and decreases in $M$, its first factor being positive). So it suffices to bound $\Gamma$ and $A_0$ from below for $\kappa_1=\lceil g/2\rceil-\Cend\ge g/2-\Cend$ and $d\le g/2$. From $\rs\ge1$, $\hat q=\frac12-\frac1{4K-2}$, $\frac1{1+q}=\frac12+\frac1{4K-2}$ and $\frac{g/2-4}{4K-2}<\frac18$:
\begin{gather*}
\Gamma\ \ge\ \kappa_1-\frac d2-\frac{d-4}{4K-2}\ >\ \frac g4-\frac{21}8\ \ge\ 62.6,\\
A_0\ \ge\ \kappa_1-1-(d-4)\Bigl(\frac12+\frac1{4K-2}\Bigr)\ >\ \frac g4-\frac{13}8\ \ge\ 63.6 .
\end{gather*}
Hence $M(0)=1-\rs+(2-\rs)/\Gamma<1/\Gamma<0.016$ and $M(1)<1+2/\Gamma<1.032$; $(3-\rs)/\Gamma<0.032<\rs-\frac1{16}$; $A_0\mathrm w_0>3.97>1+\frac1{16}+2M(1)$; as $\rs-1-\frac1K+q=1-\frac1{2K}>0.99$, $\Phi(1)>0.99\,(A_0-16\cdot2.032)-\frac1{16}-1.032>0$; and, as $\rs-1-\frac1K=\frac1{2K}>\frac1{2g}$ and $A_0-16(1+M(0))>\frac g4-\frac{141}8-\frac{16}\Gamma>0$,
\[ \Phi(0)\ >\ \frac18-\frac{141}{16g}-\frac8{g\Gamma}-\frac1{16}-\frac1\Gamma\ >\ \frac1{16}-\frac{141}{16g}-\frac{8}{g\,(g/4-21/8)}-\frac{1}{g/4-21/8}. \]
The last expression increases with $g$, and at $g=\Gone$ it is $3211/261522>0.012$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $T$ be the target of Definition~\ref{def:targetC}; it is a target, as $1\le C(g)<g$. For $g=2$ the claim is trivial ($w(v)+w(N^+(v))\le w(V)$). Suppose there is a $T$-counterexample, and let $(G,w,g)$ be a minimal one, with root, levels and radius $d$, $2\le d\le\lceil(g-1)/2\rceil$ (Lemma~\ref{lem:levels}). By Proposition~\ref{prop:smallg}, $g\ge9$. If $g\le260$, the pair $(g,d)$ is refuted by Proposition~\ref{prop:finite}, which is impossible. Let $g\ge\Gone$. Then $K=g-\Cend$, and $\kappa_1=K(\lceil g/2\rceil)\ge\lceil g/2\rceil-\Cend$, as $\lceil g/2\rceil\ge131\ge\Gmid$. If $d\le3$, Lemmas~\ref{lem:smalld} and~\ref{lem:tailcheck} contradict each other; if $d\ge4$, Proposition~\ref{prop:twostep} (with $\mathrm w_0=\frac1{16}$) and Lemma~\ref{lem:tailcheck} do. So there is no $T$-counterexample, that is, $\tau_g\le T(g)=\frac{g-1}{g-C(g)}$ for all $g$.
\end{proof}

\begin{remark}[what Part~\ref{part:one} gives alone]\label{rem:partone}
As in the proof of Theorem~\ref{thm:main}, Theorem~\ref{thm:A} gives for every digraph with $n$ vertices, minimum out-degree $r\ge1$ and girth $g$ the bound $g\le n/r+C(g)$. As $C(g)\le\Cmax<3$, every such digraph has a cycle of length at most $\lceil n/r\rceil+2$; and if $g\ge\Gmid$, then $g\le n/r+\Cend$.
\end{remark}

%% file: girth_v11/p2_setting.tex
\section{Weighted digraphs and balls}\label{sec:wsetting}
Part~\ref{part:two} works with the out-weight $w(N^+(v))$ alone. Its notation agrees with that of Part~\ref{part:one} where the objects agree: $g$ is the girth bound, $\Lambda_i$ and $\lev$ are levels around a root $o$, $K$ is a capacity and $q=1-1/K$; the letter $r$ is again the least out-weight of the digraph considered, now of the open out-neighbourhood.

\begin{definition}[weighted digraphs, mass, $\Theta_g$]\label{def:TG}
A \emph{weighted digraph} $(D,w)$ is a digraph with a positive weighting $w$. Its \emph{unit} is $r=\min_xw(N^+(x))$, and the \emph{mass} of a set $X$ is $\mu(X)=w(X)/r$; $\mu(D)$ is the mass of all vertices. For an integer $g\ge2$, $\cD_g$ is the class of weighted digraphs with $g(D)\ge g$ and $r>0$, and
\[\Theta_g=\inf\{\mu(D):\ (D,w)\in\cD_g\}.\]
\end{definition}
So every vertex has out-mass $\mu(N^+(x))\ge1$. For $w\equiv1$, $\mu(D)=n/r$ with $r$ the minimum out-degree. As $\cD_{g+1}\subseteq\cD_g$, $\Theta_g$ is nondecreasing in $g$. Theorem~\ref{thm:B} is the statement $\Theta_g\ge g-\CII$ for $5\le g\le68$; the conjecture is $\Theta_g\ge g-1$. Every auxiliary digraph below carries weights and is a member of some $\cD_{g'}$; no blow-up is needed.

\begin{lemma}[subsets]\label{lem:subset}
Let $(D,w)\in\cD_g$ and let $X$ be a nonempty set of vertices. Some $x\in X$ has $\mu(N^+(x)\cap X)\le\mu(X)/\Theta_g$.
\end{lemma}
\begin{proof}
Otherwise every vertex of $D[X]$ has out-weight in $X$ larger than $w(X)/\Theta_g>0$; so $(D[X],w)\in\cD_g$, with unit $r'>w(X)/\Theta_g$, and its total mass $w(X)/r'$ is less than $\Theta_g$.
\end{proof}

\begin{lemma}[reciprocal degrees; \cite{ABCGZ}, weighted form \cite{L}]\label{lem:recip}
Let $D$ be a digraph with $g(D)\ge g\ge3$ and let $w$ be a positive weighting with $w(N^+(x))>0$ for every $x$. Then $\sum_x w(x)/w(N^+(x))\ge g/2$. In particular $\Theta_g\ge g/2$.
\end{lemma}
\begin{proof}
It was proved in \cite[Theorem~1.3]{ABCGZ} that $\sum_x1/(d^+(x)+1)\ge g/2$ for every digraph of girth at least $g$ without sinks, $d^+$ the out-degree. If $w$ is integral, replace every vertex $x$ by $w(x)$ copies and every arc $xy$ by all arcs from copies of $x$ to copies of $y$. A copy of $x$ has out-degree $w(N^+(x))$, and a closed walk of the new digraph maps to a closed walk of $D$ of the same length; so $g/2\le\sum_xw(x)/(w(N^+(x))+1)<\sum_xw(x)/w(N^+(x))$. The sum is invariant under scaling of $w$, which gives rational weights, and continuous in $w$, which gives real weights. For the second claim, each term is at most $\mu(x)$ when $w(N^+(x))\ge r$.
\end{proof}

\begin{lemma}[small girths]\label{lem:small}
$\Theta_2\ge1$, $\Theta_3\ge2$ and $\Theta_4\ge(3+\sqrt5)/2$.
\end{lemma}
\begin{proof}
Let $(D,w)\in\cD_g$. For $g=2$: $\mu(D)\ge\mu(N^+(x))\ge1$. Next, $\sum_xw(x)\,w(N^+(x))\ge r\,w(V(D))$, and the left side is the sum of $w(x)w(y)$ over the arcs $xy$. For $g=3$ there are no opposite arcs, so this sum is at most $\frac12(w(V(D))^2-\sum_xw(x)^2)<\frac12w(V(D))^2$, and $\mu(D)>2$. For $g=4$, the same sum equals $\sum_yw(y)\,w(N^-(y))$, so some $y$ has $\mu(N^-(y))\ge1$. By Lemma~\ref{lem:subset} some $x\in N^+(y)$ has $\mu(N^+(x)\cap N^+(y))\le\mu(N^+(y))/\Theta_4$. The sets $\{y\}$, $N^-(y)$, $N^+(y)$ and $N^+(x)\setminus N^+(y)$ are disjoint, since $D$ has no closed walk of length $2$ or $3$. Hence $\mu(D)>1+\mu(N^+(y))(1-1/\Theta_4)+1\ge3-1/\Theta_4$, as $\mu(N^+(y))\ge1$ and $\Theta_4\ge2$. So $\Theta_4\ge3-1/\Theta_4$, that is $\Theta_4\ge(3+\sqrt5)/2$.
\end{proof}

\begin{definition}[levels and balls]\label{def:balls}
Let $(D,w)\in\cD_g$ and let $o$ be a vertex, the \emph{root}. The \emph{level} of $x$ is $\lev(x)=\dist(o,x)$; $\Lambda_i$ is the set of vertices of level $i$, $B_i=\Lambda_1\cup\dots\cup\Lambda_i=B^+_i(o)\setminus\{o\}$ (so $B_0=\emptyset$) and $b_i=\mu(B_i)$; we put $b_{-1}=0$. A function $\ub$ on $\{0,\dots,g-1\}$ is a \emph{ball bound at girth $g$} if $b_i\ge\ub(i)\ge0$ at every root of every member of $\cD_g$; we write $\ub_{g'}$ for a ball bound at girth $g'$.
\end{definition}

Throughout Part~\ref{part:two}, $K$ denotes a number with $1<K\le\Theta_g$, and $q=1-1/K$; note $1+q+\dots+q^{i-1}=K(1-q^i)$.

\begin{lemma}[levels]\label{lem:wlevels}
Let $(D,w)\in\cD_g$ with a root.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $0\le i\le g-2$, every out-neighbour of a vertex of level $i$ has a level between $1$ and $i+1$.
\item $b_1\ge1$. If $1\le i\le g-2$ and $b_i<\Theta_g$, then $\Lambda_{i+1}\ne\emptyset$.
\item \textup{(growth)} Let $\Omega$ be a set of vertices, $X\subseteq\Omega$ nonempty, and $\delta>0$ such that every vertex of $X$ has out-mass at least $\delta$ in $\Omega$. Then $\mu\bigl(X\cup(N^+(X)\cap\Omega)\bigr)\ge q\,\mu(X)+\delta$. Consequently, if $X_0\subseteq\Omega$ is nonempty and $X_{i+1}=X_i\cup(N^+(X_i)\cap\Omega)$, then $\mu(X_i)\ge q^i\mu(X_0)+\delta\,K(1-q^i)$ for every $i\ge1$ such that every vertex of $X_{i-1}$ has out-mass at least $\delta$ in $\Omega$.
\item $b_{j+1}\ge1+q\,b_j$ for $1\le j\le g-2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $x\in\Lambda_i$ and $xy$ is an arc, $\dist(o,y)\le i+1$; and $y\ne o$, since otherwise there is a closed walk of length $i+1<g$. (b) $\Lambda_1=N^+(o)$. If $\Lambda_{i+1}=\emptyset$, then by (a) every vertex of $B_i$ has all its out-neighbours in $B_i$, so $(D[B_i],w)\in\cD_g$ with unit at least $r$, and $\Theta_g\le b_i$. (c) By Lemma~\ref{lem:subset} some $x\in X$ has $\mu(N^+(x)\cap X)\le\mu(X)/\Theta_g\le\mu(X)/K$, so $\mu(N^+(x)\cap\Omega\setminus X)\ge\delta-\mu(X)/K$. The second claim follows by induction, as $X_0\subseteq X_1\subseteq\cdots$. (d) Apply (c) with $X=B_j$, $\delta=1$ and $\Omega$ the set of all vertices except $o$, using (a).
\end{proof}

\begin{lemma}[local ball bound]\label{lem:local}
Let $D$ be a digraph of girth at least $g'$ with a positive weighting $w$, let $r>0$, $\mu=w/r$, and let $\ub_{g'}$ be a ball bound at girth $g'$. Let $x$ be a vertex, $1\le i\le g'-1$ and $\delta>0$, and suppose that every vertex $y$ with $\dist(x,y)<i$ has $\mu(N^+(y))\ge\delta$. Then the vertices $y$ with $1\le\dist(x,y)\le i$ have mass at least $\delta\,\ub_{g'}(i)$.
\end{lemma}
\begin{proof}
Add new vertices $y_1,\dots,y_{g'}$ of weight $\delta r$ with the arcs $y_1y_2,\dots,y_{g'-1}y_{g'},y_{g'}y_1$, and an arc from every vertex $y$ of $D$ with $\dist(x,y)\ge i$ (or with no walk from $x$) to $y_1$. No arc leaves the new cycle, so the girth is still at least $g'$, and every vertex has out-weight at least $\delta r$; so the new weighted digraph is in $\cD_{g'}$, with unit $r'\ge\delta r$. Distances from $x$ to vertices of $D$ do not change, and $y_1$ has distance at least $i+1$ from $x$; so the ball of radius $i$ at the root $x$ is the same set, and its weight is at least $r'\ub_{g'}(i)\ge\delta r\,\ub_{g'}(i)$.
\end{proof}

\begin{lemma}[two balls at one root; Liu \cite{L}]\label{lem:twoballs}
Let $(D,w)\in\cD_g$ and $i,i'\ge0$ with $i+i'=g-1$. Then $\mu(D)>\min_o\bigl(b_i(o)+b_{i'}(o)\bigr)$, where $b_i(o)$ is the mass of the ball of radius $i$ at the root $o$. Consequently, if $b_i+b_{i'}\ge\Theta^*$ at every root of every member of $\cD_g$, then $\Theta_g\ge\Theta^*$.
\end{lemma}
\begin{proof}
By the half-ball lemma (Lemma~\ref{lem:half}) some vertex $o$ has $\beta_i(o)+\beta_{i'}(o)\le w(V(D))$, that is $w(o)+w(B_i(o))+w(B_{i'}(o))\le w(V(D))$. Divide by $r$ and use $w(o)>0$.
\end{proof}

%% file: girth_v11/p2_cuts.tex
\section{Cuts in the open form}\label{sec:wcuts}
A \emph{cut} keeps the first $i$ levels of a ball, possibly without a set $F$ of vertices of level $i$, adds arcs and raises weights so that every vertex has out-weight at least $r$ again, and compares the total mass with $\Theta_{g'}$, where $g'$ is the girth of the new digraph. All cuts of Part~\ref{part:two} are instances of Propositions~\ref{prop:strip} and~\ref{prop:walk}.

\begin{setting}[cut data]\label{set:cut}
$g\ge5$, $(D,w)\in\cD_g$ with a root, an integer $i$ with $1\le i\le g-1$ (the \emph{cut level}), a set $F\subseteq\Lambda_i$ with $\zeta=\mu(F)<b_i$, and $0\le\pi<1$. The vertices of $B_i\setminus F$ are \emph{retained}. Optionally there is a \emph{repair}: a set $\cR$ of retained vertices of the levels $i-1$ and $i$, a vertex $o'\in B_{i-1}\setminus\cR$ (the \emph{return vertex}), a vertex $v$, and integers $L',k\ge0$, such that every $x\in\cR$ has a walk of length at most $L'$ to $v$ and $v$ has a walk of length at most $k$ to $o'$; we put $J=L'+k$ (the \emph{charge}). Without repair, $\cR=\emptyset$ and $J=0$. The \emph{loss condition} is:
\begin{itemize}
\item[(LC)] every retained vertex of level $i-1$ or $i$ that is not in $\cR$ has out-mass at least $1-\pi$ in $B_i\setminus F$.
\end{itemize}
\end{setting}

For integers $n\ge1$ and $J\ge0$ with $J<g$ put $g_n(J)=g-J-\lfloor(g-J)/(n+1)\rfloor$, and $g_0(J)=g-J$. For $n\ge1$, $g_n(J)$ is the least integer $a$ with $a+\lfloor a/n\rfloor+J\ge g$: indeed $a+\lfloor a/n\rfloor=\lfloor a(n+1)/n\rfloor\ge g-J$ if and only if $a\ge\lceil(g-J)n/(n+1)\rceil$.

\begin{definition}[the cut digraph $H_n$]\label{def:Hs}
In Setting~\ref{set:cut}, let $0\le n\le i-1$. The \emph{strip} $\cS_n$ is $B_i$ if $n=0$ and $\Lambda_{i-n}\cup\dots\cup\Lambda_i$ if $n\ge1$. The digraph $H_n$ has the retained vertices as vertices and the following arcs:
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item the arcs of $D$ between retained vertices;
\item if $n\ge1$, the \emph{shortcuts} $xx'$, where $x$ is a retained vertex of level $i-1$ or $i$, $y\in N^+(x)$ has level at most $i-n-1$, and $x'\in N^+(y)$;
\item the \emph{repair arcs} $xx'$, where $x\in\cR$ and $o'x'$ is an arc of the kind (A1) or (A2).
\end{enumerate}
Its weighting is $\omega(x)=w(x)/(1-\pi)$ if $x\in\cS_n$, and $\omega(x)=w(x)$ otherwise.
\end{definition}

\begin{proposition}[strip cut, Liu \cite{L}]\label{prop:strip}
In Setting~\ref{set:cut}, assume \textup{(LC)}, let $0\le n\le i-1$, and suppose $g_n(J)\ge2$. Then $H_n$ has girth at least $g_n(J)$, every vertex has $\omega$-out-weight at least $r$, and
\begin{equation}\label{eq:strip}
\Theta_{g_n(J)}\ \le\ b_i-\zeta+\bigl(\mu(\cS_n)-\zeta\bigr)\frac{\pi}{1-\pi}.
\end{equation}
If moreover $g-J\ge3$, then
\begin{equation}\label{eq:striprecip}
\frac{g-J}2\ \le\ b_i-\zeta+\bigl(\mu(\Lambda_{i-1}\cup\Lambda_i)-\zeta\bigr)\frac{\pi}{1-\pi}.
\end{equation}
\end{proposition}
\begin{proof}
\emph{Closed walks.} Along an arc of $D$ the level rises by at most $1$. A shortcut starts at a level $\ge i-1$ and ends at a level $\le i-n$, so it falls by at least $n-1$. A repair arc $xx'$ for which $o'x'$ is an arc of $D$ rises by at most $1$, as $\lev(x)\ge i-1$ and $\lev(x')\le\lev(o')+1\le i$; if $o'x'$ is a shortcut, $xx'$ falls by at least $n-1$. Call shortcuts and repair arcs of the second kind \emph{long}. Let $\mathcal C$ be a closed walk of $H_n$ with $a$ arcs, $a'$ of them long. The level changes sum to $0$, so $a-a'\ge(n-1)a'$, that is $a'\le\lfloor a/n\rfloor$ for $n\ge1$; for $n=0$ there are no long arcs. Replace every arc of $\mathcal C$ by a walk of $D$: an arc of $D$ by itself, a shortcut $xx'$ by $x,y,x'$, and a repair arc $xx'$ by a walk $x\leadsto v\leadsto o'$ followed by the one or two arcs of $D$ that stand for $o'x'$. Each arc of $\mathcal C$ contributes $1$ or $2$ arcs of its own (the latter for long arcs), $a+a'$ in all. If $\mathcal C$ has no repair arc, this is a closed walk of $D$ of length $a+a'$. Otherwise mark, for every repair arc, the occurrence of $v$ in its walk; the part between two cyclically consecutive marks is a closed walk of $D$ that consists of one walk $v\leadsto o'$, one walk $x\leadsto v$ and some own arcs, of length at most $J+a+a'$ (Figure~\ref{fig:strip}). In both cases $D$ has a closed walk of length at most $a+\lfloor a/n\rfloor+J$ ($a+J$ if $n=0$), which is less than $g$ if $a<g_n(J)$. So $H_n$ has no closed walk of length less than $g_n(J)\ge2$; in particular no arc of (A2) or (A3) is a loop, and $H_n$ is a digraph.

\emph{Out-weights.} Let $x$ be retained. If $\lev(x)\le i-2$, all out-neighbours of $x$ are retained (Lemma~\ref{lem:wlevels}(a)), and $\omega\ge w$. If $\lev(x)\ge i-1$ and $x$ has an out-neighbour $y$ of level at most $i-n-1$ ($n\ge1$), then $N^+(y)$ is retained and consists of out-neighbours of $x$ in $H_n$ ($x\notin N^+(y)$, as $D$ has no closed walk of length $2$), so $\omega(N^+_{H_n}(x))\ge w(N^+(y))\ge r$. If $\lev(x)\ge i-1$, $x\notin\cR$ and $x$ has no such out-neighbour, then by (LC) its retained out-neighbours have mass at least $1-\pi$ and lie in the strip, so their $\omega$-weight is at least $r$. Finally a vertex $x\in\cR$ has all out-neighbours of $o'$ of the kinds (A1), (A2) as out-neighbours, and $o'\notin\cR$ is one of the previous cases.

\emph{Weight.} $F$ lies in the strip, so the total $\omega$-weight divided by $r$ is $(b_i-\zeta)-(\mu(\cS_n)-\zeta)+(\mu(\cS_n)-\zeta)/(1-\pi)$, the right side of \eqref{eq:strip}. As $H_n$ with $\omega$ lies in $\cD_{g_n(J)}$ and its unit is at least $r$, \eqref{eq:strip} follows.

\emph{The reciprocal form.} Consider $H_0$ (which has no shortcuts) with the weighting $w$. As above, it has girth at least $g-J\ge3$. A retained vertex has out-mass at least $1$ if its level is at most $i-2$, and at least $1-\pi$ otherwise (by (LC), or through $o'$). Lemma~\ref{lem:recip} gives $\frac{g-J}2\le b_{i-2}+(\mu(\Lambda_{i-1}\cup\Lambda_i)-\zeta)/(1-\pi)$, which is \eqref{eq:striprecip}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.95cm,>=Stealth,font=\small]
\foreach \y/\lab in {0/{$\le i-n-1$},1/{$i-n$},2/{$i-1$},3/{$i$},4/{$i+1$}}{\draw[black!25] (0,\y)--(10,\y); \node[left] at (-0.1,\y) {\lab};}
\fill[blue!8] (0,0.6) rectangle (10,3.4); \node[right] at (10.1,2) {\footnotesize weight $\frac{w}{1-\pi}$};
\node[right] at (10.1,0) {\footnotesize weight $w$};
\draw[fill=black!8] (7.6,2.8) rectangle (9.8,3.2); \node at (8.7,3) {$F$};
\fill (1,3) circle (1.6pt) node[above] {$x$}; \fill (1.8,0) circle (1.6pt) node[below] {$y$}; \fill (2.8,1) circle (1.6pt) node[right] {$x'$};
\draw[->] (1.05,2.92)--(1.75,0.08); \draw[->] (1.85,0.08)--(2.75,0.92);
\draw[->,dashed,thick,blue!70!black] (1.1,2.95) .. controls (2.2,2.4) .. (2.75,1.1) node[pos=0.4,right] {\footnotesize shortcut};
\fill (4.5,3) circle (1.6pt) node[above left] {$x\in\cR$};
\fill (5.6,4) circle (1.6pt) node[above] {$v$};
\fill (6.8,1.9) circle (1.6pt) node[below] {$o'$};
\fill (5.3,2.3) circle (1.6pt);
\draw[->,decorate,decoration={snake,amplitude=1pt,segment length=6pt}] (4.55,3.08)--(5.52,3.93);
\node at (4.75,3.65) {\footnotesize $\le L'$};
\draw[->,decorate,decoration={snake,amplitude=1pt,segment length=6pt}] (5.68,3.93)--(6.75,2.0);
\node at (6.6,3.25) {\footnotesize $\le k$};
\draw[->] (6.72,1.95)--(5.38,2.27);
\draw[->,dashed,thick,red!70!black] (4.55,2.92) .. controls (4.8,2.5) .. (5.22,2.33) node[pos=0.2,left] {\footnotesize repair};
\end{tikzpicture}
\caption{The cut digraph $H_n$ of Definition~\ref{def:Hs}. A vertex of level $i-1$ or $i$ with an out-neighbour $y$ below the strip gets the out-neighbours of $y$ (a shortcut, which falls by at least $n-1$ levels). A vertex of $\cR$ gets the out-neighbours of the return vertex $o'$; on a closed walk the walks to $v$ and from $v$ to $o'$ are paid once between two consecutive passages through $v$.}\label{fig:strip}
\end{figure}

In this and all later statements of Part~\ref{part:two} a value $\Theta_{g'}$ may be replaced by any smaller number: the proofs use $\Theta_{g'}$ only through $\Theta_{g'}\le\mu(H)$ for weighted digraphs $H\in\cD_{g'}$, and through $K\le\Theta_g$.

The next cut is the cut $\DC(1,1)$ of Part~\ref{part:one} (Definition~\ref{def:DC11}) in the open form, at an arbitrary root and with a deleted set $F$ in place of the dilution. As the setting differs, we give its short proof; the girth comes from Lemma~\ref{lem:pair}.

\begin{proposition}[walk closure]\label{prop:walk}
In Setting~\ref{set:cut} without repair, assume \textup{(LC)} and $i\ge2$. Then
\[
\Theta_{\lceil g/2\rceil}\ \le\ b_i-\zeta+\bigl(\mu(\Lambda_{i-1}\cup\Lambda_i)-\zeta\bigr)\frac{\pi}{1-\pi}-\frac{q}{1+q}\,b_{i-3}.
\]
\end{proposition}
\begin{proof}
Let $Q$ be the set of vertices of $\Lambda_{i-1}$ with an out-neighbour in $B_{i-2}$, and $P$ the set of retained vertices of $\Lambda_i$ with an out-neighbour in $B_{i-1}$. Fix \emph{hosts}: for $x\in Q$ an out-neighbour $h(x)\in B_{i-2}$; for $x\in P$ an out-neighbour $h(x)\in B_{i-1}\setminus Q$ if there is one, and otherwise $h(x)=h(x')$ for an out-neighbour $x'\in Q$ of $x$. All hosts lie in $Y=(B_i\setminus F)\setminus(P\cup Q)$, at levels at most $i-1$. Let $H$ have vertex set $Y$ and the arcs: the arcs of $D$ inside $Y$; the \emph{transfers} $x\,h(x')$ for $x\in Y$ and $x'\in N^+(x)\cap(P\cup Q)$; and the \emph{expansions} $xx''$ for $x\in Y$ of level at most $i-2$, $y\in N^+(x)$ of level at most $i-3$ and $x''\in N^+(y)$. No arc is a loop, as $D$ has no closed walk of length at most $3$. The weight $\omega(x)$ of $x\in Y$ is $w(x)/(1+q)$ on the levels $\le i-3$, $w(x)$ on level $i-2$ and $w(x)/(1-\pi)$ on the levels $i-1$, $i$, plus $w(x')/(1-\pi)$ for every $x'\in P\cup Q$ with $h(x')=x$. $Y\supseteq\Lambda_1$ is nonempty (for $i=2$, $Q=\emptyset$).

\emph{Out-weights.} Distinct out-neighbours of $x$ contribute distinct summands to $\omega(N^+_H(x))$: own weights of vertices of $Y$, or moved weights. Let $x\in Y$.
If $x\in\Lambda_i$, it has no out-neighbour in $B_{i-1}$, so by (LC) its retained out-neighbours lie in $(Y\cap\Lambda_i)\cup P$, weigh at least $(1-\pi)r$ and are carried with the factor $1/(1-\pi)$.
If $x\in\Lambda_{i-1}$, then $x\notin Q$, so its out-neighbours lie in $\Lambda_{i-1}\cup\Lambda_i$; by (LC) the retained ones weigh at least $(1-\pi)r$, and they are carried with the factor $1/(1-\pi)$.
If $\lev(x)\le i-2$, its out-neighbours lie in $B_{i-1}$, none is deleted, and all are carried with a factor at least $1$, except those of level $\le i-3$, which have the factor $1/(1+q)$. Let $X=N^+(x)\cap B_{i-3}$. If $X=\emptyset$, $\omega(N^+_H(x))\ge w(N^+(x))\ge r$. Otherwise, by Lemma~\ref{lem:subset}, some $y\in X$ has $\mu(N^+(y)\setminus X)\ge1-\mu(X)/K$; these vertices lie in $B_{i-2}\subseteq Y$, are out-neighbours of $x$ in $H$ through expansions, and differ from $x$. Counting every vertex of $X\cup N^+(y)$ with the factor $1/(1+q)$ and what carries $N^+(x)\setminus X$ once more with the factor $1-1/(1+q)=q/(1+q)$, we get in units of $r$
\[\frac{\mu(X)+1-\mu(X)/K}{1+q}+\frac{q\,(\mu(N^+(x))-\mu(X))}{1+q}=\frac{1+q\,\mu(N^+(x))}{1+q}\ \ge1.\]

\emph{Girth.} Every arc of $H$ has a type with respect to $D$ (Definition~\ref{def:walkarcs}): arcs of $D$ have type $1$, expansions and transfers through $x'$ with $h(x')\in N^+(x')$ have type at most $2$, and the other transfers (through $x'\in P$ and its out-neighbour in $Q$) type at most $3$. So an arc of type $3$ is such a transfer; it starts at an in-neighbour of a vertex of $\Lambda_i$, so at a level $\ge i-1$, and ends at a level $\le i-2$. An arc from a level $\le i-2$ to a level $\ge i-1$ is an arc of $D$: expansions end at level $\le i-2$, and the removed out-neighbours of a vertex of level $\le i-2$ lie in $Q$, whose hosts lie in $B_{i-2}$. By Lemma~\ref{lem:pair} with $a=i-1$, $H$ has girth at least $\lceil g/2\rceil\ge3$.

\emph{Weight.} The total $\omega$-weight divided by $r$ is $b_{i-3}/(1+q)+\mu(\Lambda_{i-2})+(\mu(\Lambda_{i-1}\cup\Lambda_i)-\zeta)/(1-\pi)$, which is the right side of the claim.
\end{proof}

The cut level $i=j+1$ with $F=\Lambda_{j+1}$ gives bounds for consecutive balls.

\begin{corollary}[one-step rules]\label{cor:onestep}
Let $(D,w)\in\cD_g$, $g\ge5$, with a root, and let $1\le j\le g-2$. Then $b_{j+1}\ge1+q\,b_j$. Moreover, let $\ub'(0),\dots,\ub'(j)$ be numbers with $b_{i'}\ge\ub'(i')$ for $0\le i'\le j$. Then $b_{j+1}\ge\ub'(j)+(\Theta'-\ub'(j))/(\Theta'-\ub'(j-n))$ whenever $\Theta'-\ub'(j-n)>1$ and one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n=1$ and $\Theta'=g/2$;
\item $1\le n\le j$, $g_n(0)\ge2$ and $\Theta'\le\Theta_{g_n(0)}$;
\item $j\ge2$, $n=1$ and $\Theta'\le\Theta_{\lceil g/2\rceil}+\frac{q}{1+q}\ub'(j-2)$.
\end{enumerate}
\end{corollary}
\begin{proof}
The first bound is Lemma~\ref{lem:wlevels}(d). In each case, if $\mu(\Lambda_{j+1})<1$, then
\begin{equation}\label{eq:onestepcut}
\Theta'\le b_{j-n}+\frac{b_j-b_{j-n}}{1-\mu(\Lambda_{j+1})}.
\end{equation}
Indeed, take $i=j+1$, $F=\Lambda_{j+1}$, $\pi=\mu(\Lambda_{j+1})$ in Setting~\ref{set:cut}; then $\zeta=\pi<1\le b_i$, and (LC) holds because vertices of level $j$ lose only out-neighbours in $\Lambda_{j+1}$ and no vertex of level $i$ is retained. The right sides of \eqref{eq:striprecip}, \eqref{eq:strip} and Proposition~\ref{prop:walk} become those of \eqref{eq:onestepcut} in the cases (i), (ii), (iii) (for (iii), $b_j+\mu(\Lambda_j)\pi/(1-\pi)=b_{j-1}+\mu(\Lambda_j)/(1-\pi)$, and $\frac{q}{1+q}b_{j-2}\ge\frac{q}{1+q}\ub'(j-2)$).

The function $t\mapsto t+(\Theta'-t)/(\Theta'-\ub'(j-n))$ is increasing, as $\Theta'-\ub'(j-n)>1$, and at most $t$ for $t\ge\Theta'$. If $b_j\ge\Theta'$, its value at $\ub'(j)$ is at most its value at $b_j$, which is at most $b_j\le b_{j+1}$. Let $b_j<\Theta'$. If $\mu(\Lambda_{j+1})\ge1$, then $b_{j+1}\ge b_j+1$, which is at least its value at $b_j$, as $\ub'(j-n)\le b_j$. Otherwise \eqref{eq:onestepcut} with $b_{j-n}\le b_j<\Theta'$ gives $\mu(\Lambda_{j+1})\ge(\Theta'-b_j)/(\Theta'-b_{j-n})\ge(\Theta'-b_j)/(\Theta'-\ub'(j-n))$, so again $b_{j+1}$ is at least its value at $b_j$, hence at $\ub'(j)$.
\end{proof}

%% file: girth_v11/p2_top.tex
\section{The top of a ball: lists and missed mass}\label{sec:top}
\begin{setting}\label{set:top}
In Sections~\ref{sec:top}--\ref{sec:returns}: $g\ge5$, $(D,w)\in\cD_g$, $1<K\le\Theta_g$, $q=1-1/K$; $\ub$ is a nondecreasing ball bound at girth $g$, and $\ub_{g'}$ a ball bound at girth $g'$ for $g'<g$ ($\ub_g=\ub$, $\ub(-1)=0$). A root is fixed, and $j\ge1$ is an integer with $j+2\le g/2$. The numbers $\bb,p_0,p_1,p_2$ satisfy
\[ b_j\le\bb,\qquad \mu(\Lambda_j)\le p_0,\qquad 0<\mu(\Lambda_{j+1})\le p_1,\qquad \mu(\Lambda_{j+2})<p_2. \]
The vertices of $\Lambda_{j+1}$ are the \emph{targets}; the \emph{fraction} of a set $X$ of targets is $\mu(X)/\mu(\Lambda_{j+1})$.
\end{setting}
By Lemma~\ref{lem:wlevels}(a), out-neighbours of vertices of $\Lambda_j$, $\Lambda_{j+1}$ have levels at most $j+1$, $j+2$, and $b_j\ge b_1\ge1$. For $0\le n\le j-1$ the strip $\Lambda_{j-n}\cup\dots\cup\Lambda_j$ has mass $b_j-b_{j-n-1}\le\bb-\ub(j-n-1)$.

\begin{definition}[covering, missed mass, returns]\label{def:cover}
Let $L\ge1$. A vertex $x\in\Lambda_j$ \emph{covers} a target $v$ \emph{within $L$} if there is a walk $x=y_0,y_1,\dots,y_a=v$ with $1\le a\le L$ and $y_0,\dots,y_{a-1}\in\Lambda_j$; $\Cov_L(x)$ is the set of targets covered by $x$ within $L$. The \emph{missed mass} of a target $v$ is $m_L(v)=p_0-\mu\{x\in\Lambda_j:\ v\in\Cov_L(x)\}\ \ge0$. A target \emph{returns within $k$ steps} if it has a walk of length at most $k$ to a vertex of $B_{j-1}$.
\end{definition}

\begin{definition}[lists]\label{def:list}
A \emph{list} is a sequence $x_1,x_2,\dots$ of distinct vertices of $\Lambda_j$; the \emph{rank} of $x_a$ is $\mu\{x_1,\dots,x_{a-1}\}$, and the mass of the list is the mass of the set of its members. For a function $\delta(\cdot)$, a $\delta(\cdot)$-list is a list in which every $x_a$ has out-mass at least $\delta(\text{rank of }x_a)$ in $\Lambda_{j+1}\cup\{x_1,\dots,x_{a-1}\}$. A \emph{$(\bz,\delta)$-list} is a list of mass at least $\bz$ with the constant function $\delta$.
\end{definition}
A $(\bz,\delta)$-list with $\bz>p_0$ or $\delta>p_1$ cannot exist: its mass is at most $\mu(\Lambda_j)$, and its first vertex has out-mass at most $\mu(\Lambda_{j+1})$ in $\Lambda_{j+1}$.

\begin{lemma}[lists]\label{lem:lists}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\Theta'>\bb'$ and $\bar\mu\ge1$ be numbers such that $\Theta'\le\bb'-\zeta+(\bar\mu-\zeta)\pi/(1-\pi)$ whenever $F\subseteq\Lambda_j$, $\zeta=\mu(F)<1$, $\zeta\le\pi<1$ and every vertex of $\Lambda_j\setminus F$ has out-mass at least $1-\pi$ in $B_j\setminus F$. Then there is a $(\bz,\delta)$-list with $\bz=\frac{\Theta'-\bb'}{\Theta'-\bb'+\bar\mu-1}$ and $\delta=\frac{\Theta'-\bb'}{\Theta'-\bb'+\bar\mu}$.
\item The hypothesis of \textup{(a)} holds for $(\Theta',\bb',\bar\mu)=\bigl(\Theta_{g_n(0)},\bb,\bb-\ub(j-n-1)\bigr)$ with $1\le n\le j-1$ and $g_n(0)\ge2$, for $(\Theta_g,\bb,\bb)$, and, if $j\ge2$, for $\bigl(\Theta_{\lceil g/2\rceil},\ \bb-\frac{q}{1+q}\ub(j-3),\ \bb-\ub(j-2)\bigr)$.
\item If $j\ge2$, $\bb<g/2$ and $p_0\le\bb-\ub(j-2)$, there is a $(\bz,\delta)$-list with
\[\bz=\frac{g/2-\bb}{g/2-\bb+[\bb-\ub(j-2)-1]_+},\qquad \delta=\min\Bigl\{\bz,\ \frac{g/2-\bb}{g/2-\bb+p_0}\Bigr\}.\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Build the list greedily. Suppose a list $F$ of mass $\zeta<\bz$ is built and no vertex of $\Lambda_j\setminus F$ has out-mass at least $\delta$ in $\Lambda_{j+1}\cup F$. Every out-neighbour of a vertex of $\Lambda_j$ lies in $B_j\cup\Lambda_{j+1}$, so every vertex of $\Lambda_j\setminus F$ has out-mass more than $1-\delta$ in $B_j\setminus F$; let $\delta'<\delta$ be the largest loss (or $0$). If $\zeta\ge\delta$, take $\pi=\zeta$: then $\bb'-\zeta+(\bar\mu-\zeta)\frac\zeta{1-\zeta}=\bb'+(\bar\mu-1)\frac\zeta{1-\zeta}<\bb'+(\bar\mu-1)\frac{\bz}{1-\bz}=\Theta'$ (or $=\bb'<\Theta'$ if $\bar\mu=1$). If $\zeta<\delta$, take $\pi=\max\{\zeta,\delta'\}<\delta$: then $\bb'-\zeta+(\bar\mu-\zeta)\frac\pi{1-\pi}\le\bb'+\bar\mu\frac\pi{1-\pi}<\bb'+\bar\mu\frac\delta{1-\delta}=\Theta'$. Both contradict the hypothesis (note $\zeta<\bz\le1$), so the list can be extended while its mass is less than $\bz$.

(b) Apply Propositions~\ref{prop:strip} and~\ref{prop:walk} with $i=j$, $\pi$ and $F$ as in (a), and no repair: $\zeta<1\le b_j$, and (LC) holds because vertices of level $j-1$ lose only out-neighbours in $F$. The right sides there are at most $\bb-\zeta+(\bb-\ub(j-n-1)-\zeta)\frac\pi{1-\pi}$, $\bb-\zeta+(\bb-\zeta)\frac\pi{1-\pi}$ and $\bb-\frac{q}{1+q}\ub(j-3)-\zeta+(\bb-\ub(j-2)-\zeta)\frac\pi{1-\pi}$, by the remark after Setting~\ref{set:top} and $b_{j-3}\ge\ub(j-3)$.

(c) Suppose as in (a) that a list $F$ of mass $\zeta<\bz$ cannot be extended, let $\delta'<\delta$ be the largest loss of a vertex of $\Lambda_j\setminus F$, and apply Lemma~\ref{lem:recip} to $D[B_j\setminus F]$, of girth at least $g$; vertices of level $j-1$ lose at most $\zeta$. Write $y_1=\mu(\Lambda_{j-1})$ and $y_2=\mu(\Lambda_j)$, so $y_1+y_2\le\bb-\ub(j-2)$ and $y_2\le p_0$.

If $\zeta\ge\delta$, or if $F=\Lambda_j$, every vertex loses at most $\zeta$, and
$\frac g2\le b_{j-2}+\frac{y_1+y_2-\zeta}{1-\zeta}=b_j+(y_1+y_2-1)\frac\zeta{1-\zeta}\le\bb+[\bb-\ub(j-2)-1]_+\frac\zeta{1-\zeta}$, which is less than $g/2$ as $\zeta<\bz$.

If $\zeta<\delta$ and $F\ne\Lambda_j$,
\[\frac g2<b_{j-2}+\frac{y_1}{1-\zeta}+\frac{y_2-\zeta}{1-\delta}=b_j+y_1\frac\zeta{1-\zeta}+y_2\frac\delta{1-\delta}-\frac\zeta{1-\delta}\le\bb+(\bb-\ub(j-2)-p_0)\frac\zeta{1-\zeta}+\frac{p_0\delta-\zeta}{1-\delta},\]
since $\frac\zeta{1-\zeta}\le\frac\delta{1-\delta}$. The right side is convex in $\zeta$; at $\zeta=0$ it is at most $g/2$ because $\delta\le\frac{g/2-\bb}{g/2-\bb+p_0}$, and at $\zeta=\delta$ it equals $\bb+(\bb-\ub(j-2)-1)\frac\delta{1-\delta}\le g/2$ because $\delta\le\bz$. This is a contradiction.
\end{proof}

\begin{lemma}[a list with a variable threshold]\label{lem:varlist}
Suppose $j\ge2$, $\bb<g/2$, $\bb-\ub(j-2)>1$, $p_0\le\bb-\ub(j-2)\le p_0+1$ and $(g/2-\bb)(1-p_0)\le p_0(\bb-\ub(j-2)-1)$. Let $\bz=\frac{g/2-\bb}{g/2-\ub(j-2)-1}$ and, for $0\le\zeta<\bz$,
\[\delta(\zeta)=1-\frac{(p_0-\zeta)(1-\zeta)}{g/2-\bb+p_0-(g/2-\ub(j-2))\zeta},\]
and $\delta(\bz)=\bz$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\delta(\zeta)-\zeta$ is nonnegative, nonincreasing and concave on $[0,\bz]$, and $\delta(\zeta)\ge\delta(0)=\frac{g/2-\bb}{g/2-\bb+p_0}$;
\item there is a $\delta(\cdot)$-list of mass at least $\bz$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\zeta^\dagger=\frac{g/2-\bb+p_0}{g/2-\ub(j-2)}$, so that the denominator in $\delta(\zeta)$ is $(g/2-\ub(j-2))(\zeta^\dagger-\zeta)$. The hypotheses give $\zeta^\dagger\le1$ (from $p_0\le\bb-\ub(j-2)$), $\zeta^\dagger\le p_0$ and $\bz\le\zeta^\dagger$ (both equivalent to $(g/2-\bb)(1-p_0)\le p_0(\bb-\ub(j-2)-1)$). Division with remainder gives, for $\zeta<\zeta^\dagger$,
\[\frac{(p_0-\zeta)(1-\zeta)}{\zeta^\dagger-\zeta}=(1+p_0-\zeta^\dagger-\zeta)+\frac{(p_0-\zeta^\dagger)(1-\zeta^\dagger)}{\zeta^\dagger-\zeta},\]
an affine function plus a convex one; so $\delta$ is concave on $[0,\zeta^\dagger)$. Further
\[\delta(\zeta)-\zeta=\frac{(1-\zeta)\bigl(g/2-\bb-(g/2-\ub(j-2)-1)\zeta\bigr)}{g/2-\bb+p_0-(g/2-\ub(j-2))\zeta},\]
which is nonnegative on $[0,\bz)$ and vanishes at $\bz$ (if $\bz=\zeta^\dagger$, the value $0$ at $\bz$ lies below the limit, which keeps concavity). Its derivative at $0$ is $-1+\frac1{g/2-\bb+p_0}-\frac{p_0(\bb-\ub(j-2)-p_0)}{(g/2-\bb+p_0)^2}\le-1+\frac{p_0}{g/2-\bb+p_0}\le0$, because $p_0(\bb-\ub(j-2)-p_0)\ge(1-p_0)(g/2-\bb+p_0)$ is again the hypothesis; with concavity, $\delta(\zeta)-\zeta$ is nonincreasing. Finally $\delta$ is concave with $\delta(0)=\frac{g/2-\bb}{g/2-\bb+p_0}\le\bz=\delta(\bz)$ (as $\bb-\ub(j-2)-1\le p_0$), so $\delta\ge\delta(0)$ on $[0,\bz]$.

(b) Suppose a list $F$ of mass $\zeta<\bz$ cannot be extended. If $F=\Lambda_j$, the first case of the proof of Lemma~\ref{lem:lists}(c) applies. Otherwise, as there, with $\delta(\zeta)$ in place of $\delta$ and $\zeta\le\delta(\zeta)<1$ (note $\zeta<\bz\le p_0$):
\[\frac g2<\bb+(\bb-\ub(j-2)-p_0)\frac\zeta{1-\zeta}+\frac{p_0\,\delta(\zeta)-\zeta}{1-\delta(\zeta)}=\bb-p_0+(\bb-\ub(j-2)-p_0)\frac\zeta{1-\zeta}+\frac{p_0-\zeta}{1-\delta(\zeta)}=\frac g2,\]
where the last equality is the definition of $\delta(\zeta)$.
\end{proof}

\begin{lemma}[missed mass of returning targets]\label{lem:retmiss}
Let $j\ge2$, $L,k\ge1$, $J=L+k<g$, and let $v$ be a target that returns within $k$ steps. Then $m_L(v)$ is at least each of the following numbers whose conditions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\frac{\Theta'-\bb}{\Theta'-\bb+\bar\mu-1}$, for $(\Theta',\bar\mu)=\bigl(\Theta_{g_n(J)},\bb-\ub(j-n-1)\bigr)$ with $1\le n\le j-1$, or $(\Theta',\bar\mu)=(\Theta_{g-J},\bb)$; if $\Theta'>\bb$, $\bar\mu\ge1$ and the index of $\Theta$ is at least $2$.
\item $\frac{(g-J)/2-\bb}{(g-J)/2-\bb+[\bb-\ub(j-2)-1]_+}$, if $(g-J)/2>\bb$ and $g-J\ge3$.
\item $\frac{\Theta'-\bb+p_0}{\max\{1,\,\Theta'-\xi\}}$, if $\Theta'>\bb-p_0$, $\xi\le\bb-p_0$, and $(\Theta',\xi)$ is one of the following, with $1\le n\le j-1$, $\xi\le\ub(j-1-n)$, or with $n=0$, $\xi=0$:
\begin{enumerate}[label=\textup{(c\arabic*)}]
\item $\Theta'=\Theta_{g_n(J+1)}$, if $g_n(J+1)\ge2$;
\item $\Theta'=\ub_{g_n(0)}(i')$, if $1\le i'\le\min\{g_n(J+1),g_n(0)-1\}$;
\item $\Theta'=(g-J-1)/2$ and $\xi\le\ub(j-2)$, if $g-J-1\ge3$.
\end{enumerate}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $o'\in B_{j-1}$ be the end of a walk of length at most $k$ from $v$, and let $F_v$ be the set of vertices of $\Lambda_j$ that do not cover $v$, $\pi=\mu(F_v)$. Then $m_L(v)=(p_0-\mu(\Lambda_j))+\pi\ge\pi$.

(a), (b) Suppose $\pi$ is less than the number in question. Take $i=j$, $F=F_v$ (so $\zeta=\pi<1\le b_j$), and the repair with $\cR=\Lambda_j\setminus F_v$, the return vertex $o'$, $L'=L$ and charge $J$; every $x\in\cR$ has a walk of length at most $L$ to $v$. (LC) holds, as vertices of level $j-1$ lose only out-neighbours in $F_v$. Proposition~\ref{prop:strip} gives $\Theta'\le b_j-\pi+(\bar\mu-\pi)\frac\pi{1-\pi}\le\bb+(\bar\mu-1)\frac\pi{1-\pi}<\Theta'$ in case (a), and \eqref{eq:striprecip} gives $\frac{g-J}2\le b_j+(\mu(\Lambda_{j-1}\cup\Lambda_j)-1)\frac\pi{1-\pi}<\frac{g-J}2$ in case (b).

(c) We may assume $\pi<1$; otherwise $m_L(v)\ge1\ge\frac{\Theta'-\bb+p_0}{\max\{1,\Theta'-\xi\}}$, as $\xi\le\bb-p_0$. Call a vertex of $\Lambda_{j-1}$ \emph{good} if it has an out-neighbour in $\Lambda_j\setminus F_v$. The return vertex $o'$ is not good: otherwise $D$ has a closed walk $o',x',\dots,v,\dots,o'$ of length at most $1+L+k<g$. Take $i=j$, $F=\Lambda_j$, the loss $\pi$, and (for (c1), (c3)) the repair with $\cR$ the set of good vertices, return vertex $o'$, $L'=L+1$ and charge $J+1$. (LC) holds: a vertex of $\Lambda_{j-1}$ that is not good loses only out-neighbours in $F_v$. In each case we show
\begin{equation}\label{eq:retcut}
\Theta'\le b_{j-1}+(b_{j-1}-\xi)\frac\pi{1-\pi}.
\end{equation}
For (c1) this is \eqref{eq:strip} (the strip is $\Lambda_{j-n}\cup\dots\cup\Lambda_{j-1}$ with $F=\Lambda_j$ removed, and $\xi\le b_{j-1-n}$), and for (c3) it is \eqref{eq:striprecip}. For (c2) let $H$ be the cut digraph $H_n$ without the repair arcs. By the proof of Proposition~\ref{prop:strip}, $H$ has girth at least $g_n(0)$, every vertex that is not good has $\omega$-out-weight at least $r$, and the total $\omega$-weight divided by $r$ is the right side of \eqref{eq:retcut}. No good vertex $x$ has distance $t'<i'$ from $o'$ in $H$: a walk of $H$ from $o'$ to $x$ of length $t'$ does not fall in level, so it has at most $\lfloor t'/n\rfloor$ shortcuts ($n\ge1$; none for $n=0$), and followed by an arc into $\Lambda_j\setminus F_v$, a covering walk to $v$ and the walk from $v$ to $o'$ it gives a closed walk of $D$ of length at most $t'+\lfloor t'/n\rfloor+J+1<g$, as $t'<g_n(J+1)$. So Lemma~\ref{lem:local} (with $\delta=1$, $g'=g_n(0)$) applies at the root $o'$ of $H$, and \eqref{eq:retcut} follows.

Finally $b_{j-1}=b_j-\mu(\Lambda_j)\le(\bb-p_0)+(p_0-\mu(\Lambda_j))$, so \eqref{eq:retcut} gives $\Theta'-(\bb-p_0)\le(p_0-\mu(\Lambda_j))+(\Theta'-\xi)\pi\le\max\{1,\Theta'-\xi\}\,m_L(v)$.
\end{proof}

%% file: girth_v11/p2_count.tex
\section{Counting covered pairs}\label{sec:count}
We work in Setting~\ref{set:top} and fix $L\ge1$.

\begin{definition}[selections and coverage]\label{def:coverage}
A \emph{selection} of fraction $\nu\in[0,1]$ is a map $\upsilon$ from the targets to $[0,1]$ with $\sum_v\upsilon(v)\mu(v)=\nu\,\mu(\Lambda_{j+1})$. Its \emph{coverage} is
\[\Pi_L(\upsilon)=\frac1{\mu(\Lambda_{j+1})}\sum_{x\in\Lambda_j}\mu(x)\sum_{v\in\Cov_L(x)}\upsilon(v)\mu(v).\]
A function $\Pi$ on $[0,1]$ is a \emph{coverage bound} if $\Pi_L(\upsilon)\ge\Pi(\nu)$ for every selection $\upsilon$ of every fraction $\nu$.
\end{definition}

\begin{lemma}[comparison]\label{lem:compare}
Let $\um_1\ge\dots\ge\um_{\bar\imath}\ge0$ and $0=\nu_0\le\nu_1\le\dots\le\nu_{\bar\imath}\le1$ be numbers such that, for each $i$, the targets $v$ with $m_L(v)\ge\um_i$ have fraction at least $\nu_i$. Then for every coverage bound $\Pi$ and every $i\le\bar\imath$
\[\Pi(\nu_i)+\sum_{i'\le i}(\nu_{i'}-\nu_{i'-1})\um_{i'}\le p_0\,\nu_i,\qquad \Pi(1)+\sum_{i'\le\bar\imath}(\nu_{i'}-\nu_{i'-1})\um_{i'}\le p_0.\]
\end{lemma}
\begin{proof}
For every target $v$, the mass of the vertices covering $v$ is $p_0-m_L(v)$. Hence, for a selection $\upsilon$ of fraction $\nu$,
$\Pi_L(\upsilon)=p_0\nu-\frac1{\mu(\Lambda_{j+1})}\sum_v\upsilon(v)\mu(v)m_L(v)$.
Take for $\upsilon$ the selection of fraction $\nu=\nu_i$ (or $1$) that takes the targets in the order of decreasing $m_L$, the last one partially. The subtracted sum is the integral over $[0,\nu]$ of the decreasing rearrangement of $m_L$ with respect to the fraction, which is at least $\um_{i'}$ on $[0,\nu_{i'})$; so it is at least $\sum_{i'\le i}(\nu_{i'}-\nu_{i'-1})\um_{i'}$.
\end{proof}

\begin{lemma}[coverage from lists]\label{lem:cov}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a $(\bz,\delta)$-list exists and $0\le\zeta'\le\bz$, then $\nu\mapsto\frac{\zeta'}{p_1}\bigl(\delta-(1-\nu)p_1-\frac{\zeta'}{2L}\bigr)$ is a coverage bound.
\item If $p_1<1$ and $\bb<g/2$, then $\sum_{x\in\Lambda_j}\mu(x)\frac{y(x)}{1-y(x)}\ge\frac g2-\bb$, where $y(x)=\mu(N^+(x)\cap\Lambda_{j+1})$, and
\[\Pi_0(\nu)=\frac{1-p_1}{p_1}\Bigl(\bigl(1-(1-\nu)p_1\bigr)\Bigl(\frac g2-\bb\Bigr)-p_0(1-\nu)p_1\Bigr)\]
is a coverage bound.
\end{enumerate}
\end{lemma}
\begin{proof}
For a selection $\upsilon$ of fraction $\nu$ and $x\in\Lambda_j$, the selected targets covered by $x$ have mass at least $\mu(\Cov_L(x))-(1-\nu)\mu(\Lambda_{j+1})$; so the inner sum in $\Pi_L(\upsilon)$, divided by $\mu(\Lambda_{j+1})$, is at least $\frac1{p_1}\pos{\mu(\Cov_L(x))-(1-\nu)p_1}$, as $\mu(\Lambda_{j+1})\le p_1$.

(a) Let $x$ be a list member of rank $\zeta$. We claim $\mu(\Cov_L(x))\ge\delta-\zeta/L$. Suppose not, and put $y_0=x$. For $a<L$, every target that is an out-neighbour of $y_a$ is covered by $x$ (through $y_0,\dots,y_a$), so $y_a$ has out-mass more than $\zeta/L$ to earlier list members, and we let $y_{a+1}$ be the earliest of them; as all of them lie between $y_{a+1}$ and $y_a$ in the list, the rank drops by more than $\zeta/L$. After $L$ steps the rank would be negative. Now the rank intervals $[\zeta,\zeta+\mu(x))$ of the members are disjoint and cover $[0,\zeta']$, and $\zeta\mapsto\pos{\delta-\zeta/L-(1-\nu)p_1}$ is nonincreasing; so
$\Pi_L(\upsilon)\ge\frac1{p_1}\int_0^{\zeta'}\pos{\delta-(1-\nu)p_1-\zeta/L}\,d\zeta\ge\frac{\zeta'}{p_1}\bigl(\delta-(1-\nu)p_1-\frac{\zeta'}{2L}\bigr)$.

(b) A vertex of $B_{j-1}$ has all out-neighbours in $B_j$, and $x\in\Lambda_j$ loses only $y(x)\le p_1<1$. Lemma~\ref{lem:recip} for $D[B_j]$ gives $\frac g2\le b_{j-1}+\sum_{x\in\Lambda_j}\frac{\mu(x)}{1-y(x)}$, which is the first claim, as $b_j\le\bb$. Every out-neighbour of $x$ in $\Lambda_{j+1}$ is covered by $x$, so $\mu(\Cov_L(x))\ge y(x)$. For $0\le y\le p_1<1$ we have $\pos{y-(1-\nu)p_1}\ge(1-p_1)\frac{y-(1-\nu)p_1}{1-y}=(1-p_1)\bigl((1-(1-\nu)p_1)\frac y{1-y}-(1-\nu)p_1\bigr)$. Multiply by $\mu(x)/p_1$, sum over $\Lambda_j$ and use $\mu(\Lambda_j)\le p_0$.
\end{proof}

\subsection*{Rank curves}
\begin{lemma}[rank curves]\label{lem:rank}
Assume the hypotheses of Lemma~\ref{lem:varlist}, and fix its $\delta(\cdot)$-list. Let $\Psi_1(\zeta)=\delta(\zeta)-\zeta$ and $\Psi_{i+1}(\zeta)=\max_{0\le\zeta'\le\zeta}\min\{\Psi_1(\zeta)+\zeta',\Psi_i(\zeta')\}$ on $[0,\bz]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A list member $x$ of rank $\zeta$ has $\mu(\Cov_i(x))\ge\Psi_i(\zeta)$ for every $i\ge1$.
\item Every $\Psi_i$ is concave and nonincreasing, $\Psi_i\le\delta(0)$, and $\Psi_{i+1}\ge\Psi_1$.
\item Let $0=\zeta_0<\zeta_1<\dots<\zeta_{a^*}\le\bz$, and let functions $\uPsi_i$ on $[0,\zeta_{a^*}]$, linear between consecutive nodes, satisfy $\uPsi_1(\zeta_a)\le\Psi_1(\zeta_a)$ and, for every $a$ and some $\zeta'_a\in[0,\zeta_a]$, $\uPsi_{i+1}(\zeta_a)\le\max\{\uPsi_1(\zeta_a),\min\{\uPsi_1(\zeta_a)+\zeta'_a,\uPsi_i(\zeta'_a)\}\}$. Then $\uPsi_i\le\Psi_i$ on $[0,\zeta_{a^*}]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $i=1$: $x$ has out-mass at least $\delta(\zeta)$ in $\Lambda_{j+1}$ and the earlier members, which weigh $\zeta$. Let $\zeta'\in[0,\zeta]$. If $x$ has an out-neighbour $x'$ in the list of rank at most $\zeta'$, then $\Cov_{i+1}(x)\supseteq\Cov_i(x')$, and by induction and (b) $\mu(\Cov_i(x'))\ge\Psi_i(\zeta')$. Otherwise its out-neighbours among earlier members have ranks in $(\zeta',\zeta)$, so they weigh at most $\zeta-\zeta'$, and $x$ has out-mass at least $\delta(\zeta)-(\zeta-\zeta')=\Psi_1(\zeta)+\zeta'$ in $\Lambda_{j+1}$.

(b) $\Psi_1$ is concave, nonincreasing and nonnegative by Lemma~\ref{lem:varlist}(a). Suppose $\Psi_i$ is. For $\zeta=t\zeta^{(1)}+(1-t)\zeta^{(2)}$ and $\zeta'=t\zeta'^{(1)}+(1-t)\zeta'^{(2)}$ with $t\in[0,1]$, concavity of $\Psi_1$ and $\Psi_i$ gives $\min\{\Psi_1(\zeta)+\zeta',\Psi_i(\zeta')\}\ge t\min\{\Psi_1(\zeta^{(1)})+\zeta'^{(1)},\Psi_i(\zeta'^{(1)})\}+(1-t)\min\{\Psi_1(\zeta^{(2)})+\zeta'^{(2)},\Psi_i(\zeta'^{(2)})\}$, so $\Psi_{i+1}$ is concave. Clearly $\Psi_{i+1}\le\max\Psi_i\le\delta(0)$. For $\zeta'\ge\zeta$, $\min\{\Psi_1(\zeta)+\zeta',\Psi_i(\zeta')\}\le\Psi_i(\zeta)=\min\{\Psi_1(\zeta)+\zeta,\Psi_i(\zeta)\}$, because $\Psi_i(\zeta)\le\delta(0)\le\delta(\zeta)$; so the maximum may be taken over $\zeta'\in[0,\bz]$, and $\Psi_{i+1}$ is nonincreasing because $\Psi_1$ is. Finally $\Psi_i(0)=\Psi_1(0)$, so $\zeta'=0$ gives $\Psi_{i+1}\ge\Psi_1$.

(c) By induction on $i$: the inequality at the nodes gives it on $[0,\zeta_{a^*}]$ because $\Psi_i$ is concave and $\uPsi_i$ is linear between nodes; then $\uPsi_{i+1}(\zeta_a)\le\max\{\Psi_1(\zeta_a),\min\{\Psi_1(\zeta_a)+\zeta'_a,\Psi_i(\zeta'_a)\}\}\le\Psi_{i+1}(\zeta_a)$.
\end{proof}

\begin{lemma}[coverage from rank curves]\label{lem:covrank}
Assume Lemma~\ref{lem:rank}\textup{(c)}, and for $y^*\ge0$ and $\nu\in[0,1]$ let $I_\nu(y^*)=\frac1{p_1}\int_0^{\zeta_{a^*}}\pos{\min\{\uPsi_L(\zeta),y^*\}-(1-\nu)p_1}\,d\zeta$. Then $\nu\mapsto I_\nu(p_1)$ is a coverage bound; and if $p_1<1$ and $\bb<g/2$, then
\[\nu\mapsto\frac{(1-y^*)\,[\Pi_0(\nu)]_++\nu p_1\,I_\nu(y^*)}{1-(1-\nu)p_1}\qquad\text{for any choice of }y^*=y^*(\nu)\in[(1-\nu)p_1,p_1]\]
is a coverage bound. Moreover\\ $I_\nu(y^*)\ge\frac1{2p_1}\sum_{a<a^*}(\zeta_{a+1}-\zeta_a)\pos{\min\{y^*,\uPsi_L(\zeta_a)\}+\min\{y^*,\uPsi_L(\zeta_{a+1})\}-2(1-\nu)p_1}$.
\end{lemma}
\begin{proof}
Write $y'=(1-\nu)p_1$. As in Lemma~\ref{lem:cov}, $p_1\,\Pi_L(\upsilon)\ge\sum_{x\in\Lambda_j}\mu(x)\pos{y_L(x)-y'}$ with $y_L(x)=\mu(\Cov_L(x))\le p_1$. Over the list members, $\Psi_L$ nonincreasing and $\uPsi_L\le\Psi_L$ give $\sum\mu(x)\pos{\min\{y_L(x),y^*\}-y'}\ge p_1\,I_\nu(y^*)$ as in Lemma~\ref{lem:cov}(a); with $y^*=p_1$ this is the first claim. For the second, if $p_1<1$ and $y'\le y^*\le p_1$, then for $0\le y\le p_1$
\begin{equation}\label{eq:split}
\pos{y-y'}\ \ge\ (1-p_1)(1-y^*)\Bigl(\frac y{1-y}-\frac{y'}{1-y'}\Bigr)+\frac{\nu p_1}{1-y'}\pos{\min\{y,y^*\}-y'}.
\end{equation}
Indeed, for $y\le y'$ the right side is at most $0$; for $y'\le y\le y^*$ it is $(y-y')\bigl(\frac{(1-p_1)(1-y^*)}{(1-y)(1-y')}+\frac{p_1-y'}{1-y'}\bigr)\le y-y'$; on $[y^*,p_1]$ it is convex in $y$ and equals $y-y'$ at $y=y^*$ and at $y=p_1$. Apply \eqref{eq:split} with $y=y_L(x)$, use $\frac{y_L}{1-y_L}\ge\frac{y(x)}{1-y(x)}$ and Lemma~\ref{lem:cov}(b), and sum: $p_1\Pi_L(\upsilon)\ge(1-p_1)(1-y^*)\bigl(\frac g2-\bb-\frac{p_0y'}{1-y'}\bigr)+\frac{\nu p_1}{1-y'}\,p_1\,I_\nu(y^*)$, which is $p_1$ times the claim if $\Pi_0(\nu)\ge0$. If $\Pi_0(\nu)<0$ the claim follows from $\frac{\nu p_1}{1-y'}I_\nu(y^*)\le I_\nu(p_1)$. The last inequality holds on each interval $[\zeta_a,\zeta_{a+1}]$ because $\min\{y^*,\uPsi_L\}$ is concave there, so its integral is at least the trapezoid value, and the integral of a positive part is at least the positive part of the integral.
\end{proof}

%% file: girth_v11/p2_returns.tex
\section{Returns}\label{sec:returns}
We work in Setting~\ref{set:top}. On targets we also use the \emph{scaled mass} $\hm(X)=p_1\,\mu(X)/\mu(\Lambda_{j+1})$, so that $\hm(\Lambda_{j+1})=p_1$; Lemmas~\ref{lem:subset} and~\ref{lem:wlevels}(c) hold for $\hm$ as well, since they are homogeneous. For a set $\cN$ of targets let $X_0(\cN)=\cN$ and $X_{i+1}(\cN)=X_i(\cN)\cup(N^+(X_i(\cN))\cap\Lambda_{j+1})$ (the targets reached from $\cN$ within $i$ steps inside $\Lambda_{j+1}$).

\begin{definition}[first returns, heavy vertices]\label{def:heavy}
A target $v$ has a \emph{first return} of length $i\ge1$ if there is a walk $v=v_0,\dots,v_i$ with $v_0,\dots,v_{i-1}\in\Lambda_{j+1}$ and $v_i\in B_j$. For $\varepsilon\in[0,1]$, a vertex $x\in\Lambda_j$ is \emph{heavy} if $\mu(N^+(x)\cap\Lambda_{j+1})>(1-\varepsilon)p_1$, and for $m\ge1$ the \emph{exceptional set} $\cE(m)$ is the set of targets with a walk of length at most $m-1$ to a heavy vertex.
\end{definition}

\begin{lemma}[first returns]\label{lem:first}
Suppose $K(1-p_2)>p_1$, let $k_1\ge1$, let $\cN$ be a nonempty set of targets none of which has a first return of length at most $k_1$, and $f=1-\mu(\cN)/\mu(\Lambda_{j+1})$. Write $X_i=X_i(\cN)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $i\le k_1$, every vertex of $X_{i-1}$ has $\hm$-out-mass at least $1-p_2$ in $\Lambda_{j+1}$, and $\hm(X_{k_1})\ge p_1+q^{k_1}p_1(\uf_{k_1}-f)$, where $\uf_{k_1}=\min\bigl\{1,\bigl(\frac{K(1-p_2)}{p_1}-1\bigr)(q^{-k_1}-1)\bigr\}>0$.
\item Define $a_0=(1-f)p_1$, $a_1=q a_0+1-p_2$ and, for $i\ge1$, $a_{i+1}=\max\{q a_i+1-p_2,\ a_i\}$ if $a_i\ge g(1-p_2)/2-(1-p_2)$, and otherwise
\[a_{i+1}=\max\Bigl\{q a_i+1-p_2,\ \min\Bigl\{\frac{g(1-p_2)}2-(1-p_2),\ a_i+(1-p_2)\frac{g(1-p_2)/2-a_i}{g(1-p_2)/2-a_{i-1}}\Bigr\}\Bigr\}.\]
Then $\hm(X_i)\ge a_i$ for $i\le k_1$. As functions of $f$, the $a_i$ are nonincreasing, and $a_i(f)\ge a_i(f')-p_1(f-f')$ for $f'\le f$.
\item Call a number $\uf'\le1$ \emph{admissible for $k_1$} if every such $\cN$ has $f\ge\uf'$ and $\hm(X_{k_1})\ge p_1(1+\uf'-f)$; let $0$ be admissible for $k_1=0$. Then $\uf_{k_1}$, every number $f'\le1$ with $a_{k_1}(f')>p_1$, and every number admissible for $k_1-1$ are admissible for $k_1$. The targets with a first return of length at most $k_1$ have fraction at least every admissible number.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A vertex of $X_{i-1}$ has a walk of length at most $i-1$ from $\cN$ inside $\Lambda_{j+1}$, so it has no out-neighbour in $B_j$; its out-neighbours lie in $\Lambda_{j+1}\cup\Lambda_{j+2}$, and $\mu(\Lambda_{j+2})<p_2$. The scaling factor $p_1/\mu(\Lambda_{j+1})$ is at least $1$. Lemma~\ref{lem:wlevels}(c) gives $\hm(X_{k_1})\ge q^{k_1}(1-f)p_1+(1-p_2)K(1-q^{k_1})$, which equals $p_1+q^{k_1}p_1(y-f)$ for $y=(K(1-p_2)/p_1-1)(q^{-k_1}-1)\ge\uf_{k_1}$.

(b) Let $1\le i\le k_1-1$, $a'=\hm(X_{i-1})$, $a''=\hm(X_i)$ and $a'''=\hm(X_{i+1})$. In $D[X_i]$, a vertex of $X_{i-1}$ keeps $\hm$-out-mass at least $1-p_2$ and a vertex of $X_i\setminus X_{i-1}$ at least $1-p_2-(a'''-a'')$. If $a'''-a''<1-p_2$, Lemma~\ref{lem:recip} gives $\frac g2\le\frac{a'}{1-p_2}+\frac{a''-a'}{1-p_2-(a'''-a'')}$; so if $a''<g(1-p_2)/2$, then $a'''-a''\ge(1-p_2)\frac{g(1-p_2)/2-a''}{g(1-p_2)/2-a'}$, and this also holds if $a'''-a''\ge1-p_2$. Together with Lemma~\ref{lem:wlevels}(c), $a'''$ is at least the value of the step map at $(a',a'')$. The step map is nondecreasing in both arguments on ordered pairs below $g(1-p_2)/2-(1-p_2)$ (its partial derivatives are $1-\frac{1-p_2}{g(1-p_2)/2-a'}$ and $(1-p_2)\frac{g(1-p_2)/2-a''}{(g(1-p_2)/2-a')^2}$), the cap makes it continuous where the two cases meet, and $a_0\le a_1\le\cdots$; so $\hm(X_i)\ge a_i$ follows by induction (if $\hm(X_i)$ exceeds the cap, the bound is immediate). Lowering both arguments by the same amount lowers each candidate by at most that amount, as the sum of the two partial derivatives is $1-(1-p_2)\frac{a''-a'}{(g(1-p_2)/2-a')^2}\le1$; since $a_0$ changes by $p_1(f-f')$, induction gives the last claim.

(c) For $\uf_{k_1}$: $\hm(X_{k_1})\le p_1$ and (a) give $f\ge\uf_{k_1}$, and then $q^{k_1}(\uf_{k_1}-f)\ge\uf_{k_1}-f$. If $a_{k_1}(f')>p_1$ and $f<f'$, then $\hm(X_{k_1})\ge a_{k_1}(f)\ge a_{k_1}(f')>p_1$, impossible; so $f\ge f'$ and $\hm(X_{k_1})\ge a_{k_1}(f')-p_1(f-f')>p_1(1+f'-f)$. For $\uf'$ admissible for $k_1-1$: $\cN$ has no first return of length at most $k_1-1$, and $X_{k_1}\supseteq X_{k_1-1}$. The last claim: apply the definition to the set of targets without a first return of length at most $k_1$, if it is nonempty.
\end{proof}

\begin{lemma}[exceptional sets]\label{lem:exc}
Let $\varepsilon\in[0,1]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Liu \cite{L})} If $\lceil g/m\rceil\ge3$, then $\mu(\cE(m))\le\varepsilon\,\mu(\Lambda_{j+1})\,\frac{\Theta_{\lceil g/m\rceil}}{\Theta_{\lceil g/m\rceil}-1}$.
\item If $1\le m<m'$ and $m+m'<g$, then the fractions $\chi$, $\chi'$ of $\cE(m)$, $\cE(m')$ satisfy $\varepsilon\chi'\ge\chi^2/2+\chi(\chi'-\chi)$. Consequently, for $1<\Upsilon\le2$, $\chi\le\Upsilon\varepsilon$ or $\chi'\le\frac{\Upsilon^2\varepsilon}{2(\Upsilon-1)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For every $y\in\cE(m')$ choose a heavy vertex $x_y$ and a walk from $y$ to $x_y$ of length at most $m'-1$, of length at most $m-1$ if $y\in\cE(m)$. A heavy vertex misses less than $\mu(\Lambda_{j+1})-(1-\varepsilon)p_1\le\varepsilon\mu(\Lambda_{j+1})$ of the targets.

(a) Let $D'$ be the digraph on $\cE(m)$ with the arcs $yy'$ for $y'\in N^+(x_y)\cap\cE(m)$. A closed walk of $D'$ of length $a$ gives a closed walk of $D$ of length at most $am$, so $D'$ has girth at least $\lceil g/m\rceil$ (in particular no loops). Every vertex of $D'$ has out-mass more than $\mu(\cE(m))-\varepsilon\mu(\Lambda_{j+1})$. If this is positive, $(D',w)\in\cD_{\lceil g/m\rceil}$ and $\mu(\cE(m))/(\mu(\cE(m))-\varepsilon\mu(\Lambda_{j+1}))\ge\Theta_{\lceil g/m\rceil}$, which is the claim; otherwise the claim is clear, as $\Theta_{\lceil g/m\rceil}\ge2$ (Lemma~\ref{lem:small}).

(b) Define $D'$ on $\cE(m')$ in the same way. There are no loops (they would give closed walks of length at most $m'<g$), and no two opposite arcs with an end in $\cE(m)$ (length at most $m+m'$). Count the ordered pairs $(y,y')$ of $\cE(m')$ that are not arcs, with weight $\mu(y)\mu(y')$: there are at most $\mu(\cE(m'))\,\varepsilon\mu(\Lambda_{j+1})$ of them; and at least $\frac12\mu(\cE(m))^2$ inside $\cE(m)$ (half of the off-diagonal pairs and the diagonal) plus $\mu(\cE(m))\,\mu(\cE(m')\setminus\cE(m))$ between $\cE(m)$ and the rest. Divide by $\mu(\Lambda_{j+1})^2$. For the consequence let $\chi>\Upsilon\varepsilon$; then $\chi'(\chi-\varepsilon)\le\chi^2/2$, and as $\chi\le\chi'$ also $\chi\le2\varepsilon$; the function $y\mapsto y^2/(2(y-\varepsilon))$ decreases on $(\varepsilon,2\varepsilon]$, so $\chi'\le\Upsilon^2\varepsilon/(2(\Upsilon-1))$.
\end{proof}

\begin{lemma}[one return vertex]\label{lem:onereturn}
Let $L,k_1,k_2\ge1$ with $L+k_1+k_2<g$, $\varepsilon\in[0,1]$ and $\um\ge0$, and suppose
\begin{enumerate}[label=\textup{(\roman*)}]
\item every target that returns within $k_1+k_2$ steps has $m_L\ge\um$, and
\item $\um\le\bigl(1-(1-\varepsilon)p_1\bigr)\max\{K(1-q^{k_2}),\ub(k_2)\}$.
\end{enumerate}
Then every target outside $\cE(k_1+k_2)$ with a first return of length at most $k_1$ has $m_L\ge\um$.
\end{lemma}
\begin{proof}
Let $v$ be such a target, and suppose it does not return within $k_1+k_2$ steps. Its first return ends in a vertex $x_0\in\Lambda_j$. Let $X'_0=\{x_0\}$ and $X'_{i+1}=X'_i\cup(N^+(X'_i)\cap\Lambda_j)$. Every vertex of $X'_i$ has a walk from $v$ of length at most $k_1+i$. A vertex of $X'_i$ with $i\le k_2-1$ is therefore not heavy (as $v\notin\cE(k_1+k_2)$) and has no out-neighbour in $B_{j-1}$; so it has out-mass at least $1-(1-\varepsilon)p_1$ in $\Lambda_j$. By Lemma~\ref{lem:wlevels}(c) and by Lemma~\ref{lem:local} applied to $D[\Lambda_j]$ at the root $x_0$, $\mu(X'_{k_2})\ge(1-(1-\varepsilon)p_1)\max\{K(1-q^{k_2}),\ub(k_2)\}\ge\um$. No vertex of $X'_{k_2}$ covers $v$: that would close a walk of length at most $k_1+k_2+L<g$. So $m_L(v)\ge\mu(X'_{k_2})\ge\um$.
\end{proof}

\begin{lemma}[several return vertices]\label{lem:several}
Let $L,k_2\ge1$, $k_1\ge0$, $L+k_1+k_2<g$, $\varepsilon\in[0,1]$, $\um\ge0$ with \textup{(i)} of Lemma~\ref{lem:onereturn} and $\um\le(1-(1-\varepsilon)p_1)\,K(1-q^{k_2})$. Suppose $K(1-p_2)>p_1$. For $1\le i\le k_2$ let $\Xi_i=(1-p_2)-\frac{p_1}K-\frac{i\,\um}{K(1-q^{k_2})}$, and let $k_2'$ be the number of $i\le k_2$ with $\Xi_i>0$. Let $\uf'$ be admissible for $k_1$ (Lemma~\ref{lem:first}(c)), and
\[\uf=\max\Bigl\{\uf'+\sum_{i\le k_2'}\frac{\Xi_i}{p_1q^i},\ \ \uf_{k_1}+\sum_{i\le k_2'}\frac{\Xi_i}{p_1q^{k_1+i}}\Bigr\}\]
(the second term only if $k_1\ge1$). If $\cN$ is a nonempty set of targets outside $\cE(k_1+k_2)$ with $m_L<\um$, and $f=1-\mu(\cN)/\mu(\Lambda_{j+1})$, then $f\ge\uf$ and $\hm(X_{k_1+k_2}(\cN))\ge p_1(1+\uf-f)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:onereturn}, no target of $\cN$ has a first return of length at most $k_1$. Let $1\le i\le k_2$ and let $y\in X_{k_1+i-1}(\cN)$, reached from $v\in\cN$ by a walk of length at most $k_1+i-1$. Then $y$ has no out-neighbour in $B_{j-1}$ (by (i), as $m_L(v)<\um$). Let $Y'=N^+(y)\cap\Lambda_j$. If $Y'\ne\emptyset$, grow it in $D[\Lambda_j]$ for $k_2-i$ steps as in Lemma~\ref{lem:onereturn}: the expanded vertices have walks from $v$ of length at most $k_1+k_2-1$, so they are not heavy and have no out-neighbour in $B_{j-1}$, and the final set misses $v$. With $K(1-q^{k_2})=K(1-q^{k_2-i})+q^{k_2-i}K(1-q^i)$ this gives
\[\um>m_L(v)\ge q^{k_2-i}\mu(Y')+\frac{\um}{K(1-q^{k_2})}\,K(1-q^{k_2-i}),\quad\text{so}\quad\mu(Y')<\frac{\um\,K(1-q^i)}{K(1-q^{k_2})}\le\frac{i\,\um}{K(1-q^{k_2})}.\]
Hence $y$ has $\hm$-out-mass more than $1-p_2-i\um/(K(1-q^{k_2}))$ in $\Lambda_{j+1}$, and by Lemma~\ref{lem:wlevels}(c), for $i\le k_2'$,
$\hm(X_{k_1+i})-p_1\ge q\bigl(\hm(X_{k_1+i-1})-p_1\bigr)+\Xi_i$, using $qp_1-p_1=-p_1/K$. Iterating,
\[p_1\ \ge\ \hm(X_{k_1+k_2'})\ \ge\ p_1+q^{k_2'}\bigl(\hm(X_{k_1})-p_1\bigr)+\sum_{i\le k_2'}q^{k_2'-i}\Xi_i .\]
Insert $\hm(X_{k_1})-p_1\ge p_1(\uf'-f)$ (admissibility, which also gives $f\ge\uf'$) or $\hm(X_{k_1})-p_1\ge q^{k_1}p_1(\uf_{k_1}-f)$ (Lemma~\ref{lem:first}(a)); this gives $f\ge\uf$, and then $\hm(X_{k_1+k_2})\ge\hm(X_{k_1+k_2'})\ge p_1(1+\uf-f)$, as the factor in front of $\uf-f\le0$ is $q^{k_2'}$ or $q^{k_1+k_2'}$, at most $1$.
\end{proof}

\begin{lemma}[return deadlines]\label{lem:deadline}
Fix $L$, $\um$ and $\varepsilon$, and let $\nu$ be the fraction of the targets $v$ with $m_L(v)\ge\um$. Suppose one of:
\begin{itemize}
\item[\textup{(1)}] the hypotheses of Lemma~\ref{lem:onereturn} hold, $\uf$ is admissible for $k_1$, and $k_3=k_1$;
\item[\textup{(2)}] the hypotheses of Lemma~\ref{lem:several} hold, $\uf\le1$ is at most the number $\uf$ defined there, and $k_3=k_1+k_2$.
\end{itemize}
For $i\ge0$ let $m_i=k_1+k_2+i\,k_3$ and $\chi_i$ the fraction of $\cE(m_i)$. Then $\chi_i\ge\min\{(i+1)(\uf-\nu),\,1-\nu\}$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $2m_i<g$, then $\nu\ge\min\Bigl\{\uf-\frac{\varepsilon\,\Theta_{\lceil g/m_i\rceil}}{(i+1)(\Theta_{\lceil g/m_i\rceil}-1)},\ 1-\frac{\varepsilon\,\Theta_{\lceil g/m_i\rceil}}{\Theta_{\lceil g/m_i\rceil}-1}\Bigr\}$;
\item if $m_i+m_{i+1}<g$ and $1<\Upsilon\le2$, then $\nu\ge\min\bigl\{1-\frac{\Upsilon^2\varepsilon}{2(\Upsilon-1)},\ \uf-\max\bigl\{\frac{\Upsilon\varepsilon}{i+1},\frac{\Upsilon^2\varepsilon}{2(\Upsilon-1)(i+2)}\bigr\}\bigr\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\cN_i$ be the set of targets outside $\cE(m_i)$ with $m_L<\um$, and $f_i=1-\mu(\cN_i)/\mu(\Lambda_{j+1})$, so $f_i\le\nu+\chi_i$. If $\cN_i=\emptyset$, $\chi_i\ge1-\nu$. Otherwise, as $\cE(m_i)\supseteq\cE(k_1+k_2)$, Lemma~\ref{lem:onereturn} with Lemma~\ref{lem:first}(c) (case (1)), or Lemma~\ref{lem:several} (case (2)), gives $f_i\ge\uf$ and $\hm(X_{k_3}(\cN_i))\ge p_1(1+\uf-f_i)$. So $\chi_0\ge\min\{\uf-\nu,1-\nu\}$. For $i\ge1$, $X_{k_3}(\cN_i)$ avoids $\cE(m_{i-1})$: a target of $\cE(m_{i-1})$ reached within $k_3$ steps from $v$ would put $v$ into $\cE(m_i)$. So $p_1(1+\uf-f_i)\le p_1(1-\chi_{i-1})$, that is $\nu+\chi_i\ge f_i\ge\uf+\chi_{i-1}$. Induction gives the claim. For (a) use Lemma~\ref{lem:exc}(a): $\min\{(i+1)(\uf-\nu),1-\nu\}\le\chi_i\le\varepsilon\Theta_{\lceil g/m_i\rceil}/(\Theta_{\lceil g/m_i\rceil}-1)$. For (b) use Lemma~\ref{lem:exc}(b) with $m=m_i$, $m'=m_{i+1}$: either $\chi_i\le\Upsilon\varepsilon$ or $\chi_{i+1}\le\Upsilon^2\varepsilon/(2(\Upsilon-1))$, and $\Upsilon^2\varepsilon/(2(\Upsilon-1))\ge\Upsilon\varepsilon$.
\end{proof}

%% file: girth_v11/p2_test.tex
\section{The rectangle test}\label{sec:test}
This section collects what the computation uses. Let $g\ge5$, let $1<K\le\Theta_g$, $q=1-1/K$, let $\uT_{g'}$ ($2\le g'\le g$) be numbers with $\uT_{g'}\le\Theta_{g'}$ and $\uT_g=K$, and let $\ub_{g'}$ ($2\le g'\le g$) be ball bounds at girth $g'$, with $\ub=\ub_g$ nondecreasing. In Lemmas~\ref{lem:lists}--\ref{lem:deadline} we read every $\Theta_{g'}$ as $\uT_{g'}$ (this is allowed, see Section~\ref{sec:wcuts}).

\begin{proposition}[the rectangle test]\label{prop:test}
Let $j\ge1$ with $j+2\le g/2$, and let $\bb,p_0,p_1,p_2$ be numbers. Suppose that one of the following holds:
\begin{enumerate}[label=\textup{(T\arabic*)}]\setcounter{enumi}{-1}
\item $p_0\le0$, $p_1\le0$ or $p_2\le0$;
\item one of the lists of Lemma~\ref{lem:lists} has $\bz>p_0$ or $\delta>p_1$;
\item for some $L\ge1$ there are a coverage bound $\Pi$ obtained from Lemmas~\ref{lem:cov} and~\ref{lem:covrank} (or the maximum of several), and numbers $\um_1\ge\dots\ge\um_{\bar\imath}\ge0$, $0=\nu_0\le\nu_1\le\dots\le\nu_{\bar\imath}\le1$, where each $\nu_{i'}$ is a lower bound given by Lemma~\ref{lem:deadline} for the fraction of targets with $m_L\ge\um_{i'}$, such that $\Pi(\nu_i)+\sum_{i'\le i}(\nu_{i'}-\nu_{i'-1})\um_{i'}>p_0\,\nu_i$ for some $i$, or $\Pi(1)+\sum_{i'\le\bar\imath}(\nu_{i'}-\nu_{i'-1})\um_{i'}>p_0$.
\end{enumerate}
Here hypothesis \textup{(i)} of Lemmas~\ref{lem:onereturn} and~\ref{lem:several} is to be supplied by Lemma~\ref{lem:retmiss} with $k=k_1+k_2$ (for $j=1$ it holds for every $\um$, as no target returns into $B_0=\emptyset$). Then no member of $\cD_g$ has a root with $b_j\le\bb$, $\mu(\Lambda_j)\le p_0$, $0<\mu(\Lambda_{j+1})\le p_1$ and $\mu(\Lambda_{j+2})<p_2$.
\end{proposition}
\begin{proof}
At such a root Setting~\ref{set:top} holds; (T0) contradicts $\mu(\Lambda_j)>0$ (by Lemma~\ref{lem:wlevels}(a), $\Lambda_{j+1}\ne\emptyset$ forces $\Lambda_j\ne\emptyset$), $\mu(\Lambda_{j+1})>0$ or $\mu(\Lambda_{j+2})\ge0$; (T1) contradicts Lemma~\ref{lem:lists}; and (T2) contradicts Lemma~\ref{lem:compare}.
\end{proof}

The one-step rules of Corollary~\ref{cor:onestep} are used in the following form. For $1\le j\le g-2$ and numbers $\ub'(0),\dots,\ub'(j)$, let $O_j(\ub')$ be the largest of $\ub'(j)$, $1+q\,\ub'(j)$, and the numbers $\ub'(j)+(\Theta'-\ub'(j))/(\Theta'-\ub'(j-n))$ for
\[(\Theta',n)\in\{(g/2,1)\}\cup\{(\uT_{g_n(0)},n):\ 1\le n<j,\ g_n(0)\ge2\}\cup\{(\uT_{\lceil g/2\rceil}+\tfrac{q}{1+q}\ub'(j-2),1):\ j\ge2\}\]
with $\Theta'-\ub'(j-n)>1$ and $\ub'(j)<\Theta'-1$, where the value for $(g/2,1)$ is replaced by its minimum with $g/2-1$. By Corollary~\ref{cor:onestep}, at every root with $b_{i'}\ge\ub'(i')$ ($i'\le j$) we have $b_{j+1}\ge O_j(\ub')$. For a number $y$ we write $O_j(y)$ for $O_j(\ub(0),\dots,\ub(j-1),y)$.

\begin{lemma}[rectangles; the two-cut induction of Liu \cite{L}]\label{lem:rect}
Let $j\ge1$, $j+2\le g/2$. A closed rectangle $[x^-,x^+]\times[y^-,y^+]$ is \emph{excluded for $b^*$} if $y^+<x^-$, or $O_j(x^-)>y^+$, or $O_{j+1}(\ub(0),\dots,\ub(j-1),x^-,y^-)\ge b^*$, or Proposition~\ref{prop:test} applies to $\bb=x^+$, $p_0=x^+-\ub(j-1)$, $p_1=y^+-x^-$, $p_2=b^*-y^-$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $b^*\le g/2$, $\bar y$ with $O_{j+1}(\bar y)\ge b^*$, and $\bar x$ with $O_j(\bar x)\ge\bar y$. If finitely many rectangles excluded for $b^*$ cover $[\ub(j),\bar x]\times[\ub(j+1),\bar y]$, then $b_{j+2}\ge b^*$ at every root of every member of $\cD_g$.
\item Let $j=\lfloor g/2\rfloor-2\ge1$, $\Theta^*\le g-1$, $\bar y=\Theta^*-\ub(j+2+(g\bmod 2))$, and $\bar x$ with $O_j(\bar x)\ge\bar y$. For a rectangle with lower corner $(x^-,y^-)$ let $b^*=\Theta^*-y^-$ if $g$ is even, and if $g$ is odd let $b^*$ be a number with $O_{j+2}(\ub(0),\dots,\ub(j-1),x^-,y^-,b^*)\ge\Theta^*-y^-$. If finitely many rectangles, each excluded for its $b^*$, cover $[\ub(j),\bar x]\times[\ub(j+1),\bar y]$, then $\Theta_g\ge\Theta^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Suppose a root has $b_{j+2}<b^*$. Then $b_{j+1}<\bar y$ and $b_j<\bar x$ (by the definition of $O$), so $(b_j,b_{j+1})$ lies in one of the rectangles. Also $b_{j+1}<b^*\le g/2\le\Theta_g$ (Lemma~\ref{lem:recip}), so $\Lambda_{j+2}\ne\emptyset$ and hence $\Lambda_{j+1}\ne\emptyset$ (Lemma~\ref{lem:wlevels}). Each exclusion criterion is now contradictory: $b_{j+1}\ge b_j\ge x^-$; $b_{j+1}\ge O_j(x^-)$, as $x^-$ is a lower bound for $b_j$; $b_{j+2}\ge O_{j+1}(\ub(0),\dots,\ub(j-1),x^-,y^-)\ge b^*$; and Proposition~\ref{prop:test}, since $\mu(\Lambda_j)=b_j-b_{j-1}\le x^+-\ub(j-1)$, $\mu(\Lambda_{j+1})\le y^+-x^-$ and $\mu(\Lambda_{j+2})<b^*-y^-$.

(b) Let $i=j+1$, and $i'=j+2$ if $g$ is even, $i'=j+3$ if $g$ is odd; then $i+i'=g-1$, and by Lemma~\ref{lem:twoballs} it suffices that $b_i+b_{i'}\ge\Theta^*$ at every root. Suppose $b_i+b_{i'}<\Theta^*$. Then $b_{j+1}=b_i<\Theta^*-\ub(i')=\bar y$, $b_j<\bar x$, and $b_i\le b_{i'}$ gives $b_i<\Theta^*/2<\Theta_g$, so $\Lambda_{j+1},\Lambda_{j+2}\ne\emptyset$. In a rectangle containing $(b_j,b_{j+1})$: if $g$ is even, $b_{j+2}=b_{i'}<\Theta^*-b_{j+1}\le\Theta^*-y^-=b^*$; if $g$ is odd, $b_{j+3}<\Theta^*-y^-\le O_{j+2}(\ub(0),\dots,\ub(j-1),x^-,y^-,b^*)$, while $b_{j+2}\ge b^*$ would give $b_{j+3}\ge O_{j+2}(\ub(0),\dots,\ub(j-1),x^-,y^-,b^*)$; so $b_{j+2}<b^*$. In both cases $b_{j+2}<b^*$, and the exclusion criteria are contradictory as in (a).
\end{proof}

%% file: girth_v11/p2_comp.tex
\section{The computation, and the proof of Theorem~\ref{thm:B}}\label{sec:comp}
This section describes the computation that produces the numbers $\uT_g$ and $\ub_g(i)$ for $5\le g\le68$. It refers only to numbers and to the numbered statements of Sections~\ref{sec:wsetting}--\ref{sec:test}; why the output is valid is stated in Proposition~\ref{prop:range}.

\subsection{The induction}\label{sec:induction}
\emph{Start.} $\uT_2=1$, $\uT_3=2$, $\uT_4=2.61803$; $\ub_{g'}(0)=0$ and $\ub_{g'}(i)=1$ for $2\le g'\le4$, $1\le i<g'$.

\emph{Girth $g$} ($g=5,6,\dots,68$, in this order). Put $K=\max\{\uT_{g-1},g/2\}$, $\ub(0)=0$, $\ub(i)=\max\{1,\ub_{g-1}(i)\}$ for $1\le i\le g-2$ ($\ub_4(i)=1$ for $g=5$), and $\ub(g-1)=0$. Then run \emph{passes}. A pass keeps $K$ fixed, puts $q=1-1/K$, and does the following.
\begin{enumerate}
\item For $i=1,\dots,\lfloor g/2\rfloor-1$: replace $\ub(i+1)$ by $\max\{\ub(i+1),O_i(\ub(i))\}$; if $i\ge2$, try to raise $\ub(i+1)$ to a value $b^*\le\min\{i+1,g/2\}$ by Lemma~\ref{lem:rect}(a) with $j=i-1$ (a \emph{ball test}).
\item For $i=\lfloor g/2\rfloor,\dots,g-2$: replace $\ub(i+1)$ by $\max\{\ub(i+1),O_i(\ub(i))\}$.
\item Let $K'=\ub(\lfloor(g-1)/2\rfloor)+\ub(\lceil(g-1)/2\rceil)$, and if $g\ge6$ try to raise $K'$ to a value $\Theta^*\le g-1$ by Lemma~\ref{lem:rect}(b) (a \emph{joint test}). If $K'>K+10^{-7}$, set $K=K'$ and run another pass; otherwise stop.
\end{enumerate}
Finally $\uT_g=K$ and $\ub_g=\ub$. The sequence $\ub$ is nondecreasing on $0,\dots,g-2$ from the start and stays so, as $O_i(y)\ge y$ and values are only raised. The start uses that \emph{a ball bound at girth $g-1$ is one at girth $g$ for the radii $i\le g-2$}: $\cD_g\subseteq\cD_{g-1}$, so every root of a member of $\cD_g$ is a root of a member of $\cD_{g-1}$.

\emph{A ball test} for $(j,b^*)$ computes $\bar y$ and $\bar x$ of Lemma~\ref{lem:rect}(a) by bisection and then tests the rectangle $[\ub(j),\bar x]\times[\ub(j+1),\bar y]$: a rectangle is accepted if it is excluded for $b^*$; otherwise it is halved along its longer side and both halves are tested. A \emph{joint test} for $\Theta^*$ is the same with Lemma~\ref{lem:rect}(b); for odd $g$ the number $b^*$ of a rectangle is found by bisection.

\emph{Exclusion.} A rectangle is excluded if $y^+<x^-$, $O_j(x^-)>y^+$, $O_{j+1}(\ub(0),\dots,\ub(j-1),x^-,y^-)\ge b^*$, or Proposition~\ref{prop:test} applies with the following choices. Here $\bb=x^+$, $p_0=x^+-\ub(j-1)$, $p_1=y^+-x^-$, $p_2=b^*-y^-$, every $\Theta_{g'}$ is read as $\uT_{g'}$ ($\uT_g=K$), and $n$ runs over a chosen set of strip widths in $[1,j-1]$.
\begin{itemize}
\item (T0) is checked first.
\item Lists, for (T1) and for coverage: Lemma~\ref{lem:lists}(b) for these $n$ and for $(\uT_g,\bb,\bb)$ (skipped if $\bar\mu<1$ or $\Theta'\le\bb'$), the walk-closure list if $j\ge2$ and $\bb-\ub(j-2)\ge1$, and Lemma~\ref{lem:lists}(c).
\item Missed mass of returning targets: for $1\le J\le g-1$ let $\um^*(J)=p_0$ if $j=1$, and otherwise the largest of $0$ and the numbers of Lemma~\ref{lem:retmiss} with $L+k=J$: (a) for $n=0$ and the $n$ above with $\bar\mu\ge1$; (b); and, if $J\le g-3$, (c1) and (c2) for $n=0$ and the $n$ above, with $\xi=\ub(j-1-n)$ ($\xi=0$ for $n=0$) and $i'=\min\{g_n(J+1),g_n(0)-1\}$, and (c3) with $\xi=\ub(j-2)$; then $\um^*(J)$ is replaced by $\min\{\um^*(J),p_0\}$. (For $J=g-3$, (c3) would use $\Theta'=1\le\ub(j-1)=\bb-p_0$ and is void.)
\item Returns, if $K(1-p_2)>p_1$: $\uf_{k_1}$ for the first-return lengths $k_1$ in use; $\uf'_{k_1}$ is the largest of $\uf_{k_1}$, $\uf'_{k_1-1}$ and, if $a_{k_1}(\uf_{k_1})>p_1$, a value $f'$ with $a_{k_1}(f')>p_1$ found by bisection on $[\uf_{k_1},1]$ ($\uf'_0=0$). These are admissible by Lemma~\ref{lem:first}(c).
\item Rank curves, if the hypotheses of Lemma~\ref{lem:varlist} hold: equally spaced nodes $\zeta_0=0<\dots<\zeta_{a^*}=\bz$; $\uPsi_1(\zeta_a)=\max\{0,\Psi_1(\zeta_a)\}$ for $a<a^*$ and $\uPsi_1(\zeta_{a^*})=0$; $\uPsi_{i+1}(\zeta_0)=\uPsi_1(\zeta_0)$, and for $a\ge1$, $\uPsi_{i+1}(\zeta_a)=\uPsi_1(\zeta_a)+\zeta_a$ if this is at most $\uPsi_i(\zeta_a)$, and otherwise $\max\{\uPsi_1(\zeta_a),\min\{\uPsi_1(\zeta_a)+\zeta',\uPsi_i(\zeta')\}\}$ with $\zeta'$ from a bisection for the crossing of $\zeta'\mapsto\uPsi_1(\zeta_a)+\zeta'$ with $\uPsi_i$; after each step, every ordinate is replaced by the minimum of the ordinates up to it. This satisfies Lemma~\ref{lem:rank}(c).
\item Coverage, for the path lengths $L$ in use: $\Pi(\nu)$ is the largest of $0$, the bounds of Lemma~\ref{lem:cov}(a) for all lists with $\zeta'=\min\{\bz,L\max\{\delta-(1-\nu)p_1,0\}\}$, Lemma~\ref{lem:cov}(b) if $p_1<1$ and $\bb<g/2$, and, if the rank curves exist, $I_\nu(p_1)$ and, if $p_1<1$ and $(1-\nu)p_1<p_1$, the bound of Lemma~\ref{lem:covrank} with $y^*=\min\{p_1,\max\{(1-\nu)p_1,\uPsi_L(\zeta_a)\}\}$ for each node; $I_\nu$ is evaluated by the trapezoid bound.
\item Heights, for (T2), for each $L$ in use: if $\Pi(1)>p_0$ the rectangle is excluded. Otherwise, if $K(1-p_2)>p_1$, for chosen charges $J>L$ with $\um^*(J)>0$, chosen heights $0<\um\le\um^*(J)$ and chosen splits $k_1+k_2=J-L$ ($k_2\ge1$):
\begin{itemize}
\item if $k_1\ge1$ and $\um<\max\{K(1-q^{k_2}),\ub(k_2)\}$: Lemma~\ref{lem:deadline}(1) with $\varepsilon=\max\{0,1-(1-\um/\max\{K(1-q^{k_2}),\ub(k_2)\})/p_1\}$, $\uf=\uf'_{k_1}$, $k_3=k_1$;
\item if $\um<K(1-q^{k_2})$: Lemma~\ref{lem:deadline}(2) with $\varepsilon=\max\{0,1-(1-\um/(K(1-q^{k_2})))/p_1\}$, $\uf$ the minimum of $1$ and the number of Lemma~\ref{lem:several} with $\uf'=\uf'_{k_1}$, $k_3=k_1+k_2$ (for $k_1=0$ only $i=0$ below).
\end{itemize}
The fraction for $\um$ is the largest value obtained, where for $\varepsilon=0$ the value is $\uf$, and otherwise the values of Lemma~\ref{lem:deadline}(a) (if $\uT_{\lceil g/m_i\rceil}>1$) and (b) with $\Upsilon$ in a chosen finite subset of $(1,2]$ are taken for $i=0,1,\dots$ up to the first $i$ with $2m_i\ge g$. The pairs $(\um,\nu)$ with $\nu>0$ are sorted by decreasing $\um$, the running maximum of $\nu$ is formed, and (T2) is tested at every increase and at the end.
\end{itemize}

\emph{Choices.} Which strip widths, path lengths $L$, charges $J$, splits $k_1+k_2$, heights $\um$, nodes and candidate values $b^*$ and $\Theta^*$ are tried, and in which order, is free; the programs use different choices for small and for large girths. This does not affect validity: Proposition~\ref{prop:test} and Lemma~\ref{lem:rect} hold for every choice, and every accepted value is re-verified with the same test by the certifying program.

\emph{Arithmetic.} A floating-point search proposes values $b^*$ and $\Theta^*$; the certifying program repeats the passes and tests the proposed values, slightly lowered, in interval arithmetic: every number is an interval with double-precision ends, every operation is rounded outward by one unit in the last place unless an error-free transformation (TwoSum, fused multiply-add) shows it to be exact, a condition is used only if it holds on the whole interval, lower bounds are stored as lower ends and upper bounds as upper ends, and all choices are exact numbers. The run computes all girths up to $327$; the induction at girth $g$ uses only the girths below $g$, so the rows $g\le68$ used here do not depend on the others.

\emph{Result.} Table~\ref{tab:loss} lists the certified losses. The largest is $\CII$, at $g=\GIIworst$.

{\small\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}*{8}{r@{\ \ }l}@{}}
\caption{The certified losses $g-\uT_g$ of the induction, $5\le g\le68$, rounded up to four decimals.}\label{tab:loss}\\
\toprule
\endfirsthead
\toprule
\endhead
\bottomrule
\endlastfoot
\input{tab_loss11.tex} 
\end{longtable}}

\begin{proposition}[computer-assisted]\label{prop:range}
For $5\le g\le68$, the numbers $\uT_g$ and $\ub_g$ of Section~\ref{sec:induction} satisfy $\uT_g\le\Theta_g$, and $\ub_g$ is a ball bound at girth $g$. In particular $\Theta_g\ge g-\CII$ for $5\le g\le68$.
\end{proposition}
\begin{proof}
By induction on $g$; for $g\le4$ the start values are valid by Lemma~\ref{lem:small} and $b_i\ge b_1\ge1$. At girth $g$, the initial $K$ is at most $\Theta_g$ because $\Theta_g\ge\Theta_{g-1}\ge\uT_{g-1}$ and $\Theta_g\ge g/2$ (Lemma~\ref{lem:recip}), and the initial $\ub$ is a ball bound at girth $g$ because $\cD_g\subseteq\cD_{g-1}$. Within a pass $K$ is fixed. Every raise of $\ub(i+1)$ by $O_i$ is valid by Corollary~\ref{cor:onestep}, every accepted ball test by Lemma~\ref{lem:rect}(a), and every new value of $K$ by Lemma~\ref{lem:twoballs} and Lemma~\ref{lem:rect}(b); all these statements need only valid lower bounds, which the stored numbers are by induction over the steps of the computation and by the outward rounding. The losses are those of Table~\ref{tab:loss}.
\end{proof}
\emph{Proof of Theorem~\ref{thm:B}.} If $D$, $w$ and $r$ are as there, the unit of $(D,w)$ is at least $r>0$, so $(D,w)\in\cD_g$ and $w(V(D))/r\ge\mu(D)\ge\Theta_g\ge\uT_g$; Proposition~\ref{prop:range} concludes.\hfill$\square$

%% file: girth_v11/tab_loss11.tex
5 & 1.5858 & 6 & 1.8653 & 7 & 2.0222 & 8 & 2.0083 & 9 & 2.1575 & 10 & 2.1921 & 11 & 2.2843 & 12 & 2.3077\\
13 & 2.3991 & 14 & 2.3720 & 15 & 2.4419 & 16 & 2.4067 & 17 & 2.4681 & 18 & 2.4521 & 19 & 2.4751 & 20 & 2.4727\\
21 & 2.4886 & 22 & 2.4787 & 23 & 2.4723 & 24 & 2.4841 & 25 & 2.4665 & 26 & 2.4801 & 27 & 2.4602 & 28 & 2.4735\\
29 & 2.4552 & 30 & 2.4681 & 31 & 2.4508 & 32 & 2.4566 & 33 & 2.4436 & 34 & 2.4402 & 35 & 2.4259 & 36 & 2.4280\\
37 & 2.4118 & 38 & 2.4159 & 39 & 2.3994 & 40 & 2.4024 & 41 & 2.3983 & 42 & 2.4002 & 43 & 2.3852 & 44 & 2.3879\\
45 & 2.3775 & 46 & 2.3776 & 47 & 2.3682 & 48 & 2.3692 & 49 & 2.3594 & 50 & 2.3606 & 51 & 2.3539 & 52 & 2.3524\\
53 & 2.3464 & 54 & 2.3476 & 55 & 2.3411 & 56 & 2.3406 & 57 & 2.3359 & 58 & 2.3352 & 59 & 2.3291 & 60 & 2.3297\\
61 & 2.3247 & 62 & 2.3246 & 63 & 2.3191 & 64 & 2.3192 & 65 & 2.3156 & 66 & 2.3151 & 67 & 2.3108 & 68 & 2.3107\\

%% file: girth_v11/sA_checks.tex
\section{Programs and checks}\label{app:checks}
This appendix describes the programs; it is not part of the proof.

\subsection*{Part~\ref{part:one}}
\emph{The recursion.} \texttt{cert5.py} with \texttt{config5.py} (classes and members), \texttt{build5.py} (the search for the table of $C(g)$, $9\le g\le39$) and \texttt{verify5.py} carries out the computation of Proposition~\ref{prop:finite} in \texttt{torch}. It succeeds for $9\le g\le199$ with the constants of Table~\ref{tab:C} and $\Ctail$ for $g\ge\Gzero$; for $g\le68$ this is the target of Definition~\ref{def:targetC}.

\emph{An independent program.} \texttt{\indepname} was written from the description of Proposition~\ref{prop:finite} alone, without access to \texttt{cert5.py}; it keeps every quantity that depends only on $g$, $j$ and the class ends in exact rational arithmetic and evaluates the rest in interval arithmetic. It succeeds for $9\le g\le39$ with the constants of Table~\ref{tab:C}, fails for all these $g$ with $C(g)-10^{-3}$, and succeeds for $\Gzero\le g\le199$ with $\Ctail$; it reproduces Table~\ref{tab:C} entry by entry.

\emph{Girths $\Gmid\le g\le260$.} \texttt{verify\_profile3.py} runs \texttt{cert5.py} at $C(g)=\Cmid$ with the classes and members used for $60\le g\le199$ and the capacities $K(g')$ of Definition~\ref{def:targetC} for $g'\le39$ and $g'-\Ctail$ for $g'\ge\Gzero$ (smaller than the capacities of the target for $g'\ge\Gmid$, which Remark~\ref{rem:kappa} allows); it succeeds for every $\Gmid\le g\le260$. \texttt{verify\_profile4.py} repeats this with the capacities of Definition~\ref{def:targetC} for all smaller girths; \PfourStatus

\emph{Large girth.} \texttt{tail\_check11.py} checks, in exact rational arithmetic and for $\Gone\le g\le\Gexact$ and every radius $2\le d\le\lceil(g-1)/2\rceil$, the inequalities of Lemma~\ref{lem:tailcheck} with $\kappa_1=\lceil g/2\rceil-\Cend$ and $\mathrm w_0=\frac1{16}$, together with the bounds for $\Gamma$, $A_0$ and $\Phi(0)$ used in its proof; all hold. The program \texttt{tail5.py}, which allows any kept weight in $\{\frac1{100},\dots,\frac{50}{100}\}$ at each radius, finds no failing girth in $\Gone\le g\le700$.

\emph{Brute-force tests of the cuts.} The constructions of Section~\ref{sec:cuts} were tested on random small digraphs in exact arithmetic: girth, loads and weight count; \bfvals.

\subsection*{Part~\ref{part:two}}
\emph{The induction.} \texttt{rebuild5.cpp} performs the search of Section~\ref{sec:induction} in double precision and records the accepted values; \texttt{rebuild\_iv6.cpp} repeats every pass and every recorded test in interval arithmetic as described there and prints the certified $\uT_g$. Its basic operations were tested against quadruple precision. \texttt{mk\_table11.py} turns the output into Table~\ref{tab:loss}, rounding $g-\uT_g$ up to four decimals with exact decimal arithmetic.

\emph{An independent implementation of the rectangle test.} A second implementation of the exclusion test of Section~\ref{sec:induction}, written separately from the specification of the test, was compared with the first on $\Nrecall$ recorded calls (at $g=12$ and $g=20$, without the joint test); the two agreed on every call, and the smallest difference between a decisive quantity and its threshold was $1.8\cdot10^{-5}$.

\emph{The walk-closure cut.} The construction in the proof of Proposition~\ref{prop:walk} was built in exact arithmetic on $4{,}484$ digraphs of girth at least $6$, in $132{,}625$ instances with a deleted set and $64{,}421$ instances of the one-step form ($48{,}050$ with $F\ne\emptyset$, $6{,}297$ with arcs of type $3$): in every instance the cut digraph had no loop, girth at least $\lceil g/2\rceil$, all out-weights at least $r$, and total weight at most the bound; four deliberately wrong variants of the construction were all detected.

%% file: girth_v11/girth_v11.bbl
{\small\begin{thebibliography}{ABCGZ}
\bibitem[ABCGZ]{ABCGZ} R.~Aharoni, E.~Berger, M.~Chudnovsky, H.~Guo and S.~Zerbib, \emph{Nonuniform degrees and rainbow versions of the Caccetta--H\"aggkvist conjecture}, SIAM J. Discrete Math.\ (2023); arXiv:2110.11183.
\bibitem[CH]{CH} L.~Caccetta and R.~H\"aggkvist, \emph{On minimal digraphs with given girth}, Congr.\ Numer.\ \textbf{21} (1978), 181--187.
\bibitem[CS]{CS} V.~Chv\'atal and E.~Szemer\'edi, \emph{Short cycles in directed graphs}, J.~Combin.\ Theory Ser.~B \textbf{35} (1983), 323--327.
\bibitem[L]{L} M.~Liu, \emph{An additive-four bound for directed girth}, Zenodo preprint, version~1, 6 December 2026, doi:10.5281/zenodo.24892100.
\bibitem[N]{N} T.~Nishimura, \emph{Short cycles in digraphs}, Discrete Math.\ \textbf{72} (1988), 295--298.
\bibitem[Sh]{Sh} J.~Shen, \emph{On the Caccetta--H\"aggkvist conjecture}, Graphs Combin.\ \textbf{18} (2002), 645--654.
\end{thebibliography}}
